\documentclass[aps,prx,twocolumn,10pt,nofootinbib,nobibnotes,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{braket}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\mathrm{Ad}}

\newcommand{\erf}{\operatorname{erf}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\begin{document}

\title{Complete Entropy Decay and Passive Storage for Noncommuting Quantum Spins}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Dissipative thermalization of quantum spins raises two distinct questions: whether local baths erase correlations with an isolated quantum memory at a volume-independent exponential rate, and how long passive encodings preserve logical information. Here we resolve both for noncommuting many-body Hamiltonians. Showing that complete $L^2$, amalgamated hypercontractivity, and uniform sandwiched R\'enyi-2 inequalities fail at infinite temperature, we introduce a Bregman-resolvent framework with whole-support elimination proving high-temperature complete approximate tensorization with sharp linear-in-$\beta$ order and explicit, $(n,k,q,\dim R)$-uniform complete modified logarithmic Sobolev inequalities (CMLSI) for Gaussian and Metropolis Chen--Kastoryano--Gily\'en (CKG) samplers and exact Davies dynamics on arbitrary $k$-local hypergraphs. A modular Dobrushin criterion extends complete entropy decay to an enlarged high-temperature interval and to arbitrary-temperature weak coupling under strong single-site fields. Uniform CMLSI does not fix passive storage: on a shared two-dimensional six-body family inside the uniform-CMLSI window, exact Metropolis Davies preserves a logical qubit for logarithmic time ($F_e > 0.99$, $Q > 0.8$), while both CKG channels become entanglement breaking in constant time. Conversely, whenever energy levels are simple and nonzero directed gaps are distinct at any finite temperature, Metropolis Davies is positive under partial transpose if and only if it is entanglement breaking at all positive times, collapsing fixed-fidelity storage to inverse-volume time. Finally, we prove transverse-field Ising obstructions and show that exact CKG develops nonremovable $O(1/(\beta L))$ coherent Lamb-shift poles, obstructing exponential support decompositions and higher-dimensional connected Choi cluster expansions.
\end{abstract}

\maketitle

\section{Introduction and Setting}
\label{sec:intro}

Two distinct questions govern the dissipative thermalization of interacting quantum spins. First, when a many-body system evolves under a local quantum Gibbs sampler toward its thermal state $\sigma \propto e^{-\beta H}$, does the relative entropy with respect to an arbitrary untouched quantum reference $R$ decay exponentially at a rate independent of system size? Second, once such a complete modified logarithmic Sobolev inequality (CMLSI) holds, does it fix the passive storage lifetime of an encoded logical qubit, or can different physical Gibbs samplers sharing the same equilibrium state exhibit sharply contrasting entanglement dynamics?

Ordinary rapid-mixing and modified logarithmic Sobolev inequalities (MLSI) control only the system marginal $r_\Lambda$. For a purification of a mixed Gibbs state $\sigma$, the system relative entropy $D(r_\Lambda \Vert \sigma)$ vanishes identically while the joint relative entropy $D(r \Vert \sigma \otimes r_R) = I(\Lambda:R)_r$ remains extensive. Controlling $D(r \Vert \sigma \otimes r_R)$ uniformly over all finite reference systems $R$ requires complete approximate tensorization (CAT) and CMLSI, which simultaneously govern diamond-norm mixing, decoupling of quantum memories, and entanglement decay.

Until recently, uniform entropy decay for quantum Gibbs samplers remained confined to commuting models, restricted geometries, or noncomplete bounds. After seminal rapid-thermalization results for commuting Hamiltonians~\cite{Bardet2023,Kochanowski2024} and algorithmic Gibbs-sampling analyses~\cite{CKG2023,RouzeFrancaAlhambra2024a,RouzeFrancaAlhambra2024b,Capel2024}, major progress arrived for noncommuting one-dimensional spin chains: size-independent ordinary $L^2$ logarithmic Sobolev inequalities (LSI) and ordinary MLSI across all positive temperatures~\cite{ChenDingLu2026a,ChenDing2026}, $\Omega(1/\log n)$ ordinary MLSI~\cite{Capel2026}, and size-independent CMLSI for the Chen--Kastoryano--Gily\'en (CKG) sampler~\cite{GaoGuoWang2026}. In higher dimensions, recent work established high-temperature ordinary MLSI on finite-range lattices~\cite{ChenDingLu2026a}, ordinary Gaussian CKG MLSI across the disordered phase of the transverse-field Ising model (TFIM)~\cite{ChenDingLu2026b}, an equivalence between boundary insensitivity and uniform ordinary MLSI/$L^2$ LSI on lattices of any dimension~\cite{Goel2026b}, high-temperature Wasserstein-1 ($W_1$) contraction for two-local graphs~\cite{BertoniDePalma2026}, sharp matrix and bimodule entropy contraction bounds~\cite{Ercan2026,LiuWanWu2026}, and uniform CMLSI for commuting two-dimensional quantum doubles~\cite{Demin2026}. Yet uniform CAT and CMLSI for noncommuting interactions beyond one dimension---and for exact noncommuting Davies generators in any interacting geometry---remained open, as did the operational interplay among CMLSI, bath frequency resolution, and entanglement-breaking (EB) thresholds~\cite{Wen2026a,Wen2026b,Wang2026a,Wang2026b,DouglasMghirbi2026,MorrisMalz2026}.

\begin{table*}[t]
\centering
\footnotesize
\caption{Positioning of our main results relative to closest published and concurrent benchmarks in noncommuting quantum thermalization, transport, and passive thermal storage. Abbreviations: CAT, complete approximate tensorization; CMLSI, complete modified logarithmic Sobolev inequality; EB, entanglement breaking; PPT, positive partial transpose; TFIM, transverse-field Ising model.}
\label{tab:prior-work}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Work & Setting and dynamics & Principal result & Advance in this paper \\
\midrule
Chen--Ding--Lu~\cite{ChenDingLu2026a,ChenDingLu2026b} & 1D chains (all $T$), lattices (high $T$), disordered TFIM; KMS / CKG & Size-independent $L^2$ LSI and ordinary MLSI & Complete (reference-stable) CAT \& CMLSI on arbitrary hypergraphs (Thm.~\ref{thm:universal}); $\beta=0$ no-go for $L^2$/R\'enyi-2 routes (Prop.~\ref{prop:obstructions}) \\
Goel~\cite{Goel2026b}; Ercan~\cite{Ercan2026} & Finite-range lattices (all $D$); Gaussian CKG / matrix entropy & Boundary insensitivity $\Leftrightarrow$ uniform ordinary MLSI & Complete inequalities on arbitrary hypergraphs incl.\ exact Davies; disordered-phase TFIM $C_{\rm CAT}>2.091$ \\
Gao--Guo--Wang~\cite{GaoGuoWang2026} & 1D noncommuting chains (all $T$); CKG & Size-independent CMLSI in 1D & Higher dimensions and arbitrary $k$-body hypergraphs, CAT ($1+O(\beta kJ)$), and exact Davies CMLSI \\
Bertoni--De Palma~\cite{BertoniDePalma2026}; De Palma--Rouz\'e~\cite{DePalmaRouze2021} & 2-local graphs (high $T$) / product states & Dynamical $W_1$ contraction; product $W_1$ concentration & Many-body hypergraph CMLSI and static $W_1 \le \sqrt{8CnD}$ Gibbs-tilt concentration (App.~\ref{app:transport}) \\
\v{S}m\'id et al.~\cite{Smid2025}; Demin~\cite{Demin2026} & Weak coupling / commuting 2D quantum doubles & Oscillator-norm mixing / commuting Davies CMLSI & Arbitrary-$T$ weak-coupling CAT \& CMLSI (App.~\ref{app:weak}); noncommuting Davies CMLSI (Thm.~\ref{thm:universal}) \\
Wang~\cite{Wang2026a,Wang2026b}; Wen~\cite{Wen2026a,Wen2026b}; Douglas--Mghirbi~\cite{DouglasMghirbi2026} & Cold 4D toric code; general local Lindbladians; 2D passive memory & Quasi-local beats Davies in cold 4D; worst-case EB & Reversed high-$T$ 2D separation (Davies $\Theta(\log n)$ vs.\ CKG $O(1)$ EB, Thm.~\ref{thm:storage}); all-$T$ nonresonant Davies PPT$\Leftrightarrow$EB \& $\Theta(1/n)$ lifetime (Thm.~\ref{thm:nonresonant}); 2D CKG $O(1/(\beta L))$ poles \& 2D/3D Choi obstructions (Thm.~\ref{thm:ckg-poles}) \\
\bottomrule
\end{tabular}
\end{table*}

Table~\ref{tab:prior-work} summarizes how our results advance beyond this landscape. First, we show that the standard $L^2$/R\'enyi-2 route to ordinary MLSI breaks down in the complete setting already at $\beta=0$ (Proposition~\ref{prop:obstructions}). Replacing it with a Bregman-resolvent variational-squares engine and whole-support elimination yields universal high-temperature CAT and CMLSI on arbitrary $k$-local noncommuting hypergraphs for both CKG and exact Davies samplers (Theorem~\ref{thm:universal}), together with arbitrary-temperature modular Dobrushin and weak-coupling extensions (Appendices~\ref{app:dobrushin}--\ref{app:weak}) and static quantum Hamming $W_1$ transport (Appendix~\ref{app:transport}).

Second, we establish a sharp bath-resolution and spectral-nonresonance dichotomy for passive storage: on a shared two-dimensional family inside the uniform-CMLSI window, exact Metropolis Davies preserves a logical qubit for $\Theta(\log n)$ time while both CKG samplers become EB in $O(1)$ time (Theorem~\ref{thm:storage}), yet for every generic nonresonant Hamiltonian at any finite temperature, Metropolis Davies satisfies $\mathrm{PPT} \Leftrightarrow \mathrm{EB}$ at all $t>0$ with $t_{\rm EB}=\Theta(1)$ and fixed-fidelity storage lifetime $\Theta(1/n)$ (Theorem~\ref{thm:nonresonant}), complemented by exact CKG high-temperature EB, logarithmic uniform classical storage, and local decoupling bounds (Appendix~\ref{app:ckg-eb}). Third, we prove finite-square and critical TFIM obstructions (Proposition~\ref{prop:obstructions}), exponential modular growth (Appendix~\ref{app:functional}), shrinking nonremovable $O(1/(\beta L))$ coherent Lamb-shift poles for exact CKG in two dimensions, and connected Choi-expansion obstructions in two and three dimensions (Theorem~\ref{thm:ckg-poles}).

\subsection{Hamiltonians, Complete Inequalities, and Gibbs Samplers}

Let $\Lambda$ be a finite set of $n = |\Lambda| \ge 1$ sites with Hilbert space $\mathcal{H}_\Lambda = (\C^q)^{\otimes n}$, integer local dimension $q \ge 2$, interaction order $k \ge 1$, and inverse temperature $0 \le \beta < \infty$. Consider any local Hamiltonian
\begin{equation}
\label{eq:hamiltonian}
H = \sum_{1 \le |X| \le k} h_X, \qquad
J = \max_{i \in \Lambda} \sum_{X \ni i} \|h_X\|_\infty < \infty,
\end{equation}
where each $h_X = h_X^\dagger$ acts nontrivially only on $X \subseteq \Lambda$ and $J=0$ is allowed. Write $\sigma = e^{-\beta H}/\Tr e^{-\beta H}$ for the Gibbs state, $\|\cdot\|$ for the operator norm, and $\|\cdot\|_2$ for the Hilbert--Schmidt or Euclidean norm.

For any finite-dimensional quantum reference $R$ and joint state $r$ on $\mathcal{H}_\Lambda \otimes \mathcal{H}_R$, set $r_R = \Tr_\Lambda r$ and $m = \sigma \otimes r_R$, restricting $R$ to $\supp r_R$ when forming logarithms so $m > 0$. Relative entropy is $D(r \Vert m) = \Tr[r(\log r - \log m)]$ on $\supp r \subseteq \supp m$ ($+\infty$ otherwise) with $0\log 0 = 0$ and natural logarithms throughout, except for base-two entropies and coherent information in Theorem~\ref{thm:storage}.

For $E_i a = (I_i/q) \otimes \Tr_i a$ (acting trivially on $R$) and $E_T = \prod_{i \in T} E_i$, define the single-site conditional relative entropy loss
\begin{align}
g_i(r) &= D(r \Vert m) - D(E_i r \Vert E_i m) \nonumber \\
&= D(r \Vert E_i r) - D(m \Vert E_i m) \nonumber \\
&\quad - \Tr\bigl[(r - m)(\log m - \log E_i m)\bigr].
\label{eq:gi-def}
\end{align}
Complete approximate tensorization (CAT) and the complete modified logarithmic Sobolev inequality (CMLSI) for a Gibbs-preserving Lindblad generator $\mathcal{L}_*$ mean, uniformly over all finite $R$ and joint states $r$,
\begin{equation}
\label{eq:cat-cmlsi}
\begin{aligned}
D_\Lambda(r) &\le C_{\rm CAT} \sum_{i \in \Lambda} g_i(r), \\
\mathcal{I}(r) &\coloneqq -\left.\partial_{t+} D\bigl((e^{t\mathcal{L}_*}\otimes \id_R)r \Vert m\bigr)\right|_{t=0}
\ge \kappa D_\Lambda(r),
\end{aligned}
\end{equation}
where $D_\Lambda(r) = D(r \Vert m)$, optimal constants are used, and $\mathcal{I}(r) = +\infty$ is allowed at singular states.

We study three canonical families of KMS-symmetric quantum Gibbs samplers generated by the $q^2$ single-site Weyl unitaries $W$ (products of powers of the cyclic shift $X$ and clock $Z = \mathrm{diag}(e^{2\pi i j/q})$) at each site $i$, satisfying $\E_W[W a W^\dagger] = E_i a$ with $\E_W = q^{-2}\sum_W$. Expanding $H = \sum_E E \Pi_E$ into energy eigenspaces and grouping equal Bohr frequencies into $W_\nu = \sum_{E - E' = \nu} \Pi_E W \Pi_{E'}$, the jump operators are
\begin{equation}
\label{eq:jumps}
\begin{aligned}
V_{W,u} &= \sqrt{g(u)}(2\pi)^{-1/4} \sum_\nu e^{-(u - \beta\nu)^2/4} W_\nu \quad (\mathrm{d}u), \\
V_{W,\nu} &= \sqrt{\gamma(\beta\nu)}\, W_\nu.
\end{aligned}
\end{equation}
The CKG generators~\cite{CKG2023} use the continuous family $V_{W,u}$ with Gaussian weight $g(u) = e^{-(u+1)^2/2}$ or Metropolis weight $g(u) = e^{-(u+1/2)_+}$, where $x_+ = \max(x,0)$. Exact Davies generators use the frequency-resolved family $V_{W,\nu}$ with finite detailed-balance rates $\gamma(-x) = e^x \gamma(x)$, notably Metropolis Davies $\gamma(x) = e^{-x_+}$ and general Davies satisfying $\gamma(x) \ge c_* e^{-x^2/2}$ ($c_* > 0$).

Summing over sites and jumps with $\E_W$ gives the \emph{unit-rate} convention, whereas $\sum_W$ gives the \emph{sum-rate} convention, so $\kappa_{\rm sum} = q^2 \kappa_{\rm unit}$. With $M_b = \sum V^\dagger V$, the Schr\"odinger generator reads
\begin{equation}
\label{eq:lindbladian}
\begin{aligned}
\mathcal{L}_* r &= \sum V r V^\dagger - \tfrac{1}{2}\{M_b, r\} - i[B_{\rm LS}, r], \\
(B_{\rm LS})_{ab} &= \frac{i}{2}\,\frac{\sqrt{p_b} - \sqrt{p_a}}{\sqrt{p_a} + \sqrt{p_b}}(M_b)_{ab},
\end{aligned}
\end{equation}
in a $\sigma$-eigenbasis with eigenvalues $p_a$. For Davies dynamics $M_b$ commutes with $\sigma$ and $B_{\rm LS} = 0$. Reflection $u \mapsto -u-1$ satisfies $g(-u-1) = e^{u+1/2}g(u)$ and yields $C(-x,-y) = e^{(x+y)/2} C(x,y)$ for the CKG Gram kernel at scaled gaps $x, y$. Pairing $W$ with $W^\dagger$ up to phase and using $\sqrt{\sigma} W_\nu = e^{-\beta\nu/2} W_\nu \sqrt{\sigma}$ yields exact KMS symmetry $\mathcal{L}_* \Gamma = \Gamma \mathcal{L}$ for $\Gamma(a) = \sqrt{\sigma} a \sqrt{\sigma}$ and hence stationarity $\mathcal{L}_* \sigma = 0$.

Note that qualitative positivity of CMLSI propagates upward among the three specific samplers: pointwise domination $g_{\rm Met}(u) \ge g_{\rm Gauss}(u)$ transfers Gaussian CKG entropy production to Metropolis CKG up to a stationary dissipative remainder (with matching coherent correction), and secular time averaging of Gaussian CKG produces diagonal rates dominated by Metropolis Davies. Our explicit Theorem~\ref{thm:universal} bounds establish sharper independent constants for each sampler and additionally treat general Gaussian-lower-bounded Davies rates.

\section{Universal Complete Entropy Decay and Arbitrary-Temperature Extensions}
\label{sec:entropy}

\subsection{Universal High-Temperature CAT and CMLSI}

Our first main theorem establishes complete approximate tensorization with sharp linear temperature scaling and explicit, dimension- and geometry-independent CMLSI rates across arbitrary $k$-local noncommuting hypergraphs.

\begin{theorem}[Universal high-temperature CAT and CMLSI]
\label{thm:universal}
Let $\epsilon = 2 \times 10^{-6}$ and $c_0 = \epsilon e^{-2}$. For every integer $k \ge 1$, local dimension $q \ge 2$, finite interaction hypergraph $\Lambda$ with $n = |\Lambda| \ge 1$, and Hermitian $k$-local Hamiltonian~\eqref{eq:hamiltonian} with $\theta \coloneqq \beta k J / c_0 \le 1$, the Gibbs state $\sigma$ satisfies CAT with
\begin{equation}
\label{eq:thm1-cat}
C_{\rm CAT} \le (1 - 0.022\,\theta)^{-2} \le 1 + 0.046\,\theta < 2,
\end{equation}
and the unit-rate Gibbs samplers satisfy CMLSI uniformly in $n, k, q$, and $\dim R$ with
\begin{equation}
\label{eq:thm1-cmlsi}
\kappa_{\rm unit} \ge \frac{0.77}{C_0},
\end{equation}
where $C_0$ and the resulting strict numerical lower bounds are listed in Table~\ref{tab:unit-rates}.
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Explicit $(n, k, q, \dim R)$-uniform unit-rate CMLSI lower bounds in Theorem~\ref{thm:universal} for $\beta k J \le 2\times 10^{-6} e^{-2}$. Sum-rate bounds follow from $\kappa_{\rm sum} = q^2 \kappa_{\rm unit}$.}
\label{tab:unit-rates}
\begin{tabular}{@{}lrr@{}}
\toprule
Gibbs sampler & $C_0$ & $\kappa_{\rm unit} \ge$ \\
\midrule
Gaussian CKG & $3e/2$ & $0.18884$ \\
Metropolis CKG & $3(1+e^{3/4})/(2\sqrt{2})$ & $0.23290$ \\
Metropolis Davies & $e^{1/2}$ & $0.46702$ \\
General Davies ($\gamma(x)\ge c_* e^{-x^2/2}$) & $1/c_*$ & $0.77\,c_*$ \\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:universal} permits dense hypergraphs with extensive global norm $\beta \|H\|_\infty$ (for instance $h_{ij} = (Z_i Z_j + X_i X_j)/n$ with $J < 2$ and $\|H\|_\infty \ge (n-1)/2$), arbitrary noncommutativity, and arbitrarily large spin and reference dimensions. Although the explicit threshold $c_0 \approx 2.71\times 10^{-7}$ is conservative, its linear scaling in $\beta k J$ cannot be improved beyond $\beta J = O(1)$ on general hypergraphs (Theorem~\ref{thm:curie-weiss} in Appendix~\ref{app:weak}), and the linear order $C_{\rm CAT} = 1 + \Theta(\beta)$ as $\beta \downarrow 0$ is sharp for every interacting Hamiltonian (not a sum of one-site terms and a scalar): Proposition~\ref{prop:linear} in Appendix~\ref{app:thm1} constructs an explicit $\beta$-independent faithful state entangled with a single-$q$ reference $R \simeq \C^q$ achieving $D_\Lambda/\sum_i g_i = 1 + c_H \beta + O(\beta^2)$ with $c_H > 0$. Two further extensions follow from the same analytic framework in Appendix~\ref{app:thm1}: Corollary~\ref{cor:expmom} removes any uniform body-size cutoff under an exponential-moment condition $\sup_i \sum_{X \ni i} e^{2|X|/l}\beta\|h_X\| \allowbreak\le \epsilon/l$ (for any $l \ge 1$), and Corollary~\ref{cor:onebody} gives exact $C_{\rm CAT}=1$ and explicit all-temperature unit-rate lower bounds for $k=1$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_entropy_decay.pdf}
\caption{Complete entropy decay mechanism, exact rational Dobrushin bounds, and mean-field sharpness. (a)~Bregman-resolvent variational squares, Mellin isometry, and whole-support elimination yield uniform hypergraph CAT and CMLSI for both CKG and exact Davies dynamics (Theorem~\ref{thm:universal}), bypassing the standard $L^2$/R\'enyi-2 route obstructed already at $\beta=0$ (Proposition~\ref{prop:obstructions}). (b)~Certified modular Dobrushin contraction $\nu(k)$ and resulting CAT upper bound $C_{\rm CAT}(k) \le (1-\nu(k))^{-2} < 44.39$ across body sizes $k=2,3,4,\ge 5$ at $\beta kJ \le 0.01\sqrt{2/k}$ (Appendix~\ref{app:dobrushin}). (c)~Mean-field Curie--Weiss collapse at $\beta\lambda = 2 > 1$ across odd volumes $n \le 101$ (Appendix~\ref{app:weak}), showing exponential decay of $\sum_i g_i / D$ and unit-rate dissipation ratios for Gaussian CKG, Metropolis CKG, and Metropolis Davies, which forces $\lambda_0(\beta) \le 1/\beta$.}
\label{fig:entropy-decay}
\end{figure*}

\noindent\textit{Proof strategy.}---Because $L^2$ and R\'enyi-2 complete inequalities fail even at $\beta=0$ (Sec.~\ref{sec:obstructions}), the proof works directly with the relative-entropy Bregman geometry [Fig.~\ref{fig:entropy-decay}(a)]. We represent both each block loss $g_T$ and the exact physical entropy production $\mathcal{I}(r)$---retaining the coherent Lamb-shift contribution $-i\Tr([B_{\rm LS}, r]\log m)$ via total stationarity $\mathcal{L}_* m = 0$---as $ds/s$-integrated resolvent-weighted Hilbert--Schmidt squares, linked by a Plancherel--Mellin isometry to modular commutation defects $d(O) = \max_{F=O,O^\dagger}\|FV - V m^{-z} F m^z\|_2$ ($z=1/2+it$). Rather than deleting interacting sites one by one (which incurs quadratic body-size factors), we expand modular ratios on all marginals simultaneously and replace entire interaction supports in a single generation step, yielding the linear-$k$ CAT bound~\eqref{eq:thm1-cat}. Comparing physical jump residuals against single-site losses via dyadic spectral projections and Gaussian (or $\sinc^4$) energy filters, combined with unscaled Ces\`aro time averaging for Davies degeneracies even at $\beta=0$, establishes~\eqref{eq:thm1-cmlsi} for faithful inputs; regularization $(1-\delta)r + \delta m$ and analytic Hermitian perturbation theory extend all bounds to singular states. The complete proof is given in Appendix~\ref{app:thm1}.

\subsection{Modular Dobrushin Contraction and Arbitrary-Temperature Weak Coupling}

The resolvent framework extends beyond the ultra-high-temperature window of Theorem~\ref{thm:universal} through a modular Dobrushin contraction criterion valid at arbitrary finite inverse temperature $\beta$ (Appendices~\ref{app:dobrushin} and~\ref{app:weak}). Defining projected resolvent influences along arbitrary site-deletion chains, uniform contraction $\nu < 1$ implies $C_{\rm CAT} \le (1-\nu)^{-2}$ directly for any faithful Gibbs state (Theorem~\ref{thm:dobrushin-proj}), and together with uniform finite modular locality bounds yields a positive sum-convention CMLSI rate for Gaussian CKG, Metropolis CKG, and Metropolis Davies (Corollary~\ref{cor:dobrushin-cmlsi}).

We certify this criterion in two complementary perturbative regimes:
\begin{enumerate}
\item \emph{Enlarged high-temperature interval (Appendix~\ref{app:dobrushin}, Theorem~\ref{thm:dobrushin-certified}).} For every fixed $k \ge 2$ and $\beta k J \le 0.01\sqrt{2/k}$ (giving $\beta J \le 0.005$ for two-body interactions, enlarging the Theorem~\ref{thm:universal} threshold by more than four orders of magnitude), an exact 34-term Lagrange-inversion rational certificate yields $\nu(k) < 0.849904339$ and $C_{\rm CAT} < 44.39 < 50$ [Fig.~\ref{fig:entropy-decay}(b)], together with sum-convention CMLSI rates $c(k) > 0$ uniform in $n, q$, and $\dim R$.
\item \emph{Arbitrary finite temperature under weak coupling (Appendix~\ref{app:weak}, Theorem~\ref{thm:weak-coupling}).} For $H = \sum_i h_i + \lambda \sum_X v_X$ with interaction bound $J_V = \max_i \sum_{X\ni i}\|v_X\|_\infty$ and arbitrarily large single-site polarization $B_0 = \frac{\beta}{2}\max_i \osc(h_i) < \infty$, weighted conditional expectations and thermal-copy swaps certify $C_{\rm CAT} \le 16/9$ and sum-convention CMLSI rates $c(k, B_0) > 0$ uniform in $n, q$, and $\dim R$ whenever $\beta|\lambda| J_V \le \epsilon_0(k, B_0) = \frac{10^{-14}}{6k^2}\exp[-56k-(40k+8)B_0]$. While this certified radius shrinks exponentially in $k B_0$ (and yields sum rates decaying rapidly with $B_0$), it establishes complete relative-entropy stability around arbitrarily cold polarized product equilibria. At zero field ($B_0=0$), the Curie--Weiss model on odd volumes proves that no uniform threshold for the two-body qubit class $J_V \le 1$ can exceed $\lambda_0(\beta) \le 1/\beta$ [Fig.~\ref{fig:entropy-decay}(c); Theorem~\ref{thm:curie-weiss}].
\end{enumerate}

\subsection{Static Quantum Hamming Transport and Gibbs-Tilt Concentration}

Complete approximate tensorization directly yields static optimal-transport and concentration bounds on arbitrary noncommuting hypergraphs. Under the quantum Hamming Wasserstein-1 distance $W_1(\rho,\sigma)$ dual to observables $F$ with unit single-site oscillation $\max_i \inf_{A_i = E_i A_i} 2\|F - A_i\|_\infty \le 1$~\cite{DePalmaRouze2021}, Theorem~\ref{thm:transport} in Appendix~\ref{app:transport} proves via a thermal-copy swap estimate that whenever CAT holds with constant $C > 0$ and the field-weighted interaction norm for $H = \sum_i h_i^0 + \sum_{1\le |X|\le k} v_X$ obeys $z = k\beta \max_i \sum_{X\ni i}\|v_X\|\exp(\frac{\beta}{2}\sum_{j\in X}\osc(h_j^0)) \le 1/50$ (reducing to $\beta k J \le 1/50$ at zero single-site field and covering Theorems~\ref{thm:universal}, \ref{thm:dobrushin-certified}, and~\ref{thm:weak-coupling}), every state $\rho$ satisfies
\begin{equation}
\label{eq:w1-transport}
\begin{aligned}
W_1(\rho,\sigma) &\le \sqrt{8 C n D(\rho \Vert \sigma)}, \\
\Tr\exp(\log\sigma + t F) &\le e^{C n L^2 t^2}
\end{aligned}
\end{equation}
for centered observables of Lipschitz constant $L$, yielding $W_1(\rho,\sigma) \le \sqrt{16 n D(\rho \Vert \sigma)}$ throughout Theorem~\ref{thm:universal}. Appendix~\ref{app:transport} also distinguishes Gibbs exponential tilting from direct spectral projection: Gaussian spectral tails follow under an additional locality condition on $F$, whereas a nonlocal Lipschitz observable $O = \sum_j Z_j + X^{\otimes n}$ exhibits an $\Omega(n^{-2})$ spectral tail even for the non-interacting polarized product Gibbs state of $H = -\sum_j Z_j$ at any fixed $\beta > 0$ (which satisfies product CAT with $C = 1$).

\section{Bath-Dependent Passive Storage and Nonresonant Collapse}
\label{sec:storage}

Theorem~\ref{thm:universal} guarantees that Gaussian CKG, Metropolis CKG, and Metropolis Davies all erase joint relative entropy with an isolated reference at an $O(1)$ exponential rate in the high-temperature regime. For any logical qubit encoded into $n$ physical qubits, CMLSI together with Pinsker's inequality implies that entanglement fidelity decays as
\begin{equation}
\label{eq:cmlsi-lifetime-bound}
F_e(t) \le \frac{1}{4} + \sqrt{n(\log 2 + \beta J)}\,e^{-\kappa t/2},
\end{equation}
capping the high-fidelity passive storage lifetime at $O(\log n)$. We now show that this upper bound is attainable by exact Davies dynamics on a shared two-dimensional Hamiltonian on which both CKG samplers break entanglement in $O(1)$ time, and then prove that generic spectral nonresonance collapses exact Davies qubit lifetimes all the way to $\Theta(1/n)$.

\subsection{Logarithmic Storage versus Bounded-Time Entanglement Breaking on a Shared 2D Hamiltonian}

For a quantum channel $\Phi$, write $J(\Phi) = (\Phi \otimes \id)\Psi_{d_{\rm in}}$ for its normalized Choi state, $F_e = \Tr[\Psi_d J(\mathcal{D}\Phi_t\mathcal{E})]$ for the entanglement fidelity of a $d$-dimensional logical encoding $(\mathcal{E},\mathcal{D})$, and $Q, Q_2, P$ for the unassisted quantum, two-way classically assisted quantum, and private capacities per channel use (with base-two logarithms). All dynamics below use the unit-rate convention.

\begin{theorem}[Shared-Hamiltonian bath-resolution separation]
\label{thm:storage}
For every strength bound $J > 0$, inverse-temperature bound $0 \le b < \infty$, and all sufficiently large $n$, there exists a connected, noncommuting qubit Hamiltonian $H$ on the two-dimensional square lattice of interaction strength at most $J$, body size $k \le 6$, and fixed spatial range such that, simultaneously for all $0 \le \beta \le b$:
\begin{enumerate}
\item Metropolis Davies preserves one logical qubit up to a common time $T_n = \Omega(\log n)$ with entanglement fidelity $F_e > 0.99$ and unassisted quantum capacity $Q > 0.8$ qubits per block use. Consequently $Q_2 > 0$, the channel is not positive under partial transpose (NPT), neither entanglement breaking nor antidegradable, and its high-fidelity qubit lifetime is $\Theta(\log n)$.
\item Both Gaussian CKG and Metropolis CKG are entanglement breaking for all $t \ge t_0(b, J)$, where $t_0(b,J) = O(1)$ depends only on $b$ and $J$ (independent of $n$). Consequently $Q = Q_2 = P = 0$ and $F_e \le 1/2$ for every qubit code.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:storage} demonstrates that uniform CMLSI does not fix entanglement-breaking times or passive quantum capacity: even at $\beta=0$ or inside the Theorem~\ref{thm:universal} window $6bJ \le c_0$, two KMS-symmetric Gibbs samplers with the identical Hamiltonian and Gibbs state separate maximally between $\Theta(\log n)$ quantum storage (saturating~\eqref{eq:cmlsi-lifetime-bound}) and $O(1)$ entanglement breaking. This reverses the cold-phase ordering observed on the perturbed four-dimensional toric code~\cite{Wang2026a}, where a quasi-local Gaussian bath preserves encoded qubits exponentially long while exact Davies dephases them rapidly.

The separation in Theorem~\ref{thm:storage} is a rigorous existence result exploiting exact secular frequency resolution. Specifically, the construction preserves exact twofold logical degeneracies across five-qubit stabilizer sectors, scales interaction couplings downward with $n$ so that the full $n$-qubit CKG Choi state stays within a separable ball of radius $(u/4)^n$ around decoupled single-site fields, and relies on exact Davies projection onto arbitrarily closely spaced Bohr frequencies. As Theorem~\ref{thm:nonresonant} immediately establishes, lifting these spectral degeneracies by an arbitrarily small generic perturbation collapses the Davies high-fidelity lifetime discontinuously from $\Theta(\log n)$ to $\Theta(1/n)$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_passive_storage.pdf}
\caption{Bath-resolution passive storage separation and nonresonant Davies collapse. (a)~Five-qubit stabilizer block coupled to a root/record clock ($k \le 6$) and seven-qubit benchmark at $\beta=0.002$ (sum-rate convention): Metropolis Davies achieves $F_e = 0.9947 > 0.99$ and coherent information $I_c = 0.9440 > 0.8$ bits at $t_{\rm sum}=0.008$, whereas both Gaussian and Metropolis CKG Choi states lie strictly inside their certified separable balls at $t_{\rm sum}=2$. (b)~Exact nonresonant ($M=1$) Metropolis Davies transition on the four-level benchmark spectrum $(0,1,4,10)$ at $\beta=0.23$, exhibiting a sharp threshold $t_{\rm PPT} = t_{\rm EB} = 2.8016$ separating NPT entangled channels from PPT=EB channels (Theorem~\ref{thm:nonresonant}). (c)~Scaling panorama across system size $n$, contrasting resonant 2D Davies qubit storage $\Theta(\log n)$ and exact CKG uniform classical bit storage $\Theta(\log n)$ against $O(1)$ EB thresholds and generic nonresonant ($M=1$) Davies qubit collapse $\Theta(1/n)$.}
\label{fig:passive-storage}
\end{figure*}

\noindent\textit{Proof strategy.}---A five-qubit stabilizer block encodes one logical qubit into 16 rank-two syndrome sectors $P_s$ with distinct syndrome changes for all 15 single-qubit Pauli errors [Fig.~\ref{fig:passive-storage}(a)]. By coupling the syndrome projectors to a two-dimensional binary clock network and redundant record qubits via six-body root terms and $n$-dependent small perturbations, every syndrome jump shifts the local auxiliary eigenbasis along a $\lambda$-dependent Schur-complement hierarchy without disturbing the logical doublet. Under exact Metropolis Davies, distinct sector energies force block-diagonal logical transport, allowing a terminal syndrome-history readout and Hoeffding majority vote to reconstruct the cumulative Pauli frame with error below $0.01$ up to $T_n = \Theta(\log n)$, yielding $I_c > 0.8$ bits and $Q > 0.8$ via the Lloyd--Shor--Devetak coding theorem~\cite{Devetak2005}. Simultaneously, for sufficiently small $n$-dependent couplings, continuity of the CKG frequency kernel keeps both CKG Choi states inside the product separable ball around uncoupled single-site fields for all $\beta \in [0,b]$. Full details are given in Appendix~\ref{app:storage}.

\subsection{Generic Nonresonant Davies Collapse: PPT--EB Equivalence and \texorpdfstring{$\Theta(1/n)$}{Theta(1/n)} Lifetime}

We next analyze exact Metropolis Davies dynamics on generic noncommuting Hamiltonians without accidental Bohr-frequency degeneracies. Let $D = q^n$, assume simple energy eigenvalues $\varepsilon_a$, and define the maximum multiplicity of a nonzero directed energy gap
\begin{equation}
\label{eq:gap-mult}
M = \max_{\nu \ne 0} \#\{(a,b) : \varepsilon_a - \varepsilon_b = \nu\}.
\end{equation}
In generic interacting families with symmetries lifted, $M = 1$ (an explicit local perturbative realization is established in Appendix~\ref{app:ckg-poles}).

\begin{theorem}[All-temperature PPT--EB equivalence and lifetime law for nonresonant Davies]
\label{thm:nonresonant}
Fix local dimension $q \ge 2$, body size $k \ge 1$, interaction strength bound $J > 0$, and any finite inverse temperature $\beta \ge 0$. For every $k$-local Hamiltonian~\eqref{eq:hamiltonian} with simple levels and $M = 1$, the unit-rate Metropolis Davies channel $\Phi_t = e^{t\mathcal{L}_*}$ satisfies:
\begin{enumerate}
\item $\Phi_t$ is PPT if and only if $\Phi_t$ is entanglement breaking at every $t > 0$.
\item The common threshold satisfies $t_{\rm PPT} = t_{\rm EB} = \Theta(1)$ uniformly in $n$ (with $\log q \le t_{\rm PPT} = t_{\rm EB} \le \max(t_1, C/r_0)$, where $t_1, C, r_0 > 0$ depend only on $q, k, J, \beta$).
\item For any fixed logical dimension $2 \le d \le D$ and target fidelity $1/d < f < 1$, the passive $d$-dimensional storage lifetime at fidelity $f$ scales as $\Theta(1/n)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:nonresonant} holds at \emph{every} finite inverse temperature $\beta \ge 0$ without any high-temperature restriction, and separates two operational timescales by a factor of $n$ [Fig.~\ref{fig:passive-storage}(b)--(c)]: usable high-fidelity quantum storage collapses in $\Theta(1/n)$ time as soon as a single nonzero-frequency jump occurs anywhere in the system, while residual Choi entanglement persists up to $t_{\rm PPT} = t_{\rm EB} = \Theta(1)$ and vanishes without any bound-entangled (PPT-non-EB) phase (cf.\ the finite-dimensional PPT-collapse dichotomy of Ref.~\cite{Eriksson2026}). The spectral assumption $M=1$ is sharp: in Appendix~\ref{app:nonresonant}, we also prove a repeated-gap EB bound for $M \le D^{1-\xi}$ at sufficiently high temperature, and construct an explicit 13-qubit local Hamiltonian realizing a nine-level limit with $M=4$ whose Metropolis Davies channel is strictly PPT yet provably entangled (non-EB).

\noindent\textit{Proof strategy.}---When $M=1$, every nonzero-frequency jump has rank at most one and zero-frequency jumps are diagonal, so the partially transposed Choi matrix $D J(\Phi_t)^\Gamma$ decomposes into $2\times 2$ blocks with diagonals $P_{ij}, P_{ji}$ and strictly positive off-diagonal coherences $c_{ij} = \exp[-t(r_i + r_j + \|v_i - v_j\|^2)/2]$. A Gaussian-overlap representation of $c_{ij}$ averaged over independent uniform phases constructs an explicit separable state matching every off-diagonal coherence, leaving a nonnegative diagonal remainder precisely when the PPT inequality $c_{ij} \le \sqrt{P_{ij}P_{ji}}$ holds. Weyl orthogonality and commutator energy bounds yield exit rates $r_j \ge n r_0$, forcing $F_e \le d^{-1} + (1-d^{-1})e^{-n r_0 t}$ while the no-jump branch gives $F_e \ge e^{-nt}$ and $t_{\rm PPT} \ge \log q$. Finally, a $2 \to 4$ Weyl hypercontractivity bound, secular averaging, reverse $L^p$ extrapolation across $p=0$, and Metropolis path reweighting yield a uniform population lower bound $P_{ij}(t) \ge e^{-Cn}$ for $t \ge t_1$, certifying PPT and EB by $t = \max(t_1, C/r_0) = O(1)$. Full details appear in Appendix~\ref{app:nonresonant}.

\subsection{Exact CKG Entanglement Breaking, Classical Storage, and Local Decoupling}

Appendix~\ref{app:ckg-eb} complements Theorems~\ref{thm:storage} and~\ref{thm:nonresonant} by characterizing high-temperature entanglement breaking and post-EB information retention for exact CKG dynamics without fine-tuning. Using a Haar-moment separable ball and a Dyson polymer expansion of connected Choi components, Theorem~\ref{thm:ckg-eb} proves volume-independent $O(1)$ entanglement breaking for exact CKG on one-dimensional chains, bounded-width strips, and arbitrary graphs obeying a uniform bound on the total weight of commutator components meeting each site.

On arbitrary $k$-local hypergraphs at fixed $k$ and small $k\beta J$, Theorem~\ref{thm:ckg-classical} establishes a sharp quantum-versus-classical contrast in the unit-rate convention [Fig.~\ref{fig:passive-storage}(c)]: a uniform classical bit can still be stored for $\Theta(\log n)$ time at any fixed error $0 < \epsilon < 1/2$, whereas any encoder whose marginal outside a subset of $b \ge 1$ sites is independent of the input decouples in diamond norm to accuracy $\delta > 0$ within time $O(1 + \log b + \log(1/\delta))$ [eq.~\eqref{eq:g-decoupling}]. In particular, for a logical qubit ($d=2$), preserving entanglement fidelity $F_e$ up to time $t$ under exact CKG requires $b \ge \frac{1}{2}(F_e - 1/4) e^{\lambda t}$, forcing any logarithmic-time qubit code to spread input dependence across polynomially many sites---in direct contrast to the five-qubit local encoding succeeded by exact Davies in Theorem~\ref{thm:storage}.

\section{Structural and Analytic Obstructions}
\label{sec:obstructions}

Our final pair of main results delimits both the functional-inequality methods used in Sec.~\ref{sec:entropy} and the quasi-local / cluster-expansion methods used to analyze exact CKG channels in Sec.~\ref{sec:storage}.

\subsection{Infinite-Temperature Functional Obstructions and the Ferromagnetic TFIM Phase Boundary}

Let $\alpha_\Lambda^{\rm Gauss}$ denote the optimal Pauli sum-convention CMLSI constant of the Gaussian CKG generator on a finite graph $\Lambda$, and consider the ferromagnetic transverse-field Ising model $H_\Lambda = -\sum_{\{i,j\}\in E} Z_i Z_j - g\sum_{i\in\Lambda} X_i$ on free $D$-dimensional cubes ($D \ge 2$, $g \ge 0$, inverse critical temperature $\beta_c(g)$).

\begin{proposition}[Complete $L^2$/R\'enyi-2 obstructions and ferromagnetic TFIM bounds]
\label{prop:obstructions}
\leavevmode
\begin{enumerate}
\item At $\beta=0$, independent single-qubit replacement $\sum_i (E_i - \id)$ satisfies unit-rate CMLSI with constant $1$, yet the conditional Gross ($L^2$ LSI) inequality and contractive amalgamated $L^2 \to L^p$ hypercontractivity with positive initial slope fail already on a single qubit ($n=1$). The optimal one-qubit sandwiched R\'enyi-2 decay rate with the actual reference marginal is $3/(2\log 4)$, and even after optimizing over all reference marginals $\omega$, no positive sandwiched R\'enyi-2 decay rate holds uniformly in volume $n$.
\item For the ferromagnetic TFIM on the free $16 \times 16$ square lattice at $(\beta, g) = (0.30, 0.10)$---strictly inside the disordered phase, since $\beta_c(g) \ge (\log 2)/2 \approx 0.3466$---any admissible CAT constant obeys $C_{\rm CAT} > 2.0917936$.
\item Uniformly over free $D$-dimensional cubes ($D \ge 2$) and $0 \le \beta < \beta_c(g) < \infty$, the uniform CAT constant and Pauli sum-convention Gaussian CKG CMLSI infimum $\alpha_{\rm CMLSI}^{\rm Gauss}$ satisfy
\begin{equation}
\label{eq:tfim-critical}
\begin{aligned}
C_{\rm CAT} &\ge \bigl[2D(\beta_c(g) - \beta)\bigr]^{-1}, \\
\alpha_{\rm CMLSI}^{\rm Gauss} &\le K(\beta_c(g))\, 2D(\beta_c(g) - \beta),
\end{aligned}
\end{equation}
with explicit $K(\beta) = 12 e^{2x^2}(1 + \erf x)^2$, $x = \beta(g+4D)$. Moreover, for $g > 2D$ one has $\beta_c(g) = \infty$, yet modular operator norms $\|\sigma^{-1/2} Z_o \sigma^{1/2}\|_\infty$ grow exponentially in volume on dyadic cubes for $\beta > 2 C_D/\sqrt{g}$ ($C_2 = 256$).
\end{enumerate}
\end{proposition}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_obstructions.pdf}
\caption{Functional-inequality, phase-boundary, and complex-analytic obstructions. (a)~Infinite-temperature ($\beta=0$) reference-correlated scaling across $n$ (Proposition~\ref{prop:obstructions}): the conditional Gross ratio $D/\mathcal{E}$ diverges logarithmically, the amalgamated norm $A_{2,4}(T_{0.4}F)$ grows polynomially above unity, and the sandwiched R\'enyi-2 decay rate collapses to zero. (b)~Exponential volume growth of single-site modular dominance ($E_o m \le C m$ at $\beta=1024, J\le 4$) and strong-field paramagnetic modular norms ($\beta=256, g=8$, where $\beta_c=\infty$) on dyadic $2^j \times 2^j$ squares ($n=4,16,64,256$), alongside the certified disordered-phase $16\times 16$ TFIM bound $C_{\rm CAT} > 2.0917936$ (Appendix~\ref{app:functional}). (c)~Complex coupling plane $z \in \C$ for exact CKG at $\beta=2$: nonremovable coherent Lamb-shift poles at $|z_p| = O(1/(\beta L))$ march toward the origin as $L$ increases, with verified nonzero switch-model residues for both Gaussian and Metropolis CKG at $L=2,3$ (Theorem~\ref{thm:ckg-poles}).}
\label{fig:obstructions}
\end{figure*}

Part~(1) of Proposition~\ref{prop:obstructions} [Fig.~\ref{fig:obstructions}(a)] demonstrates why the $L^2$/R\'enyi-2 transport-and-tensor-power methods that prove ordinary MLSI~\cite{ChenDingLu2026a,Goel2026b} cannot be lifted directly to CMLSI (complementing recent observations on entanglement-enhanced depolarizing dissipation~\cite{Goel2026a}), motivating the direct relative-entropy Bregman framework of Sec.~\ref{sec:entropy}. Part~(2) shows via an exact rational Taylor enclosure on Griffiths-reduced two-spin correlations that the universal high-temperature constant $C_{\rm CAT} < 2$ of Theorem~\ref{thm:universal} already breaks down strictly inside the disordered phase of the 2D TFIM (where ordinary Gaussian CKG MLSI holds~\cite{ChenDingLu2026b}). Part~(3), together with Theorem~\ref{thm:modular-growth} in Appendix~\ref{app:functional} [Fig.~\ref{fig:obstructions}(b)], establishes that single-site modular operator bounds grow exponentially at low temperature even without a finite-temperature phase transition ($\beta_c(g)=\infty$), and that independent boundary dimers obstruct uniform block Dobrushin contraction at any $\beta > 0$---pinpointing the exact scope boundary of the modular locality assumptions in Appendix~\ref{app:dobrushin}. Complete proofs appear in Appendix~\ref{app:functional}.

\subsection{Exact CKG Locality Breakdown, Shrinking Lamb-Shift Poles, and Choi-Expansion Obstructions}

While Theorem~\ref{thm:ckg-eb} proves high-temperature $O(1)$ entanglement breaking for exact CKG in one dimension and under bounded commutator weights, extending cluster-expansion proofs to general noncommuting Hamiltonians in two and three dimensions encounters fundamental analytic and locality obstructions.

\begin{theorem}[Locality, complex-singularity, and Choi-expansion obstructions for exact CKG]
\label{thm:ckg-poles}
Fix any interaction bound $J_0 > 0$, inverse temperature $0 < \beta < \infty$, and either Gaussian or Metropolis CKG in the sum-rate convention. There exist families of finite-range, bounded-degree qubit Hamiltonians with interaction strength $J \le J_0$ exhibiting the following obstructions:
\begin{enumerate}
\item \emph{Support-decomposition failure and nonremovable Lamb-shift poles.} In two dimensions with $k \le 5$ and interaction diameter at most $2$, every support decomposition $\mathcal{L}_* - \mathcal{L}_0 = \sum_T \mathcal{K}_T$ of the exact CKG generator has unbounded exponential weight $\sup_i \sum_{T \ni i} e^{\mu |T|} \|\mathcal{K}_T\|_\diamond$ for every $\mu > 0$. Moreover, for arbitrarily large linear size $L$, complex coupling continuation $H \mapsto zH$ produces coherent Lamb-shift poles at $|z_p| \le 4\pi/(\beta \gamma L)$ ($\gamma = J_0/16$) that are nonremovable singularities of both the channel $e^{t\mathcal{L}_*(z)}$ and its Choi matrix at every $t > 0$.
\item \emph{Super-exponential jump growth.} In two dimensions with $k = 2$, the analytic continuation of individual CKG jump operators attains norm $e^{\Omega(n^2)}$ on polydiscs of any fixed positive radius about zero.
\item \emph{Breakdown of connected Choi cluster criteria.} In three dimensions ($k \le 3$) and two dimensions ($k \le 13$), the connected Choi cluster-expansion weights $w_S$ of Eq.~\eqref{eq:i-8} violate the connected-weight smallness condition $\sup_i \sum_{S\ni i} w_S \le 1/2$ (and hence the stronger weighted cluster condition $\sup_i \sum_{S\ni i} 2^{|S|-1} w_S \le 1/2$ used in Appendix~\ref{app:ckg-eb}) at $t_* = \log(12)/(4c_0)$ (with $c_0 = f(0)$ the zero-frequency CKG rate of Appendix~\ref{app:ckg-poles}), and for every finite $t \ge t_*$ and $\beta_0 > 0$ these sums are unbounded over system volume and $0 < \beta < \beta_0$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ckg-poles} uncovers an unexpected structural barrier in exact noncommutative Gibbs sampling [Fig.~\ref{fig:obstructions}(c)]. Because the coherent Lamb shift~\eqref{eq:lindbladian} carries a $\tanh(\beta(E_a - E_b)/4)$ factor whose poles sit at $z\beta\Delta E = \pm 2\pi i$, a local two-dimensional square-clock Hamiltonian of side $L$ and energy width $\Theta(L)$ creates a resonant eigenvalue pair whose residue in $-i\,\mathrm{ad}_{B_{\rm LS}}$ has nonzero eigenvalue, driving the channel spectral radius to infinity along a ray approaching $|z_p| = O(1/(\beta L))$ for every positive time $t > 0$. Consequently, no uniform holomorphic coupling polydisc exists for exact CKG channels in $D \ge 2$, and standard connected-Choi smallness tests break down at arbitrarily high temperature in both two and three dimensions. As emphasized in Appendix~\ref{app:ckg-poles}, failure of these sufficient cluster criteria leaves general high-temperature $O(1)$ entanglement breaking for exact CKG in $D \ge 2$ an open problem rather than refuting it.

\noindent\textit{Proof strategy.}---The 2D square-clock Hamiltonian maps onto an integrable $\mathfrak{su}(2)$ spin-$L^2/2$ representation on order ideals of the $L\times L$ square, giving exact transition amplitude $(i\sin(\gamma t/L))^{L^2}$ ($\gamma = J_0/16$) and a residue-controlled $e^{-\Theta(L)}$ off-diagonal drift response that defeats any exponential support weight in $L^2$ sites. Generic real-symmetric perturbations isolate a unique resonant gap $\Delta' > E_+/2$ free of odd-multiple cancellations; real qubit Weyls $\{I,X,Z,XZ\}$ enforce complex symmetry of $M(z)$ and a nonzero antisymmetric residue in $B_{\rm LS}$, forcing an essential singularity of $e^{t\mathcal{L}_*(z)}$ at $|z_p| = O(1/(\beta L))$ for every $t>0$. For part~(3), connected Choi smallness implies exponential probability bounds on active spin patterns, which contradict exact semigroup commutation $\Phi_t \mathcal{L}_* = \mathcal{L}_* \Phi_t$ via a 3D one-jump reflection Hamiltonian and a 2D marker-cell no-jump transition. Full proofs appear in Appendix~\ref{app:ckg-poles}.

\section{Discussion and Open Problems}
\label{sec:discussion}

Taken together, our results map out a four-way architecture linking complete entropy decay, bath frequency resolution, spectral multiplicity, and analytic locality for noncommuting quantum spins. First, complete approximate tensorization and uniform CMLSI hold universally across arbitrary high-temperature interaction hypergraphs and arbitrary-temperature weak-coupling regimes for both CKG and exact Davies dynamics (Theorem~\ref{thm:universal} and Appendices~\ref{app:thm1}--\ref{app:weak}), provided one abandons $L^2$/R\'enyi-2 inequalities (Proposition~\ref{prop:obstructions}) in favor of direct relative-entropy Bregman resolvents and whole-support elimination. Second, uniform CMLSI sets an $O(\log n)$ ceiling on passive qubit storage but leaves the actual lifetime governed by bath resolution and spectrum: exact Davies can saturate $\Theta(\log n)$ storage on a fine-tuned shared 2D family where CKG is $O(1)$ entanglement breaking (Theorem~\ref{thm:storage}), yet collapses to $\Theta(1/n)$ qubit lifetime with exact $\mathrm{PPT}\Leftrightarrow\mathrm{EB}$ at all $t>0$ whenever nonzero directed gaps are nondegenerate (Theorem~\ref{thm:nonresonant}). Third, exact CKG dynamics itself resists analytic and polymer-expansion locality proofs in two and three dimensions because coherent Lamb-shift poles shrink as $O(1/(\beta L))$ (Theorem~\ref{thm:ckg-poles}).

Independent rational-arithmetic certificates (including a 32-term Lagrange-inversion verification of the enlarged modular Dobrushin threshold complementing the 34-term table in Appendix~\ref{app:dobrushin}), finite-size matrix identities, seven-qubit Davies-versus-CKG benchmarks, the four-level $M=1$ Metropolis Davies threshold, an auxiliary nine-level $M=4$ strict PPT-entangled Davies construction, $16\times 16$ TFIM enclosures, odd-size square-clock drift-response derivative residues, and nonzero switch-model Lamb-shift residues at $L=2,3$ are reproducibly checked by the accompanying deterministic verification script.

Three concrete open problems stand out immediately from this picture:
\begin{enumerate}
\item \emph{Nonperturbative complete entropy decay.} Can a refinement of the Bregman-resolvent framework---avoiding the single-site modular norm blowup of Proposition~\ref{prop:obstructions} and Theorem~\ref{thm:modular-growth}---certify uniform CMLSI across a nonperturbative disordered phase in $D \ge 2$ (such as the 2D TFIM below $\beta_c$) or improve the exponential $B_0$-scaling of Appendix~\ref{app:weak} to order-one stability under strong polarizing fields?
\item \emph{Higher-dimensional exact CKG entanglement breaking.} Does exact high-temperature CKG become entanglement breaking in $O(1)$ time on arbitrary finite-range noncommuting lattices in $D \ge 2$ via a nonanalytic method that bypasses the shrinking Lamb-shift poles and Choi cluster-expansion obstructions of Theorem~\ref{thm:ckg-poles}?
\item \emph{Finite-resolution passive storage.} Does any finite-energy-resolution (non-secular) Gibbs sampler retain a super-constant quantum storage separation over CKG on a shared high-temperature Hamiltonian, or does bounded frequency resolution force a sharp collapse analogous to Theorem~\ref{thm:nonresonant}?
\end{enumerate}

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\onecolumngrid
\appendix
\makeatletter
\@addtoreset{theorem}{section}
\renewcommand{\thetheorem}{\thesection.\arabic{theorem}}
\let\c@proposition\c@theorem
\let\theproposition\thetheorem
\let\c@corollary\c@theorem
\let\thecorollary\thetheorem
\let\c@lemma\c@theorem
\let\thelemma\thetheorem
\makeatother
\numberwithin{equation}{section}
\section{Complete Proof of Theorem~\ref{thm:universal}, Exponential-Moment and One-Body Extensions, and Linear-in-\texorpdfstring{$\beta$}{beta} Sharpness}\label{app:thm1}

\paragraph*{Proof strategy.}
The proof first rewrites both single-block relative entropy losses $g_T$ and physical entropy dissipation $\mathcal{I}$ as Bregman-resolvent variational squares, while a Mellin isometry translates marginal discrepancies $e_{PQ}$ into $L^2(w\,dt)$ controls on Hilbert--Schmidt modular defects $d(O)$.
Combining common marginal support expansions, strip derivatives for resolvent multipliers, and whole-support block elimination across generations yields complete approximate tensorization~\eqref{eq:a-CAT}, after which double-resolvent dyadic row-spectrum estimates bound real-time propagation and Gaussian or sinc-regularized filtering errors uniformly in $n,k,q,\dim R$.
Finally, Cauchy--Schwarz for CKG channels and Ces\`aro gap averaging for Davies generators compare the filtered dissipation with the physical unit-rate dissipation $\mathcal{I}_{\mathrm{unit}}$, while a direct local energy-basis decomposition and a perturbative entangled state construction establish the finite-$\beta$ one-body rates and linear-in-$\beta$ sharpness, respectively.

\begin{corollary}[Exponential moment]\label{cor:expmom}
Without a uniform bound on body size, let $l\ge 1$ and suppose
\begin{equation}\label{eq:a-H}\tag{H}
\theta = \frac{l}{\epsilon}\sup_i \sum_{X\ni i} e^{2|X|/l}\beta\|h_X\| \le 1.
\end{equation}
Then $C_{\mathrm{CAT}} \le (1 - 0.022\theta)^{-2} \le 1 + 0.046\theta < 2$. Put $L_q = \log(2ql)$ and $M^2 = \max(1, 10^{-4}\sqrt{L_q})$. Take $C = C_0$ for $L_q \le 10^8$ and $C = C_1$ otherwise.
\begin{center}
\normalfont
\begin{tabular}{@{}lrr@{}}
\toprule
Dynamics & $C_1$ & $b_*$ \\
\midrule
Gaussian CKG & $2\pi\sqrt{2\pi}\,M e^{(4M+1)^2/2}$ & $1$ \\
Metropolis CKG & $2\pi\sqrt{2\pi}\,M e^{4M+1/2}$ & $1$ \\
Metropolis Davies & $4\pi M^2 e^{4M+1/2}$ & $1$ \\
General Davies & $8\pi M^2 e^{16M^2}/c_*$ & $\min(1,c_*)$ \\
\bottomrule
\end{tabular}
\end{center}
Then
\[
\kappa_{\mathrm{unit}} \ge \frac{1}{8C}, \quad
\kappa_{\mathrm{sum}} \ge \frac{q^2}{8C} \ge
\min\left\{\frac{1}{2C_0}, \frac{b_*}{2}
e^{-0.0022\sqrt{\log(4l)} - 0.0022^2/8}\right\}.
\]
\end{corollary}

\begin{corollary}[One-body systems at all finite $\beta$]\label{cor:onebody}
For $k=1$ at every finite $\beta \ge 0$, $C_{\mathrm{CAT}} = 1$ and $\kappa_{\mathrm{unit}} \ge \lambda$ with $b = 2\beta J$.
\begin{center}
\normalfont
\begin{tabular}{@{}lr@{}}
\toprule
Dynamics & $\lambda$ \\
\midrule
Gaussian CKG & $e^{-b-(b+1)^2/4}/\sqrt{2}$ \\
Metropolis CKG & $e^{-b}\max\{e^{-(b+1)^2/4}/\sqrt{2},\, e^{-b-1/2-1/\sqrt{2\pi}}\}$ \\
Metropolis Davies & $e^{-b}$ \\
General Davies & $c_* e^{-b-b^2/2}$ \\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proposition}[Linear-in-$\beta$ sharpness]\label{prop:linear}
If $H$ is not a sum of one-site terms and a scalar, there exist a reference $R \simeq \mathbb{C}^q$ and a faithful state $r$, independent of $\beta$ and entangled across $\Lambda:R$, for which $D_\Lambda/\sum_i g_i = 1 + c_H\beta + O(\beta^2)$, $c_H > 0$. Hence $C_{\mathrm{CAT}} = 1 + \Theta(\beta)$ as $\beta \downarrow 0$.
\end{proposition}

\subsection{Entropy losses and dissipation as squares}\label{app:sec-squares}

Take $r > 0$. Suppress reference identities and pad deleted sites by maximally mixed factors. Use $\langle X, Y \rangle = \Tr X^\dagger Y$. For $P, Q > 0$ and left and right multiplications $L_P, R_Q$ put
\[
\begin{gathered}
\mathscr{J}_{P,Q} = L_P + s R_Q, \quad
T_A(P,Q;s) = \mathscr{J}_{P,Q}^{-1}(PA), \quad
X(P,Q;s) = T_I(P,Q;s), \\
f(s) = (1+s)^{-1}, \quad a(s) = s f(s)^2.
\end{gathered}
\]
One state means $P = Q$. Resolvent norms use $ds/s$ on $(0,\infty)$. In mixed eigenbases $X_{ab} = p_a\langle a|b\rangle/(p_a + s q_b)$, hence $\int (X - fI)\,ds/s = \log P - \log Q$. The maximum of
\[
2\Re\langle Y, PA \rangle - \|Y\|_{P,Q;s}^2, \quad
\|Y\|_{P,Q;s}^2 = \|\sqrt{P}\,Y\|_2^2 + s\|Y\sqrt{Q}\|_2^2
\]
occurs at $T_A$ with loss $\|Y - T_A\|_{P,Q;s}^2$. Freezing the optimizer gives the tangent by linearity in $P, Q$. Locally uniformly, $T_A = A + O(s)$ at zero and $O(1/s)$ at infinity, also after differentiating the remainders.

\paragraph*{Block losses.}
For marginal states $P, p_0$ set $Q = E_T P$, $q_0 = E_T p_0$. Integrate the maximum for $A = I$ minus $f\Tr P$ to obtain $D(P\Vert Q)$. By the definition of block entropy losses, its tangent remainder at $p_0$ is $g_T$. Thus
\[
\begin{gathered}
Z = X(P,Q;s) - X(p_0,q_0;s), \quad
J_T = \mathscr{J}_{P,Q} Z = P(I - X(p_0,q_0;s)) - s X(p_0,q_0;s) Q, \\
g_T = \int \ell_{P,Q}(s)^2\,ds/s,
\end{gathered}
\]
where $\ell_{P,Q} = \|Z\|_{P,Q;s}$ is the dual norm of $J_T$. For $B = E_i r$, $b = E_i m$ use $Z_i, J_i, n_i = \ell_{r,B}$ and
\[
h_i = \sqrt{g_i}, \quad h_i^* = \max_{A\ni i}\sqrt{g_i^A}, \quad G = \|h\|_2.
\]
Here $h_i = \sqrt{g_i}$ denotes a loss amplitude, distinct from the one-site Hamiltonian term $h_{\{i\}}$. Within Subsection~\ref{app:sec-elim}, $B_0$ denotes a vector of error bounds, distinct from the scalar field width $B_0$ in Appendix~\ref{app:weak}. The superscripts in $Q_i^a = m^a (E_i m)^{-a} - I$ label the exponents in the ordered product.

\paragraph*{Physical dissipation.}
For a jump $L^\dagger$ let
\[
R_L = r(L - T_L(m;s)) - s T_L(m;s) r, \quad
I_L = \int \langle R_L, \mathscr{J}_{r,r}^{-1} R_L \rangle\,ds/s.
\]
Then
\begin{equation}\label{eq:a-17}
\mathcal{I} = \sum I_L.
\end{equation}
The jump contributes $\sum_{ab} r_a |L_{ab}|^2 \log(r_a/r_b)$ to $\Phi(r) = -\Tr \mathcal{L}_*(r)\log r$. This is the integral of the maximum for $P = Q = r$, $A = L$ minus $f\Tr L^\dagger r L$. The two squares for $T_L(r;s) - T_L(m;s)$ integrate to $I_L$. Continuous jumps reduce to finite Gram matrices. The commutator vanishes in $\Phi$ and its differential. Total stationarity $\mathcal{L}_* m = 0$ gives $\Phi(m) = 0$ and
\[
d\Phi_m(d) = -\Tr \mathcal{L}_*(d)\log m - \Tr \mathcal{L}_*(m)\,d\log_m(d) = -\Tr \mathcal{L}_*(d)\log m.
\]
Thus $\Phi(r) - d\Phi_m(r-m) = \mathcal{I}$, retaining $-i\Tr [B_{\mathrm{LS}}, r]\log m$. For any $L(i,W)$, Cauchy--Schwarz gives
\begin{equation}\label{eq:a-18}
\left|\sum_i \int \mathbb{E}_W \langle Z_i W, R_L \rangle\,ds/s\right|
\le G\left(\sum_i \mathbb{E}_W I_L\right)^{1/2},
\end{equation}
since $\mathbb{E}_W \|Z_i W\|_{r,r;s}^2 = n_i^2$.

\paragraph*{Mellin isometry.}
Restrict $D(P\Vert p_0)$ to tests $Y = E_T Y$. Bimodularity gives optimizer $X(Q,q_0;s)$ and value $D(Q\Vert q_0)$. Keeping the right square gives
\[
\int \|(X(P,p_0;s) - X(Q,q_0;s))\sqrt{p_0}\|_2^2\,ds \le g_T.
\]
For $z = 1/2 + it$ use the probability weight $w(t) = (\pi/\cosh\pi t)^2/(2\pi)$. By $\int s^{z-1} v/(v+s)\,ds = \pi v^z/\cosh\pi t$, Plancherel in $\log s$ and right multiplication by $p_0^{it}$, the left side equals $\|e_{PQ}\|_w^2$ in $L^2(w\,dt)$, where
\[
e_{PQ} = \|P^z - Q^z q_0^{-z} p_0^z\|_2, \quad
\|e_{PQ}\|_w^2 \le g_T \le \sum_{j\in T} (h_j^*)^2.
\]
The last bound telescopes along deletions. Rotate coordinates for conjugated expectations.

Write $V_P = P^z$, $V = r^z$, $\Theta(F) = m^{-z} F m^z$, $\Delta F = m F m^{-1}$ and
\[
p(O) = \max_{a=0,\pm 1/2} \|\Delta^a O\|, \quad
d(O) = \max_{F=O,O^\dagger} \|FV - V\Theta(F)\|_2.
\]
Subscript $B$ replaces $(r,m)$ by $(B,b)$. Then $p$ is submultiplicative and $d(PQ) \le p(P)d(Q) + p(Q)d(P)$. Since $Q^z q_0^{-z} p_0^z$ intertwines both actions on $T$, $d_P(O) \le (1 + p_P(O)) e_{PQ}$ simultaneously for system contractions on $T$. Thus $x_i = \max_{W_i} d(W_i)$ satisfies $\|x_i\|_w \le 3 h_i$ if $p(W_i) \le 1.01$, likewise on marginals. Put $e_i = e_{rB}$.

\subsection{Support expansions and whole-block elimination}\label{app:sec-elim}

Use~\eqref{eq:a-H} with $b_X = \beta\|h_X\|$, $\rho = \epsilon/l$. For $l = k$ the moment is at most $e^2 \beta J$, so Theorem~\ref{thm:universal} uses $\theta = \beta k J/c_0$. Write $\|\cdot\|_\#$ for the maximum absolute row or column sum, bounding the Euclidean operator norm. For $a_{iT}$, $i\in T$, rows fix $i$, columns fix $j$ and sum over $i, T\ni j$. Exponent $c$ weights by $e^{c|T|/l}$. For vectors, set subscripts denote component sums.

\paragraph*{Common weights on all marginals.}
In each surviving marginal the operators
\[
\Delta^{\pm 1} W_i - W_i, \quad Q_i^{\pm 1} = m^{\pm 1}(E_i m)^{\mp 1} - I
\]
have expansions with common norm bounds $a_{iT}$ on supports contained in $T$, bounded by $4\rho, 7\epsilon$ in rows and columns at $1.7$. Including powers $\pm 2$ gives $\tilde{a}_{iT}$ bounded by $10\rho, 20\epsilon$ at $1.5$.

Full modular conjugation gives nested commutator words of weight $\prod_{j=1}^d (2 b_{X_j})/d!$. Connected nonempty words meeting $i$ at exponent $1.95$ are majorized by iteration from zero of
\[
T_i = \sum_{X\ni i} 2 b_X e^{1.95|X|/l}\exp\left(\sum_{j\in X} T_j\right).
\]
Choose a root containing $i$, spanning tree and parent-child intersection sites. Label assignments cancel the factorial, unordered children giving the exponential. Since $1.95 + 2\epsilon < 2$, $T_i \le 2\rho$. For columns reroot at the marked site and count original roots. At exponent $1.8$ this costs $\sup x e^{-0.15 x/l} = l/(0.15 e)$, giving $2\rho, 5\epsilon$.

For deleted sites $D$ define $K_D(O) = E_D(O\sigma)(E_D\sigma)^{-1}$. Partial-trace cyclicity at $j\in D$ gives
\[
K_D(O) = K_D(E_j O) + \mathbb{E}_{W_j} K_D(W_j^\dagger O(\Delta_\sigma W_j - W_j)).
\]
Use $\Delta O = K_D(\Delta_\sigma O)$ for surviving $O$. Queue the initial word's sites in fixed order. Skip survivors. At deleted sites trace or attach a rooted word and queue its sites, allowing revisits. Label by the union. At exponent $1.7$ take $x = 3\rho$, $y = 6\epsilon$. Each slot contributes $1+x$, with $1.7 + l\log(1+x) \le 1.8$, so rows cost $2\rho$ and columns $5\epsilon(1+y)$ by marking the word or a subtree. Fill unfinished slots with empty branches. Replaying to the truncation recovers each prefix, so summability and bounded $K_D$ in fixed volume force the tail to vanish. Take adjoints for negative powers. Since
\[
(E_i m) m^{-1} - I = \mathbb{E}_{W_i} W_i^\dagger (\Delta W_i - W_i),
\]
adjoints and inverses are covered by same-root products with bounds $x/(1-x)$, $y/(1-x)^2$, giving $a$. By similarity to a positive sandwich,
\begin{equation}\label{eq:a-21}
e^{-10\rho} E_i m \le m \le e^{10\rho} E_i m.
\end{equation}
Iteration yields $\|m^{-z} b^z\|, \|b^{-z} m^z\| \le e^{5\rho d}$ for $d$ deletions from $m$ to $b$. Inserting $(E_T m)^{\pm 1/2}$ gives $p(O_T) \le e^{10\rho|T|} \|O_T\|$.

Conjugate again via $K_D$. Attach each new connected component at a meeting site in the original support. Interleavings cancel factorials. Each original or added site allows one elimination tree. At exponent $1.5$ a word costs $2\rho, 5\epsilon$ since $1.5 + l\log(1+x) \le 1.8$, with column factor $1+y$ for subtree marks. Per original site $(1+x)e^{2\rho}$ fits within exponent $1.7$. New marks cost $y + 5\epsilon(1+y)$ per marked original site. Thus transformed bounds are $4\rho, 8\epsilon$. Add original and transformed modular differences. For ratios use $I + Q_i^{\pm 2} = (I + \Delta^{\pm 1} Q_i^{\pm 1})(I + Q_i^{\pm 1})$. Including the product and marking either factor gives $\tilde{a}$ independently of deletions.

\paragraph*{Strip derivatives and resolvent multipliers.}
Define
\[
\mathsf{A}_{ij} = \sum_{T\ni j} \tilde{a}_{iT} e^{0.2|T|/l}, \quad
V_0 = (I - 80\mathsf{A})^{-1}, \quad
v = V_0 x, \quad
P = 30\mathsf{A} V_0.
\]
Extend $x$ by zero on deleted sites. Since $|T| e^{-1.3|T|/l} \le l/(1.3 e)$, the $\#$ bounds for $\mathsf{A}, V_0, P$ are $20\epsilon, 1.01, 0.00122$.

Write $\alpha_m(y) = \Delta^{iy}$, $F_j(w) = m^w (E_j m)^{-w}$, $C_j(y) = F_j(iy)$. Let $v'_j$ bound $e^{-|y|/4} d$ optimally over $\alpha_m(y) W_j, C_j(y)$ and all $y, W_j$, finite by~\eqref{eq:a-21}. For system contractions on $T$,
\[
d(\alpha_m(y) O_T) \le 4 e^{0.05|T|/l} e^{|y|/4} v'_T.
\]
For $U = \alpha_m(y)\prod_{j\in T} W_j$, $\mathbb{E} U V \Theta(U^{-1})$ intertwines by Weyl permutation, phase cancellation and span. With $P_T = e^{10\rho|T|}$, telescoping costs $P_T^2$ times summed defects. Averaging and passing to $O_T$ or its adjoint costs $P_T(1 + P_T) \le 2 P_T^2$. At zero use $2 e^{40\rho|T|} x_T$.

For finite sums $F$ of real exponentials,
\[
\partial_y F(iy) = i\int_{\mathbb{R}} k(t)[F(1+i(y+t)) - F(-1+i(y+t))]\,dt, \quad
k(t) = \tfrac{\pi}{8}\operatorname{sech}^2(\pi t/2).
\]
Indeed $\int k(t) e^{iat}\,dt = a/(2\sinh a)$. Subtract $F(i(y+t))$ on both boundaries. Bounding $k(t) \le (\pi/2) e^{-\pi|t|}$ on the excess over one gives $2\int k(t) e^{|t|/2}\,dt \le 1 + 1/(\pi - 1/2) < 2$. Integration costs $8 e^{|y|/4}$. Increments are evolved modular differences or $\alpha_m(y) Q_j^{\pm 1} C_j(y)$ at shifted time. Using $p(C_j) \le e^{10\rho}$ and $j\in T$ gives $v' \le x + 80\mathsf{A} v'$, hence $v' \le v$. For $C_j$ alone the defect is bounded by $40 e^{|y|/4} (\mathsf{A} v)_j$ since $32(1.01)/(1 - 80\rho) < 40$. For $a = 0, \pm 1, \pm 2$, $F_j(a+iy) = \alpha_m(y) F_j(a) C_j(y)$ gives
\[
d(F_j(a+iy)) \le 50 e^{|y|/4}(\mathsf{A} v)_j, \quad
p(F_j(a+iy) - I) \le 32\rho(1 + |y|).
\]
Indeed the strip formula gives $p(C_j - I) \le 20\rho(1.01)|y|$, and $4(1.01) + 40(1 + 10\rho) < 50$.

For $\lambda = e^x$ write
\[
\frac{\lambda}{\lambda+s} - f(s) = (\lambda^2 - \lambda^{-2}) f_s(x), \quad
f_s(x) = \frac{s\lambda^2}{(1+s)(\lambda+s)(\lambda+1)(\lambda^2+1)}.
\]
On $\Im x = \pm 1$, $|f_s(x)| \le a(s)/(2\cosh(\Re x)\cos^2(1/2)\cos 1)$ by $|r e^{it} + d| \ge (r+d)\cos(t/2)$ and $r(1+s) \le (r+s)(r+1)$. For $f_s(x) = \int \widehat{f}_s(y) e^{iyx}\,dy$, contour shifts, Plancherel and Cauchy--Schwarz give
\[
\int e^{|y|/2} |\widehat{f}_s(y)|\,dy
\le \frac{a(s)}{\sqrt{\pi}\cos^2(1/2)\cos 1} < 1.5 a(s).
\]
Apply to $L_m R_b^{-1}$ on $I$ or $\Delta$ on $W_i$. After cancellation the boundaries $\alpha_m(y) Q_i^{\pm 2} C_i(y)$ or $\alpha_m(y)(\Delta^{\pm 2} W_i - W_i)$ have $p, d$ bounds $10\rho(1.01)$, $10 e^{|y|/4}(\mathsf{A} v)_i$. Thus each of
\begin{equation}\label{eq:a-19}
\begin{gathered}
D = X(m,b;s) - fI, \quad D = T_{W_i}(m;s) - f W_i \\
\text{satisfies}\quad p(D) \le 10^{-4} a(s), \quad d(D) \le a(s)(Px)_i.
\end{gathered}
\end{equation}

\paragraph*{Reduction to a ratio.}
Put $H^{\mathrm{old}} = (I + 10^4 \mathsf{A} V_0) h^*$, so $\|H^{\mathrm{old}}\|_2 \le 1.41 \|h^*\|_2$. On any marginal replace $J_i$ by $\widehat{J}_i = sf(r - U B)$, $U = m b^{-1}$. With the first $D$ of~\eqref{eq:a-19} and $D' = m D b^{-1} = sf(U-I) - sD$ the difference is $-rD + D'B$. Replace both unsigned terms by $V m^{-z} m D b^{-\bar{z}} V_B^\dagger$. In dual norm the errors are at most $d(D) + p(D) e_i$ and $1.01[d(D') + p(D') e_i]/\sqrt{s}$, by moving past $V^\dagger$ or $V$ and using $V_B = (V-\Xi) m^{-z} b^z$, $\|\Xi\|_2 = e_i$. Set
\[
F = 3 P h^* + 10^{-4} h^*, \quad F' = 12 \mathsf{A} V_0 h^* + 10\rho h^*.
\]
Use the support bound on $U - I$ for $F'$. The $w$ norm gives $a F_i + 1.01\sqrt{s}(f F'_i + a F_i)$. Since $\|a\|_2 = 1/\sqrt{6}$, $\|\sqrt{s}\,a\|_2 = 1/\sqrt{3}$, $\|\sqrt{s}\,f\|_2 = 1$, the integrated bound is $B_0 = 1.5 F + 1.01 F'$.

\paragraph*{Whole-support block replacement lemma.}
Fix $B, b$ on the full system, a system contraction $O$ on $S \ni i$, $T \subseteq S\setminus\{i\}$, $C = E_T B$, $c = E_T b$, $U_T = b c^{-1}$. Put $n_S = |S|$, $E_0 = e^{0.001 n_S/l}$, $H_0 = H^{\mathrm{old}}_S$. For joint tests $Z = E_T Z$, $\|\sqrt{r}\,Z\|_2 \le 1$, $\|Z\sqrt{B}\|_2 \le s^{-1/2}$,
\begin{equation}\label{eq:a-B}\tag{B}
\left\|s f(s) \sup_Z |\langle Z, O(B - U_T C)\rangle|\right\|_{L^2(ds/s)}
\le 400 E_0^{10} H_0.
\end{equation}
Here $Z$ may act on $R$ and need not commute with $O$.

\begin{proof}
Delete $T$ from $(B_1, b_1) = (B, b)$ to $(C, c)$, writing $F_d(w) = b_d^w b_{d+1}^{-w}$, $w = a + iy$, $a = 0, \pm 1, \pm 2$. Each subproduct $b_d^w b_e^{-w} = \alpha_{b_d}(y)(b_d^a b_e^{-a}) b_d^{iy} b_e^{-iy}$ has $p_B \le E_0^2$. In fixed $b_d$ coordinates real factors cost $1 + 10\rho$ each by support expansion. The imaginary ratio and return to $b$ each cost $e^{10\rho n_S}$. Insert $V_B = V_{B_d} b_d^{-z} b^z + \Xi$, $\|\|\Xi\|_2\|_w \le H_0$, into the defect of $F_d - I$, obtaining
\[
d_B(F_d) \le E_0[d_{B_d}(F_d) + 2 p_{B_d}(F_d - I)\|\Xi\|_2].
\]
The error is $(F_d - I)\Xi - \Xi\,\Theta_b(F_d - I)$, likewise for adjoints. Telescoping with $\|x_j\|_w \le 3 h_j^*$ gives
\begin{align*}
\|d_B(b^w c^{-w})\|_w
&\le E_0^5 [150 e^{|y|/4}(\mathsf{A} V_0 h^*)_T + 64\rho n_S (1 + |y|) H_0]\\
&\le 0.08 E_0^6 e^{|y|/4}(1 + |y|) H_0.
\end{align*}
Here $150/10^4 + 64\epsilon\,1000/e < 0.08$. Since $\sup_{x\ge 0}(1+x) e^{-x/4} = 4 e^{-3/4} < 2$, the two Fourier boundaries together cost at most $0.48 a(u) E_0^6 H_0$. For $Y_0 = X(b,c;u)$ and $R_T = U_T - u Y_0 = b Y_0 c^{-1}$ we get
\[
\begin{aligned}
p_B(Y_0) &\le 4 E_0^2 f(u), & \|d_B(Y_0)\|_w &\le E_0^6 f(u) H_0,\\
p_B(R_T) &\le 5 E_0^2, & \|d_B(R_T)\|_w &\le 2 E_0^6 H_0.
\end{aligned}
\]
Take $u = \sqrt{s}$, $Y = X(B,C;u)$, $\ell = \ell_{B,C}(u)$, so $\|\ell\|_{L^2(du/u)} \le H_0$. The identity
\[
B - U_T C = BY - R_T C + u(Y - Y_0) C
\]
bounds the last pairing by $\sqrt{u/s}\,\ell$ since $\|Z\sqrt{C}\|_2 = \|Z\sqrt{B}\|_2$. Approximate both $OBY, O R_T C$ by $V m^{-z} O b Y_0 c^{-\bar{z}} V_C^\dagger$, estimating errors in $w$ norm.
\begin{enumerate}
\item Replacing $O V_B$ by $V m^{-z} O b^z$ costs $15 E_0 H_0$ by the time-zero bound and $e_i$. Pairing multiplies this by at most $(1+\sqrt{u})/\sqrt{s}$ since
\[
\|Z Y^\dagger \sqrt{B}\|_2 \le \|Z\sqrt{B}\|_2 + \tfrac{1}{2}\sqrt{u}\,\|Z\sqrt{C}\|_2.
\]
The mixed kernel $\sqrt{v}/(1+v) = 1/(2\cosh((\log v)/2))$, $v = \lambda_B/(u\lambda_C)$, gives
\[
\sqrt{B}(I - Y) = \sqrt{u}\int_{\mathbb{R}}
\frac{u^{-it} B^{it}\sqrt{C}\,C^{-it}}{2\cosh(\pi t)}\,dt.
\]
Take adjoints and multiply by $Z$ using mass $1/2$.
\item Replace $V_B^\dagger Y$ by $b^{\bar{z}} Y_0 c^{-\bar{z}} V_C^\dagger$. Changing $Y$, moving $Y_0$ and using $e_{BC}$ cost $\ell + 5 E_0^6 f(u) H_0$, multiplied by $\|m^{-z} O b^z\| \le 2 E_0$.
\item Replace $O R_T V_C$ by $V m^{-z} O R_T c^z$. Changing $V_C$ to $V_B b^{-z} c^z$, moving $R_T$ past $V_B$ and applying step~1 cost $(5 E_0^3 + 2 E_0^7 + 75 E_0^4) H_0/\sqrt{s}$. Use $R_T c = b Y_0$.
\end{enumerate}
Multiply by $sf$. We have $f(u) \le 1/\sqrt{s}$, $sf\sqrt{u/s} \le 1$, $\|\ell(\sqrt{s})\|_2 \le \sqrt{2}\,H_0$ and $\|\sqrt{s}\,f(1+\sqrt{u})\|_2 \le 1 + \sqrt{\pi/2}$. The coefficient of $E_0^{10} H_0$ is at most $\sqrt{2} + 15(1 + \sqrt{\pi/2}) + 2(\sqrt{2} + 5) + 100 < 149 < 400$.
\end{proof}

\paragraph*{Elimination by generations.}
For $i \notin D$ deletion changes the projected simplified residual by $\pm sf$ times
\[
E_D(UB) - E_D(Ub)(E_D b)^{-1} E_D B.
\]
Expand $U - I$. For each normalized term $O$ take all active sites $T$ of $D$ in its support. Put $O' = E_T(O b c^{-1})$. Then $O' c = E_T(Ob)$, $E_T(O' B) = O' C$, $E_D(O' b) = E_D(Ob)$. Thus~\eqref{eq:a-B} controls replacement on tests fixed by $E_D$. Empty $T$ gives zero difference.

Expand $b c^{-1}$ along the chain, choosing identity or an $a_{jT'}$ term at each site of $T$. The padded maps $E_T$ contract the operator norm by Weyl averaging. The identity branch stops. Assign new active sites outside $T$ to their first parent this generation, allowing earlier sites to return. Retain the historical union as $S$ in~\eqref{eq:a-B}. Fixed orders identify each unfinished prefix with a tree whose last generation is unextended. Allow all slots. At exponent $1$ the bounds $5\rho, 8\epsilon$ follow since $1 + l\log(1 + 5\rho) \le 1.7$ gives $4\rho, 7\epsilon(1 + 8\epsilon)$. Summability and bounded pairings in fixed volume give a vanishing tail at each $s$.

Sum tree weights times $e^{0.01|S|/l}\mathbf{1}_{j\in S}$ into $K_{ij}$. Then $\|K\|_\# \le 8\epsilon$ since rows cost $5\rho l/(0.99 e)$. Lifting tests by identities preserves both constraints. Two ratio reductions and~\eqref{eq:a-B} give, independently choosing $D$ per row,
\[
h^* \le h + 2 B_0 + 400 K H^{\mathrm{old}}.
\]
Replace $\rho, \epsilon$ by $\theta\rho, \theta\epsilon$ throughout, keeping $\|V_0\|_\# \le 1.01$. Then $\|K\|_\# \le 8\theta\epsilon$, $\|P\|_\# \le 0.00122\theta$ and the $p$ bound in~\eqref{eq:a-19} gains $\theta$ by $30\rho(1.01) < 10^{-4}$. Thus
\[
\|B_0\|_2 \le [1.5(0.00366 + 0.0001) + 1.01(0.0004848 + 0.00002)]\theta\|h^*\|_2
= 0.006149848\,\theta\|h^*\|_2.
\]
Since $2(0.006149848) + 400(8\epsilon)1.41 = 0.021323696 < 0.022$, we have
\begin{equation}\label{eq:a-CAT}\tag{CAT}
\|h^*\|_2 \le (1 - 0.022\theta)^{-1} G, \quad
D_\Lambda \le \|h^*\|_2^2 \le (1 - 0.022\theta)^{-2} G^2.
\end{equation}
Telescope to $D_\emptyset = 0$ and use the chord on $[0,1]$ to get $(1 - 0.022\theta)^{-2} \le 1 + 0.046\theta < 2$.

\begin{proof}[Proof of Proposition~\ref{prop:linear}]
For orthogonal components $H_T^\circ = \prod_{i\in T}(I - E_i) E_{\Lambda\setminus T} H$, differentiating the Gibbs state gives $(\log\sigma_A)'(0) = -\sum_{\emptyset\ne T\subseteq A} H_T^\circ$. A product over $1R, 2, \ldots, n$ gives $D_0 = D_\Lambda(0) = \sum_i g_i(0)$. For $D_0 > 0$,
\[
\frac{D_\Lambda}{\sum_i g_i}
= 1 + \frac{\beta}{D_0}\Tr r \sum_{|T|\ge 2}(1 - |T|) H_T^\circ + O(\beta^2).
\]
Each component occurs $|T|$ times in $\sum_i g_i'$. The weighted operator is traceless and nonzero by orthogonality. Product projectors span Hermitian matrices and have maximally mixed Haar average, so some product gives positive expectation. Add small local white noise preserving the sign, purify site~$1$ into $R$, then mix that purification slightly with the product of its marginals. This preserves the system marginal, gives full rank and $D_0 > 0$, and retains a negative partial-transpose eigenvalue by continuity from $-\sqrt{p_a p_b}$ for two Schmidt probabilities. Now apply~\eqref{eq:a-CAT}.
\end{proof}

\subsection{Real time on blocks and a common multiplier estimate}\label{app:sec-realtime}

For Theorem~\ref{thm:universal} let $l = k$ and $\tau_y = \Ad(e^{iy\beta H}\otimes I_R)$, equal to $\alpha_m(-y)$ on system operators. Put
\[
M_{ij} = \sum_{X\ni i,j} b_X, \quad
\mathbf{u} = (I - 100(\mathsf{A} + M))^{-1}((h_j^*)^2)_j, \quad
H(S)^2 = \sum_{j\in S} u_j.
\]
Including the diagonal, $\|M\|_\# \le k\beta J \le c_0$, $\mathbf{u} \ge (h^*)^2$, $100(\mathsf{A} + M)\mathbf{u} \le \mathbf{u}$ by Neumann expansion. Column sums and~\eqref{eq:a-CAT} give
\[
\sum_i u_i \le C_u G^2 \le 1.1 G^2, \quad
C_u = [0.97^2(1 - 100(20\epsilon + c_0))]^{-1} < 1.1.
\]

\paragraph*{Local bound.}
Set $D_S = \sup_y e^{-|y|/4}\|\sup_{O_S} d(\tau_y O_S)\|_w$ over system contractions on $S$, $D_\emptyset = H(\emptyset) = 0$. For $|S| \le k$, $p(\tau_y O_S) \le e^{10\rho|S|} \le 1.01$ and
\[
\partial_y \tau_y O_S = i\sum_{X\cap S\ne\emptyset} [\tau_y \beta h_X, \tau_y O_S].
\]
By Subsection~\ref{app:sec-squares}, the product rule and $e^{-x/4}\int_0^x e^{t/4}\,dt \le 4$,
\[
D_S \le 2.01 H(S) + 8.08\left(c_0 D_S + \sum_{X\cap S\ne\emptyset} b_X D_X\right).
\]
Row sums are $\le 16.16 c_0 < 1$. Counting intersections gives
\[
\sum_{X\cap S\ne\emptyset} b_X H(X)
\le \sqrt{c_0 \sum_{j\in S} (M\mathbf{u})_j}
\le \sqrt{c_0/100}\,H(S).
\]
The supersolution $3H$ and positive inverse give $D_S \le 3 H(S)$ even at zeros. Partition $T$ into $\lceil |T|/k \rceil$ small blocks. Averaging evolved Weyl products as in Subsection~\ref{app:sec-elim} costs $2 e^{40\rho|T|}$ times summed block bounds. Thus
\[
D_T \le 6 e^{40\rho|T|} \sqrt{1 + |T|/k}\,H(T) \le 12 e^{0.1|T|/k} H(T),
\]
by maximizing $\sqrt{1+x}\,e^{-0.09992 x}$.

\paragraph*{Block ratios.}
For $|S| \le 2k$ put $c = E_S m$, $F_S(w) = m^w c^{-w}$, $Q_S^a = F_S(a) - I$, $a = \pm 1, \pm 2$. Along the deletion chain each factor differs from $I$ by $\le 10\rho$ in full $p$ by $\tilde{a}$. For $x = |y|$,
\begin{align*}
p(Q_S^a) &\le e^{20\epsilon} - 1 < 0.00005,\\
\|d(\alpha_m(y) Q_S^a)\|_w
&\le 12(1.001) e^{x/4}\sqrt{10\rho |S| \sum_{j\in S} (\mathsf{A}\mathbf{u})_j}
\le 0.01 e^{x/4} H(S).
\end{align*}
Unmarked factors cost $e^{20\epsilon} < 1.001$. Apply weighted Cauchy--Schwarz to $\sum_{j\in S, T} \tilde{a}_{jT} e^{0.1|T|/k} H(T)$ using rows and exponent $0.2$. By~\eqref{eq:a-21}, $p(F_S(iy)) < 1.001$. Strip increments $\alpha_m(y) Q_S^{\pm 1} F_S(iy)$ give
\[
D_F = \sup_y e^{-x/4}\|d(F_S(iy))\|_w
\le 8(0.01001 H(S) + 0.00005 D_F), \quad D_F \le 0.081 H(S).
\]
Multiplying by $\alpha_m(y) F_S(a)$ now gives $p(F_S(a+iy)) \le 1.01$ and $\|d(F_S(a+iy))\|_w \le 0.1 e^{x/4} H(S)$, also for $a = 0$. Inverses are $F_S(-\bar{w})^\dagger$.

\paragraph*{Two applications.}
Fix $i \in S$, $|S| \le 2k$. Keep $B, b, Z = Z_i(s), W$ unrotated. For a system contraction $A$ put $U = O - A$, $\mathcal{R} = rO - T B'$.
\begin{itemize}
\item \textbf{D} uses $A$ on $S$, $W = I$, $B' = B$, $b' = b$, $C = E_S r$, $c = E_S m$. For $T_A = T_A(m,b;s)$ set $(O,T) = (A - T_A, s T_A)$, $\delta = \min(1,s)$, $\omega = 1$.
\item \textbf{F} averages $W$ at $i$. Take $A = \tau_y A_W^0$ with $A_W^0$ on $S$ and $S, y$ independent of $W$. Set $r' = \tau_{-y} r$, $C = \tau_y E_S r'$, $c = \tau_y E_S m$, $B' = r$, $b' = m$, $(O,T) = (A, \Delta A)$, $\delta = 1$, $\omega = s f(s)$.
\end{itemize}
In both cases $mO = T b'$ and $[A,C] = [A,c] = 0$. Put $r' = r$ in D and use the local scalar $h = \max(h_i^*(r), H_{r'}(S))$, equal to $H_r(S)$ in D. For $u > 0$ set
\[
\begin{gathered}
Y = X(r,C;u), \quad Y' = X(B',C;u), \quad
Y_0 = X(m,c;u), \quad Y'_0 = X(b',c;u), \\
\ell(u) = \ell_{r,C}(u) + \ell_{B',C}(u).
\end{gathered}
\]
Deletion gives $\|\ell\|_2 \le 2h$, undoing the rotation in F. Cross powers cost $\le 1.01$, e.g.\ $\|b^{-z} c^z\| \le e^{5\rho(1+|S|)}$ via $m^z m^{-z}$.

Take $\sup_W$ before $\|\cdot\|_w$ and multiply the last column by $h$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Operator & $p$ & Defect coefficient \\
\midrule
$A$ & $1.01$ & $2.01$ \\
$T_A - f(s)A$ in D & $4 a(s)$ & $8 a(s)$ \\
$Y_0, Y'_0$ in full coordinates & $6 f(u)$ & $12 f(u)$ \\
$Y'_0$ in $(B',b')$ coordinates & $7 f(u)$ & $25 f(u)$ \\
$O, T$ & $6\delta$ & $12\delta$ \\
$U$ & $6 f(s)$ & $12 f(s)$ \\
\bottomrule
\end{tabular}
\end{center}
Indeed before rotation
\[
b^w c^{-w} = F_i(-\bar{w})^\dagger F_S(w), \quad
m^w A b^{-w} = F_S(w) A F_S(-\bar{w})^\dagger F_i(w)
\]
by $[A,c] = 0$. Dropping $F_i$ at $w = 1$ gives $\Delta A$. With $p_0 = 1.01$ the two Fourier boundaries give row two by $3 p_0^4 < 4$, $3 p_0^3 (2.01 + 0.3) < 8$, row three by $1 + 3 p_0^2 < 6$, $6 p_0(0.1) < 12$. For row four $V_{B'} = (V - \Xi) m^{-z} (b')^z$ gives $6 p_0^2 < 7$, $p_0(12 + 12) < 25$. Use $A - T_A = s f A - (T_A - f A)$, $sf, a, sa \le \min(1,s)$, $a \le f$. In F conjugate back from $r'$.

\subsection{Double resolvents and dyadic row spectra}\label{app:sec-dyadic}

We prove in both cases
\begin{equation}\label{eq:a-P}\tag{P}
\int \omega(s)\,\mathbb{E}_W |\langle Z W, \mathcal{R}\rangle|\,ds/s \le 8000 h^2.
\end{equation}
Put $[F] = \|\sup_W \|F\|_2\|_w$, $n_s = n_i(s)$. Since the pairing is independent of $t$, average in $t$ after taking absolute values.

\paragraph*{First decomposition.}
Put
\[
\begin{aligned}
H_T &= m^{-z} T (b')^z = m^{\bar{z}} O (b')^{-\bar{z}}, &
J_0 &= T V_{B'} - V H_T,\\
L_0 &= V^\dagger O - H_T V_{B'}^\dagger, &
P_0 &= -J_0 (B')^{-it}.
\end{aligned}
\]
Then
\begin{equation}\label{eq:a-R0}\tag{R0}
\mathcal{R} = V L_0 + P_0\sqrt{B'}, \quad [L_0], [P_0] \le 20\delta h.
\end{equation}
Use $\|L_0\|_2 \le d(O) + p(O) e_{rB'}$ by the adjoint defect, $\|J_0\|_2 \le 1.01(d(T) + p(T) e_{rB'})$. Then $\|V^\dagger Z W\|_2 \le n_s$, $\mathbb{E}\|Z W \sqrt{B'}\|_2^2 = \|Z\sqrt{B}\|_2^2 \le n_s^2/s$. For $s \le 1$, $\omega\delta \le s$, giving $20\|s + \sqrt{s}\|_{L^2((0,1),ds/s)} h^2 = \allowbreak 20\sqrt{17/6}\,h^2 \le 40 h^2$.

\paragraph*{Second decomposition.}
For $s, u \ge 1$ the equations $r = rY + uYC$, $B' = B' Y' + u Y' C$ give
\[
\mathcal{R} = r Y A + r U - T B' Y' + u(YA - T Y') C.
\]
Write $N = Y_0 A - T Y'_0$ and take
\[
\begin{aligned}
L_1 &= V^\dagger Y A - m^{\bar{z}} Y_0 A c^{-\bar{z}} V_C^\dagger,\\
L_2 &= V^\dagger U - m^{\bar{z}} U c^{-\bar{z}} V_C^\dagger,\\
L_3 &= -H_T(V_{B'}^\dagger Y' - (b')^{\bar{z}} Y'_0 c^{-\bar{z}} V_C^\dagger),\\
Q_1 &= J_0 V_{B'}^\dagger (I - Y') C^{-1/2},\\
Q_2 &= u[(Y - Y_0)A - T(Y' - Y'_0)]\sqrt{C},\\
Q_3 &= u(N V_C - V m^{-z} N c^z) C^{-it}.
\end{aligned}
\]
With $L = \sum_{j=1}^3 L_j$, $P = P_0$, $Q = \sum_{j=1}^3 Q_j$,
\begin{equation}\label{eq:a-R1}\tag{R1}
\mathcal{R} = V L + P\sqrt{B'} + Q\sqrt{C}.
\end{equation}
Indeed $P\sqrt{B'} + Q_1\sqrt{C} = -J_0 V_{B'}^\dagger Y'$. Terms inside $V m^{-z}(\cdot) c^{-\bar{z}} V_C^\dagger$ sum to $(m Y_0 + u Y_0 c)A + mU - T(b' Y'_0 + u Y'_0 c) = 0$.

Changing $Y$ and then moving $Y_0 A$ gives $[L_1] \le \ell_{r,C} + (12\cdot 1.01 + 6\cdot 2.01 + 6\cdot 1.01) h/u$. Likewise $[L_2] \le 18 h/s$, $[L_3] \le 6.06(\ell_{B',C} + 32 h/u)$ using $(B',b')$. By the Fourier measure in~\eqref{eq:a-B}, $\|V_{B'}^\dagger(I - Y') C^{-1/2}\| \le \sqrt{u}/2$, so $[Q_1] \le 10\sqrt{u}\,h$. Commuting $A$ with $\sqrt{C}$ gives $[Q_2] \le \sqrt{u}(\ell_{r,C} + 6\ell_{B',C})$. For $Q_3$ use $1.01 u(d(N) + p(N) e_{rC})$ with coefficient $1.01(12\cdot 1.01 + 6\cdot 2.01 + 144 + 6\cdot 1.01 + 36) = 212.3424$ since $u f(u) \le 1$. Thus
\[
[L] \le 7\ell + (300/u + 20/s) h, \quad
[P] \le 20 h, \quad
[Q] \le \sqrt{u}(6\ell + 300 h).
\]

\paragraph*{High columns.}
Use $D_* = B + B' + C$ with multiplicities, $\alpha = 1/4$, $\xi = 1/2$. For $\lambda \in 2^{\mathbb{Z}}$ put
\[
P_\lambda = \mathbf{1}_{[\lambda, 2\lambda)}(r), \quad
\Pi_\lambda^{D_*} = \mathbf{1}_{[\lambda s^{-\alpha}, \infty)}(D_*), \quad
J_\lambda = \mathbf{1}_{(0, \lambda s^{-\xi}]}(B), \quad
T_\lambda = P_\lambda V^\dagger Z W.
\]
Insert $I - J_\lambda + J_\lambda$ before $\Pi_\lambda^{D_*}$. By $[W,B] = 0$,
\[
\sum_\lambda \|T_\lambda (I - J_\lambda) \Pi_\lambda^{D_*}\|_2^2
\le 2 s^\xi \sum_\lambda \|P_\lambda Z\sqrt{B}\|_2^2
\le 2 s^{\xi-1} n_s^2.
\]

\paragraph*{High-column lemma.}
For fixed $F_\lambda$ independent of $W$, also $E_i F_\lambda = F_\lambda$ in D,
\begin{equation}\label{eq:a-Bp}\tag{B'}
(\mathbb{E}_W \|T_\lambda J_\lambda F_\lambda\|_2^2)^{1/2}
\le 4\sqrt{\lambda s^{-\xi}}\,\|F_\lambda\|_2.
\end{equation}
Use $X(r,B;s) = \int_0^\infty r e^{-vr} e^{-svB}\,dv$. With $D_v = e^{-svB} J_\lambda F_\lambda$ the mean squared integrand is at most
\[
4\lambda^2 e^{-2\lambda v}\mathbb{E}\Tr D_v^\dagger W^\dagger r W D_v
= 4\lambda^2 e^{-2\lambda v}\Tr D_v^\dagger B D_v
\le 4\lambda^2 e^{-2\lambda v} \lambda s^{-\xi} \|F_\lambda\|_2^2,
\]
by $P_\lambda r^3 e^{-2vr} \le 4\lambda^2 e^{-2\lambda v} r$ and, in D, $E_i(D_v D_v^\dagger) = D_v D_v^\dagger$. Integrating square roots costs $2$. The equilibrium term costs $1.01\sqrt{2\lambda}\,\|F_\lambda\|_2/s$ by~\eqref{eq:a-19}, proving~\eqref{eq:a-Bp}.

For the three pairs $(Y, m_Y) = (B,b), (B',b'), (C,c)$ write
\[
K_Y = b^{-z} m_Y^z, \quad
E_Y = Y^z - B^z K_Y = [(V - B^z b^{-z} m^z) - (V - Y^z m_Y^{-z} m^z)] m^{-z} m_Y^z.
\]
Then $\|K_Y\| \le 1.01$, $E_B = 0$ and $\|\sum_Y \|E_Y\|_2\|_w \le 4.04 h \le 5 h$. Use the exact identity
\[
\Pi_\lambda^{D_*} = \sum_Y (B^z K_Y + E_Y) Y^{\bar{z}} D_*^{-1} \Pi_\lambda^{D_*}.
\]
In $T_\lambda J_\lambda \Pi_\lambda^{D_*}$ each main term costs $1.01 s^{-(\xi-\alpha)/2} \|T_\lambda\|_2$ by $\|J_\lambda B^z\| \le \sqrt{\lambda s^{-\xi}}$, $\|Y^{\bar{z}} D_*^{-1/2}\| \le 1$. Apply~\eqref{eq:a-Bp} to $F_\lambda = E_Y Y^{\bar{z}} D_*^{-1} \Pi_\lambda^{D_*}$, fixed in F and trivial at $i$ in D. Since $\sum_{2^j \le d s^\alpha} 2^j \le 2 d s^\alpha$ on each eigenvalue $d$ of $D_*$,
\[
\sum_\lambda \lambda \Pi_\lambda^{D_*} \le 2 s^{1/4} D_*, \quad
\sum_\lambda \lambda \|F_\lambda\|_2^2 \le 2 s^\alpha \|E_Y Y^{\bar{z}} D_*^{-1/2}\|_2^2 \le 2 s^\alpha \|E_Y\|_2^2.
\]
By trace cyclicity and the preceding bounds,
\[
\left\|\left(\sum_\lambda \mathbb{E}\|T_\lambda \Pi_\lambda^{D_*}\|_2^2\right)^{1/2}\right\|_w
\le s^{-1/8}[(\sqrt{2} + 3\cdot 1.01) n_s + 4\sqrt{2}(5h)]
\le s^{-1/8}(6 n_s + 30 h).
\]
Use $\sum_\lambda \|P_\lambda L_0 \Pi_\lambda^{D_*}\|_2^2 \le \|L_0\|_2^2$ before averaging in $W, t$. Cauchy--Schwarz bounds high columns by $s^{-1/8}(120 n_s h + 600 h^2)$.

\paragraph*{Low columns.}
Since $P = P_0$ identically in~\eqref{eq:a-R1}, \eqref{eq:a-R0}--\eqref{eq:a-R1} give $L_0 = L + V^{-1} Q\sqrt{C}$. Since $\|\sqrt{C}(I - \Pi_\lambda^{D_*})\| \le \sqrt{\lambda s^{-\alpha}}$, $\|P_\lambda V^{-1} P_\lambda\| \le \lambda^{-1/2}$, and $[P_\lambda, V] = 0$,
\[
\sum_\lambda \|P_\lambda V^{-1} Q\sqrt{C}(I - \Pi_\lambda^{D_*})\|_2^2
\le s^{-1/4}\sum_\lambda \|P_\lambda Q\|_2^2 = s^{-1/4}\|Q\|_2^2.
\]
Low columns cost at most $n_s([L] + s^{-1/8}[Q])$. Add $20 n_s h/\sqrt{s}$ from~\eqref{eq:a-R0} and set $u = s^{1/8}$ to get
\[
\mathbb{E}|\langle Z W, \mathcal{R}\rangle|
\le n_s [13\ell(s^{1/8}) + 800 s^{-1/16} h] + 600 s^{-1/8} h^2.
\]
For $s \ge 1$, $\omega \le 1$, $\|\ell(s^{1/8})\|_2 \le \sqrt{32}\,h$, $\|n_s\|_2 \le h$. Both ends give $40 + 13\sqrt{32} + 800\sqrt{8} + 600\cdot 8 < 8000$ in~\eqref{eq:a-P}.

\subsection{Propagation, filtering and comparison with the samplers}\label{app:sec-prop}

\paragraph*{Propagation in both time directions.}
Put $K = \beta H$, $K_i = \sum_{X\ni i}\beta h_X$. Along $\dot{r} = i[K,r]$,
\[
-\Tr \dot{B}\log B = 2\Im\Tr K_i r \log B.
\]
Indeed $K - K_i$ contributes $i[K - K_i, B]$ under $E_i$. For Hermitian $A$ let $F_A = \Tr A r (\log r - \log B)$. Since $\Tr A r \log r$ is real, $\dot{g}_i = -2\Im F_{K_i}$ plus a linear equilibrium term. Both $\dot{g}_i = dg_i(r)[i[K,r]]$ and its differential vanish at $m$ by $dg_i(m) = 0$, $[K,m] = 0$. Hence this linear term subtracts the tangent.

For $\mathscr{J} = \mathscr{J}_{r,B}$, $X_0 = X(m,b;s)$, $T_A = T_A(m,b;s)$,
\[
\langle r A - \mathscr{J} T_A, Z_i \rangle
= \Tr A r X(r,B;s) - \langle r A, X_0 \rangle - \langle T_A, r \rangle + \langle T_A, \mathscr{J} X_0 \rangle.
\]
The last three terms are real-linear and both left factors vanish at $m$. Integration gives the tangent remainder of $F_A$ by Subsection~\ref{app:sec-squares} since $fI$ contributes linearly. Thus $\dot{g}_i = -2\Im \int \langle r K_i - \mathscr{J} T_{K_i}, Z_i \rangle\,ds/s$. Use~\eqref{eq:a-P} in D on $h_X/\|h_X\|$ for nonzero terms,
\[
\sum_i |\dot{g}_i| \le 16000 \sum_X |X| b_X H(X)^2
= 16000 \sum_j u_j \sum_{X\ni j} |X| b_X
\le 16000 c_0 \sum_j u_j \le 0.004763802\, G^2.
\]
Gr\"onwall in both directions gives
\[
G^2(\tau_y r) \le e^{0.005|y|} G^2(r).
\]

\paragraph*{The Gaussian filter.}
For Theorem~\ref{thm:universal} use scalar $M = 1$ for every $k, q$ and
\[
k_a(v) = \sqrt{a/\pi}\,e^{-a v^2}, \quad
a = 3/2\ \text{for CKG}, \quad a = 1\ \text{for Davies}.
\]
For $k(v) = k_a(v)$,
\begin{equation}\label{eq:a-K}\tag{K}
\int k(v) v^2 e^{|v|}\,dv \le 20/M^2,
\end{equation}
which follows here from $|v| \le (v^2 + 1)/2$ and $e^{1/2}\sqrt{a}/[2(a - 1/2)^{3/2}] < 20$. Define $L = \int k(v)\tau_v W\,dv$, $E = W - L$, $\mathcal{F}(A) = rA - \Delta(A)r$. Evenness cancels the linear term, giving
\[
E = \int k(v) v^2 \int_0^1 (1 - t)\tau_{tv}[K, [K, W]]\,dt\,dv.
\]
Each ordered pair $X\ni i$, $Y\cap X \ne \emptyset$ has weight $4 b_X b_Y$ on $S = X\cup Y$, independent of $W$, $|S| \le 2k - 1$. Weights sum to $\le 4k(\beta J)^2$ per $i$ and $\le 8k^2(\beta J)^2$ per $j\in S$, choosing an edge containing $j$, an intersecting edge and $i\in X$. Use~\eqref{eq:a-P} in F with $h^2 \le (h_i^*)^2 + H_{\tau_{-tv} r}(S)^2$, summing at fixed $t, v$ before propagation. Thus
\begin{align*}
\mathcal{B}(E) &= \sum_i \int sf\,\mathbb{E}_W |\langle Z_i W, \mathcal{F}(E)\rangle|\,ds/s\\
&\le 8000(1.1) c_0^2 G^2 \int k(v) v^2 \int_0^1 (1 - t)(4 + 8 e^{0.005|tv|})\,dt\,dv\\
&\le 8000(1.1)(12) c_0^2 (10) G^2 \le 7.737 \cdot 10^{-8} G^2.
\end{align*}

\paragraph*{Common resolvent bounds.}
Under~\eqref{eq:a-H} and~\eqref{eq:a-K} for even probability filters set $p_*(O) = \sup_{|a|\le 3} \|\Delta^a O\|$, $d_*(O) = \sup_{|a|\le 2} d(\Delta^a O)$ for real $a$. For system contractions,
\begin{equation}\label{eq:a-20}
p_*(\tau_y O_S) \le e^{6\rho|S|}, \quad
d_*(\tau_y O_S) \le 4 e^{0.001|S|/l} e^{|y|/4}(\mathsf{D} x)_S, \quad
\|\mathsf{D}\|_\# \le 2.
\end{equation}
For one Weyl omit $4 e^{0.001/l}$. The tree of Subsection~\ref{app:sec-elim} with $6 b_X$ has row $6\rho$ at $1.95$, column $15\epsilon$ at $1.8$. Attach connected families at each original site for the first bound. Marking $j$ in nonempty words rooted at $i$ at exponent $0.05$ gives $\|R_0\|_\# \le 15\epsilon$. The evolved support bound gives $\mathsf{D} = (I + 4 R_0) V_0$. Average for $\Delta^a \tau_y$ using inverses. Subproducts and inverses cost $e^{6\rho|S|}$ each in $p$, hence $2 e^{24\rho|S|}$ overall. Adjoints use $-a$.

For $i \in X$, $j \in S$ add $w_b$ to $(\mathsf{K}^{(b)})_{ij}$, where
\[
w_1 = 4 b_X e^{0.05|S|/l}, \quad S = X, \quad
w_2 = 8 b_X b_Y e^{0.05|S|/l}, \quad S = X\cup Y, \quad X\cap Y \ne \emptyset.
\]
Then
\[
\|\mathsf{K}^{(1)}\|_\# \le 4\epsilon, \quad
\|\mathsf{K}^{(2)}\|_\# \le 24\epsilon^2, \quad
\sup_j \sum_{S\ni j}^{(b)} w_b |S|^3 \le 500 l^2 \epsilon^b, \quad b = 1, 2.
\]
Count edges or ordered pairs once in the last sum. At exponent $0.5$, $b_X, b_X b_Y$ meeting a fixed site sum to $\le \rho, 2\rho\epsilon$ by choosing a containing edge then an intersection, using $x e^{-1.5 x} \le 1$. Rows and columns cost $|S|$. Use $\sup x^d e^{-0.45 x} = (d/(0.45 e))^d$ for $d = 1, 3$.

For $E$, \eqref{eq:a-20}, $4 b_X b_Y$ and~\eqref{eq:a-K} bound $p_*$ by $10/M^2$ times the $\mathsf{K}^{(2)}$ row sum and give defect matrix $20 \mathsf{K}^{(2)} \mathsf{D}/M^2$. Additional modular time $y$ costs $e^{|y|/4}$, absorbed by the multiplier in~\eqref{eq:a-19} at cost $3 a(s)$. With $N = 60 \mathsf{K}^{(2)} \mathsf{D}/M^2$, $\|N\|_\# \le \eta = 2\cdot 10^{-8}/M^2$,
\begin{equation}\label{eq:a-21b}
\begin{aligned}
p_*(E) &\le \eta, & d_*(E) &\le (Nx)_i,\\
p(T_E - fE) &\le \eta a(s), & d(T_E - fE) &\le a(s)(Nx)_i.
\end{aligned}
\end{equation}
Here $T_E = T_E(m;s)$ and likewise for other jumps.

\paragraph*{From physical residuals to single-site losses.}
Set $X = X(m,b;s)$, $D = T_L - XW$, $D_0 = D + fE$, $D_1 = D + f\Delta E$. Expansion using $\mathbb{E} W r W^\dagger = B$ gives
\begin{equation}\label{eq:a-25}
J_i = \mathbb{E}_W [R_L W^\dagger + sf \mathcal{F}(E) W^\dagger + r D_0 W^\dagger + s D_1 r W^\dagger].
\end{equation}
The last pair averages to zero at $m$. By $D_0 = (T_W - fW) - (X - fI)W - (T_E - fE)$, $D_1 - D_0 = f(\Delta E - E)$ and~\eqref{eq:a-19}, \eqref{eq:a-21b},
\[
\begin{gathered}
p(D_b) \le \delta f_b, \quad d(D_b) \le f_b (Qx)_i, \quad f_0 = a, \ f_1 = f, \\
\delta = 0.00025, \quad Q = 2.01 P + 0.0001 I + 3N.
\end{gathered}
\]
Here $P = 30\mathsf{A} V_0$, $\|Q\|_\# \le 0.0026$. Put $K'_i = (Qx)_i + \delta(x_i + e_i + (Px)_i)$, so $\|K'\|_{\ell^2 L^2(w)} \le 0.009 G$ by $3(0.0026) + \delta(4 + 3\cdot 0.00122) < 0.009$.

Test against $Z = Z_i/n_i$ for $n_i > 0$. Put $u = \sqrt{s}$, $Y = X(r,B;u)$, $Y_0 = X(m,b;u)$, $\ell_i = n_i(u)$, $\mathcal{M}(F) = V m^{-z} F b^{-\bar{z}} V_B^\dagger$. Average absolute errors over $W$.
\begin{enumerate}
\item Move $D_0$ past $V^\dagger$ and use $e_i$ to replace $r D_0 W^\dagger$ by $\mathcal{M}(m D_0 W^\dagger)$ at cost $3 a(s) K'_i$. Here $W^\dagger$ commutes with $B, b$.
\item Split $r = rY + uYB$. In $D_1 r Y W^\dagger$ moving $D_1$ past $V$ costs $f(s) K'_i (1 + \sqrt{u})/\sqrt{s}$ by the Fourier measure in~\eqref{eq:a-B} and $\mathbb{E}\|ZW\sqrt{r}\|_2^2 = \|Z\sqrt{B}\|_2^2 \le 1/s$. Changing $V^\dagger Y$ to $m^{\bar{z}} Y_0 b^{-\bar{z}} V_B^\dagger$ costs $\delta f(s)[\ell_i + a(u)(Px)_i + 1.01 f(u) e_i]$, leaving $\mathcal{M}(D_1 m Y_0 W^\dagger)$.
\item In $u D_1 Y W^\dagger B$ changing $Y$ costs $\delta f(s)\sqrt{u/s}\,\ell_i$. For $O = D_1 Y_0 W^\dagger$ the product rule gives $p(O) \le 1.1\delta f(s) f(u)$ and $d(O) \le 2 f(s) f(u) K'_i$. Replacing $O V_B$ by $V m^{-z} O b^z$ costs at most $1.01(d(O) + p(O) e_i)$ in Hilbert--Schmidt norm, hence $4 f(s) f(u) K'_i u/\sqrt{s}$ in the pairing, leaving $u\mathcal{M}(D_1 Y_0 W^\dagger b)$.
\end{enumerate}
Multiply steps~2--3 by $s$. The principal terms cancel on average by $m Y_0 + u Y_0 b = m$ and~\eqref{eq:a-25} at $m$. The error is at most
\[
K'_i [3 a(s) + s f(s)((1 + \sqrt{u})/\sqrt{s} + 6 f(u))]
+ \delta s f(s)(1 + s^{-1/4})\ell_i.
\]
The bracket has norm $\le 3/\sqrt{6} + 7 + \sqrt{\pi/2} < 10$ and $s f(s)(1 + s^{-1/4}) \le 2$. Restore $n_i$, integrate and sum. Cauchy--Schwarz bounds the error by $(10\cdot 0.009 + 2\sqrt{2}\,\delta) G^2 \le 0.091 G^2$. Since $\langle Z_i, J_i \rangle = n_i^2$, \eqref{eq:a-18} gives
\[
(1 - 0.091) G^2 - \mathcal{B}(E) \le G\left(\sum_i \mathbb{E}_W I_L\right)^{1/2}.
\]
For Theorem~\ref{thm:universal} this yields
\begin{equation}\label{eq:a-26}
(1 - 0.091 - 10^{-7}) G^2 \le G\left(\sum_i \mathbb{E}_W I_L\right)^{1/2}, \quad
\sum_i \mathbb{E}_W I_L \ge 0.77 D_\Lambda.
\end{equation}
Use~\eqref{eq:a-CAT} if $G = 0$, otherwise $0.97^2 (1 - 0.091 - 10^{-7})^2 > 0.77$.

\paragraph*{Exponential moments without a body-size cutoff.}
Corollary~\ref{cor:expmom} uses the same Gaussians for $L_q \le 10^8$, otherwise the normalized density
\[
\begin{gathered}
k(v) = c_M M e^{-a v^2}\sinc^4(Mv), \quad \sinc x = \sin(x)/x, \\
a = 1\ \text{for CKG and Metropolis Davies}, \quad a = 1/2\ \text{for general Davies}.
\end{gathered}
\]
On $|Mv| \le 1/2$ the product of the exponential and sinc power is at least $e^{-1/4}(23/24)^4 > 1/2$, so $c_M \le 2$. Use $e^{-a v^2 + |v|} \le e^{1/2}$ and $\int y^2 \sinc^4 y\,dy \le 2/3 + 2$ for~\eqref{eq:a-K}. We show
\begin{equation}\label{eq:a-22}
\mathcal{B}(E) \le 0.01 G^2.
\end{equation}

\noindent\textit{Single-site pairing.}
At site $j$ write $B = E_j r$, $b = E_j m$, $l_j(u) = n_j(u)$, $H_j = h_j + (Ph)_j + 3(\mathsf{D} h)_j$ for $\mathbf{H} = (H_j)_j$, so $\|\mathbf{H}\|_2 \le 8G$. Put $a_Z = \|\sqrt{r}\,Z\|_2$, $b_Z = \|Z\sqrt{r}\|_2$, $o_Z = \|Z\|$. For $u \ge 1$,
\begin{equation}\label{eq:a-23}
|\langle Z, \mathcal{F}(W_j)\rangle|
\le 40[(l_j + H_j/u) a_Z + (l_j + H_j)\sqrt{u}\,(b_Z + o_Z H_j)].
\end{equation}
Indeed write $W = W_j$, $D = \Delta W$, $Y = X(r,B;u)$, $Y_0 = X(m,b;u)$. Then
\[
\mathcal{F}(W) = r Y W - D r Y + u(Y W - D Y) B.
\]
The arguments $m Y_0 W, -D m Y_0, u(Y_0 W - D Y_0) b$ in $\mathcal{M}$ cancel. Replacing $V_B$ gives $b'_Z = \|Z\sqrt{B}\|_2 \le 1.01(b_Z + o_Z h_j)$. Changing $Y$ and moving $Y_0$ past $V^\dagger$ costs $a_Z [l_j + 3 a(u)(Ph)_j + 1.01 f(u) h_j]$. For term two multiply by $1.01$ and add $H_j(b_Z + \sqrt{u}\,b'_Z)$ for moving $D$ past $V$ by~\eqref{eq:a-20} and~\eqref{eq:a-B}. In term three changing $Y$ costs $2.01\sqrt{u}\,l_j b'_Z$. For $O = Y_0 W - D Y_0$, $p(O) \le 2.1 f(u)$ and $\|d(O)\|_w \le 12 f(u) H_j$. Replacing $O V_B$ by $V m^{-z} O b^z$ adds $1.01 u f(u)(12 + 2.1) H_j b'_Z$, proving~\eqref{eq:a-23}. For $p_*(P'), p_*(Q') \le 1$, testing with $\Delta(P')^\dagger Z (Q')^\dagger$ preserves the $o_Z$ bound and adds at most $o_Z\|d_*(P')\|_w$, $o_Z\|d_*(Q')\|_w$ to $a_Z, b_Z$ by moving factors past $V$.

\noindent\textit{Expansion.}
By $\mathcal{F}(AB) = \mathcal{F}(A)B + \Delta(A)\mathcal{F}(B)$ expand $\mathcal{F}(E)$ in $\Delta(P')\mathcal{F}(W_j)Q'$ with absolute weights $a_\lambda$ from $i$ to $j$. Normalize in $p_*$ and put $d_\lambda = \|d_*(P')\|_w + \|d_*(Q')\|_w$. Uniformly in $W$,
\begin{equation}\label{eq:a-24}
\left\|\left(\sum_{\lambda: i\to j} a_\lambda\right)_{ij}\right\|_\#
\le 240\epsilon^2/M^2, \quad
\sum_\lambda a_\lambda d_\lambda^2 \le 3\cdot 10^8 l^2 \epsilon^2 G^2 / M^2.
\end{equation}
For an evolved contraction $\tau_y O_S$ in the second-order integral take $U = \tau_y W_S$ with product Weyl average and $K' = \mathbb{E}\mathcal{F}(U) U^\dagger$. Since $r - K'$ intertwines the two actions, $\mathcal{F}(\tau_y O_S) = K'\tau_y O_S - \Delta(\tau_y O_S) K'$. Telescoping gives two terms per $j\in S$ with prefix, suffix, $U^\dagger$ and $\tau_y O_S$ normalized by $e^{0.01|S|/l}$ each. Integrate the derivative $\sum_{X\ni j}\mathcal{F}(\tau_y i[\beta h_X, W_j])$ of $\mathcal{F}(\tau_y W_j)$ from zero and repeat. Use $w_2$ initially, then $w_1$. After $d$ further steps the tail vanishes by the volume bound $|v|^d/d!$ and terminal trace norm bound $1 + e^{6\rho}$. Sum to get $24\epsilon^2 \int k(v) v^2 e^{4\epsilon|v|}\,dv/2$.

Mark one step. Its side factors cost $48 e^{|v|/4}(\mathsf{D} h)_S$ by~\eqref{eq:a-20}. Count $|S|^2$ endpoints and use $(\mathsf{D} h)_S^2 \le |S|\sum_{j\in S}(\mathsf{D} h)_j^2$. The cubic moment gives $5\cdot 10^6 l^2 \epsilon^b e^{|v|/2} G^2$. Apply column sums before and rows after the mark, allowing $24/4 = 6$ for an unmarked initial step. Mark choice and Cauchy--Schwarz each cost $d+1$, giving
\[
3\cdot 10^7 l^2 \epsilon^2 G^2 e^{|v|/2}(d + 1)^2 (4\epsilon)^d |v|^d/d!
\]
before integration against $v^2 k(v)/2$. Since $(d+1)^2 \le 4^d$, \eqref{eq:a-K} proves~\eqref{eq:a-24}.

\noindent\textit{Integration.}
For $Z = Z_i W$, $a_Z \le n_i$, $b_Z \le q n_i/\sqrt{s}$, $o_Z \le 3q/\sqrt{s}$ by $W r W^\dagger \le q^2 E_i r$, \eqref{eq:a-19} and the kernel in~\eqref{eq:a-B} applied to $\sqrt{r}(E_i r)^{-1/2}/\sqrt{s}$. Below $s_0 = (16 q l)^8$ replace $rE, \Delta(E)r$ by $V m^{-z} m E m^{-\bar{z}} V^\dagger$. The error $d(E) a_Z + d(\Delta E) b_Z$, \eqref{eq:a-21b} and $\mathbb{E} b_Z^2 \le n_i^2/s$ give
\[
3\eta(\sqrt{\log(1 + s_0)} + 1) G^2
\le 18\eta\sqrt{L_q}\,G^2 \le 0.0036 G^2,
\]
since $\sqrt{L_q}/M^2 \le 10^4$. Above $s_0$ apply~\eqref{eq:a-23} with $u = \sqrt{s}$, $H_\lambda = H_j + d_\lambda$. Each modified pairing costs at most
\[
200[l_j(\sqrt{s}) n_i(s) + q s^{-1/4}(l_j(\sqrt{s}) + H_\lambda)(n_i(s) + H_\lambda)].
\]
Let $A_0 = 240\epsilon^2/M^2$, $B_1 = 128 A_0 + 6\cdot 10^8 l^2 \epsilon^2/M^2$. Then $\sum a_\lambda H_\lambda^2 \le B_1 G^2$. The $L^\infty, L^2, L^1$ norms of $q s^{-1/4}$ here are $t_0, \sqrt{2}\,t_0, 4 t_0$, $t_0 = q/(16 q l)^2 \le 1/(512 l^2)$. By~\eqref{eq:a-24} and Cauchy--Schwarz the coefficient is at most
\[
200[\sqrt{2}\,A_0 + t_0(\sqrt{2}\,A_0 + (2 + \sqrt{2})\sqrt{A_0 B_1} + 4 B_1)] < 0.004
\]
since $M, l \ge 1$. This proves~\eqref{eq:a-22}, giving $\sum_i \mathbb{E} I_L \ge (1 - 0.091 - 0.01)^2 G^2 \ge D_\Lambda/8$ as in~\eqref{eq:a-26}.

\paragraph*{Physical costs.}
Let $\psi(x) = \int k(v) e^{-ivx}\,dv$, so $L^\dagger = \sum_\nu \psi(\beta\nu)(W^\dagger)_\nu$. With the sinc factor,
\[
\psi(x) = \int e^{-(x-u)^2/(4a)}\mu(du), \quad
\mu = c_M M \sqrt{\pi/a}\ \mathrm{Law}(U_1 + U_2 + U_3 + U_4)
\]
by characteristic functions of independent uniforms on $[-M,M]$. Thus mass $\le 2M\sqrt{\pi/a}$, density $\le \sqrt{\pi/a}$, support in $[-4M, 4M]$.

\noindent\textit{CKG.}
For the Gaussian filter $\psi = e^{-x^2/6}$ use $a = 1$, $\mu = \sqrt{3/2}\,N(0,1)$ above. Cauchy--Schwarz for the squared Hilbert norm in~\eqref{eq:a-17} gives
\[
\sum_i \mathbb{E} I_L \le
\left(\sqrt{2\pi}\int \frac{\mu'(u)^2}{g(u)}\,du\right)\mathcal{I}_{\mathrm{unit}}.
\]
Gaussian integration gives $3e/2$, and $e^{(u+1/2)_+} \le 1 + e^{u+1/2}$ gives $3(1 + e^{3/4})/(2\sqrt{2})$. For $C_1$ bound the integral by mass times maximum density times $\sup_{|u|\le 4M} 1/g(u)$.

\noindent\textit{Davies.}
Use $\mathcal{U}_v = \Ad(e^{ivH}\otimes I_R)$ with unscaled $H$. Testing on $\mathcal{U}_{-v} r$ preserves entropy and conjugates jumps by $\mathcal{U}_v$. Ces\`aro averaging on $[0,T]$ as $T\to\infty$ removes $e^{iv(\nu-\nu')}$ for distinct gaps, retaining equal gaps with degeneracies even at $\beta = 0$. For $c = 0.77$ in Theorem~\ref{thm:universal} or $1/8$ in Corollary~\ref{cor:expmom},
\[
c D_\Lambda \le \sum_i \mathbb{E}_W \sum_\nu |\psi(\beta\nu)|^2 I_{((W^\dagger)_\nu)^\dagger}
\le \sup_x \frac{|\psi(x)|^2}{\gamma(x)}\,\mathcal{I}_{\mathrm{unit}}.
\]
The Gaussian $\psi = e^{-x^2/4}$ gives $e^{1/2}$ or $1/c_*$. Otherwise $|\psi(x)|^2 \le (4\pi M^2/a) e^{-((|x|-4M)_+)^2/(2a)}$. Adding $x_+$ gives maximum exponent $4M + 1/2$ for Metropolis at $a = 1$. For general Davies $a = 1/2$ gives $\sup_x [x^2/2 - ((|x|-4M)_+)^2] = 16 M^2$.

For sum rates, $b_* C_1 \le e^{22 M^2}$ by $\log M \le (M^2 - 1)/2$. Use $y = \log(q/2)$, $\sqrt{L_q} \le \sqrt{\log(4l)} + \sqrt{y}$, $2y - 0.0022\sqrt{y} \ge -0.0022^2/8$ and $q^2 \ge 4$ for $C_0$.

\paragraph*{One-body systems at all finite $\beta$.}
Change Weyls unitarily to $\sqrt{q}\,|a\rangle\langle d|$ in local energy bases of $h_{\{i\}}$ (with local energy eigenvalues $E_a^{(i)}$ and local site Gibbs probabilities $p_a^{(i)} = \allowbreak e^{-\beta E_a^{(i)}}/\sum_{d=1}^q e^{-\beta E_d^{(i)}}$) before filtering or projecting, preserving Kraus sums. Each matrix unit at site $i$ has gap $x = \beta(E_a^{(i)} - E_d^{(i)})$ and unit rate $c(x)/q$, with $c(x) = \mathbb{E} g(x+N)$ for standard normal $N$ or $c = \gamma$ for Davies. Diagonal $M_b$ gives zero shift.

Since $|x| \le b = 2\beta J$ and $p_a^{(i)} \le e^b/q$, rates dominate $\lambda p_a^{(i)}$ from Corollary~\ref{cor:onebody}. Gaussian convolution gives $e^{-(x+1)^2/4}/\sqrt{2}$. Metropolis CKG dominates it and Jensen uses $\mathbb{E} N_+ = 1/\sqrt{2\pi}$. Davies uses $\gamma(x) = p_a^{(i)}/\max(p_a^{(i)}, p_d^{(i)})$ for Metropolis or the general envelope.

After subtracting these resets the stationary remainder dissipates by entropy monotonicity. Reset to $s_i = \sigma_i \otimes r_{\bar{i} R}$ dissipates $D(r\Vert s_i) + D(s_i\Vert r)$ at rate one, with forward term $g_i$. Strong subadditivity gives $S(\Lambda|R) \ge \sum_i S(i|\bar{i} R)$ by the chain rule, hence $D_\Lambda \le \sum_i g_i$. Changing one site attains equality.

\paragraph*{Singular inputs.}
Evolving $(1-\delta)r + \delta m$ preserves the lower bound $\delta m$. Integrate CMLSI and let $\delta\downarrow 0$ by continuity to get $D(r_t\Vert m) \le e^{-\kappa t} D_\Lambda$ with fixed reference marginal. CAT and propagation extend likewise.

Let $P$ be the support projection of $r$, $Q = I - P$, $A = \mathcal{L}_* r$. The zero eigenvalue branches of the analytic Hermitian curve have slopes given by $Q A Q = \sum Q V r V^\dagger Q \ge 0$. Positive trace gives increment $t\log t\,\Tr QAQ + O(t)$ and infinite dissipation. Otherwise zero branches are $O(t^2)$ and contribute $o(t)$. Since $\Tr PAP = 0$, the right derivative is $\Tr A(P\log(r|_P)P - \log m)$. Exponential decay gives CMLSI.
\section{Modular Dobrushin Contraction Criterion and Certified High-Temperature Interval}\label{app:dobrushin}

\paragraph{Proof strategy.}
Single-site relative-entropy gaps $g_i^A$ along deletion chains are controlled via orthogonal projection in the variational norm $N_{r, T_i r; s}$, so that a uniform projected contraction coefficient $\nu < 1$ implies complete approximate tensorization with constant $C_{\mathrm{AT}} = (1-\nu)^{-2}$.
Uniform finite locality bounds on the normalized modular resolvents and the modular flow generator then feed into an absolutely convergent filtered expansion and Fourier jump representation, converting static contraction into a dimension-independent complete modified logarithmic Sobolev inequality for Gaussian CKG, Metropolis CKG, and Metropolis Davies dynamics.
In the high-temperature regime $\beta k J \le 0.01\sqrt{2/k}$ ($k \ge 2$), common marginal tree expansions, real-time modular strip bounds, and Lagrange inversion yield an exact rational certificate establishing $\nu < 0.849904339$ and $C_{\mathrm{CAT}} \le C_{\mathrm{AT}} < 44.39$ uniformly in $n, q, R$, and $k \ge 2$.

\begin{theorem}\label{thm:dobrushin-certified}
Projected contraction with $\nu < 1$ implies complete approximate tensorization (CAT) with $C_{\mathrm{CAT}} \le C_{\mathrm{AT}} := (1-\nu)^{-2}$. Under Corollary~\ref{cor:dobrushin-cmlsi} it implies a complete modified logarithmic Sobolev inequality (CMLSI) for Gaussian CKG, Metropolis CKG, and Metropolis Davies. For $k \ge 2$,
\begin{equation}\label{eq:b-ht-summary}
\begin{aligned}
\beta k J \le 0.01\sqrt{2/k}
\quad\Longrightarrow\quad
&\nu < 0.849904339,\qquad C_{\mathrm{CAT}} \le C_{\mathrm{AT}} < 44.39 < 50,\\
&\mathcal{I}_{\mathrm{sum}}(r) \ge c(k) D_\Lambda .
\end{aligned}
\end{equation}
Here \eqref{eq:b-ht-summary} gives an admissible choice of $\nu$ and $c(k) > 0$ is uniform in $n, q, R$. For $k = 2$ the hypothesis is $\beta J \le 0.005$. For $k = 1$ use Corollary~\ref{cor:onebody} in Appendix~\ref{app:thm1} at every finite inverse temperature.
\end{theorem}

For $n = |\Lambda| \ge 1$ let $\mathcal{H}_\Lambda = (\C^q)^{\otimes n}$, $q \ge 2$ integral. The static criterion allows any faithful state $\sigma$ and unequal finite site dimensions. For dynamics take $0 \le \beta < \infty$, $\sigma = e^{-\beta H}/\Tr e^{-\beta H}$. In the $k$-body case $H = \sum_{X\subseteq\Lambda,\,1\le |X|\le k} h_X$ with integer $k \ge 1$, $h_X = h_X^\dagger$ on $X$, $J = \sup_i \sum_{X\ni i} \|h_X\|_\infty < \infty$. The bounds cover both $J > 0$ and $J = 0$. Use natural logarithms, ordinary traces, operator norm $\|\cdot\|$, and Hilbert--Schmidt or Euclidean norm $\|\cdot\|_2$.

\subsection{Projection, deletion, and entropy production}\label{sec:b-proj}

For any quantum reference $R$, $\dim R < \infty$, and $r = \rho_{\Lambda R}$ put $m = \sigma \otimes r_R$, $r_R = \Tr_\Lambda r$. Define
\[
D_A = D(r_{AR}\Vert\sigma_A \otimes r_R),\qquad
g_i^A = D_A - D_{A\setminus\{i\}},\qquad
H_i^* = \max_{A\ni i} \sqrt{g_i^A}.
\]
Here $D(b\Vert c) = \Tr b(\log b - \log c)$ on the support of $c$, with value $+\infty$ if support inclusion fails. Put $g_i = g_i^\Lambda$. Locally $r, m$ denote the states on $AR$. Choose faithful densities $t_i$,
\[
T_i b = t_i \otimes \Tr_i b,\qquad
T_i^* O = I_i \otimes \Tr_i(t_i O),\qquad
T_S = \prod_{i\in S} T_i .
\]
Normally $t_i = I_i/q$, $T_i = E_i$. Pad deleted sites with $t_i$. The adjoint $T_i^*$ is a conditional expectation onto the algebra $\mathcal{N}_i$ of operators trivial on $i$. Both maps are bimodular over it. Expanding $\log T_i r = \log t_i + \log r_{(A\setminus\{i\})R}$ gives
\begin{equation}\label{eq:b-gi-decomp}
g_i^A = D(r\Vert T_i r) - D(m\Vert T_i m)
  - \Tr(r - m)(\log m - \log T_i m).
\end{equation}

Work first with faithful inputs. Let $\mathsf{L}, \mathsf{R}$ denote left and right multiplication, $s > 0$, $d\mu = ds/s$, $f(s) = (1+s)^{-1}$, $a(s) = s f(s)^2$. Put
\[
N_{b,c;s}(Y)^2 = \|\sqrt{b} Y\|_2^2 + s\|Y\sqrt{c}\|_2^2,\qquad
X(b,c;s) = (\mathsf{L}_b + s\mathsf{R}_c)^{-1} b,\qquad
X_i(b;s) = X(b, T_i b; s).
\]
With $\langle Y, Z\rangle = \Tr Y^\dagger Z$,
\[
D(b\Vert c) = \int_0^\infty
\Bigl[\max_Y \{2\Re\langle Y, b\rangle - N_{b,c;s}(Y)^2\}
  - f(s)\Tr b\Bigr]\,d\mu .
\]
Maximization gives $X(b,c;s)$, then in mixed eigenbases use $\int [\lambda/(\lambda+s) - f]\,d\mu = \log\lambda$ for $\lambda > 0$. For $c = T_i b$ fixed trials are linear in $b$. Subtract the tangent at $m$ and complete the square to obtain
\begin{equation}\label{eq:b-gi-int}
g_i^A = \int N_{r, T_i r; s}\bigl(X_i(r; s) - X_i(m; s)\bigr)^2\,d\mu .
\end{equation}
Differentiation is valid locally on positive matrices since $X$ is $I + O(s), O(1/s)$ at the two ends with derivatives $O(s), O(1/s)$.

\begin{theorem}[Projected influence]\label{thm:dobrushin-proj}
For distinct $i, j \in A$ let $\mathcal{P}$ be orthogonal projection onto $\mathcal{N}_j$ for the norm $N = N_{r, T_i r; s}$. Set
\[
D_{ij} = X_i(m; s) - X_i(T_j m; s),\qquad
\pi_{ij}^A(r) = \left(\int N(\mathcal{P} D_{ij})^2\,d\mu\right)^{1/2}.
\]
Suppose for every finite $R$, faithful input, and simultaneous choice of endpoints $(A_i \ni i)_i$ there are single-deletion chains from $\Lambda$ to $A_i$ with
\[
b_i = \sum_{A \to A\setminus\{j\}\text{ on chain }i} \pi_{ij}^A(r_{AR}),\qquad
\|b\|_2 \le \nu \|H^*\|_2
\]
for the same $0 \le \nu < 1$. Then $D_\Lambda \le (1-\nu)^{-2} \sum_i g_i$.
\end{theorem}

\begin{proof}
On $\mathcal{N}_j$ replacing $r$ by $T_j r$ preserves $N$. Taking $\Tr_j$ of the normal equation gives $\mathcal{P} X_i(r; s) = X_i(T_j r; s)$. By \eqref{eq:b-gi-int}, $\sqrt{g_i^{A\setminus\{j\}}} \le \sqrt{g_i^A} + \pi_{ij}^A$. Choose maximizing endpoints. Then $\|H^*\|_2 \le (\sum_i g_i)^{1/2} + \nu \|H^*\|_2$ and telescoping down to $D_\varnothing = 0$ gives $D_\Lambda \le \|H^*\|_2^2$. For singular inputs restrict $R$ to $\supp r_R$ and approximate by $(1-\delta)r + \delta m$, $0 < \delta < 1$. Continuity follows from $D_A = -S(r_{AR}) + S(r_R) - \Tr r_A \log \sigma_A$, with $S(b) = -\Tr b\log b$. For singular $\sigma$ the conclusion on $D_\Lambda < \infty$ follows if the criterion holds uniformly for $(1-\delta)\sigma + \delta I/\Tr I$, by convergence on each support.
\end{proof}

\subsubsection{Estimating the projection}

Put $z = 1/2 + it$, $w(t) = \pi/(2\cosh^2 \pi t)$, $V_b = b^z$, $V = V_r$. Use $\|\cdot\|_w$ for $L^2(w(t)\,dt)$. For $S \subseteq A$,
\begin{equation}\label{eq:b-es-bound}
e_S = \|V - V_{T_S r}(T_S m)^{-z} m^z\|_2,\qquad
\|e_S\|_w^2 \le D_A - D_{A\setminus S} \le \sum_{l\in S} (H_l^*)^2 .
\end{equation}
Indeed restrict the variational problem for $(r, m)$ to operators trivial on $S$. Its optimizer is $Y_s = X(T_S r, T_S m; s)$. The right square gives $\int \|(X(r,m;s) - Y_s)\sqrt{m}\|_2^2\,ds \le D_A - D_{A\setminus S}$. Plancherel in $\log s$, using $\int_0^\infty s^{z-1}\lambda/(\lambda+s)\,ds = \pi \lambda^z / \sin\pi z$ and right multiplication by $m^{it}$, gives \eqref{eq:b-es-bound}. The last step telescopes.

For system operators define
\[
\Delta_m O = m O m^{-1},\qquad
\Theta = \Delta_m^{-z},\qquad
p(O) = \max_{a=0,\pm 1/2} \|\Delta_m^a O\|,\qquad
d(O) = \max_{C=O, O^\dagger} \|C V - V\Theta(C)\|_2 .
\]
Let $W$ range over the $q^2$ Weyl products of powers of cyclic shift and clock $\operatorname{diag}(e^{2\pi i j/q})_{j=0}^{q-1}$. They are unitary, $\Tr W^\dagger W' = q\delta_{WW'}$, and twirling gives $E_i$. Put $x_i = \max_{W_i} d(W_i)$. Then $d(PQ) \le p(P)d(Q) + d(P)p(Q)$. The approximant in \eqref{eq:b-es-bound} intertwines $O$ and $\Theta(O)$ on $S$, so
\begin{equation}\label{eq:b-do-bound}
d(O) \le (\|O\| + p(O)) e_S \qquad (\supp O \subseteq S).
\end{equation}

\paragraph{Projection estimate.}
Assume $K \ge 1$, $K^{-1} T_i m \le m \le K T_i m$, $p(X_i(m;s)) \le K f(s)$ and common nonnegative bounds for all $s > 0$ and all marginals,
\begin{equation}\label{eq:b-proj-hyp}
p(D_{ij}) \le a(s) U_{ij},\qquad
\|d(D_{ij})\|_w \le a(s) T_{ij},\qquad
\|d(X_j(m;s))\|_w \le a(s) P_j .
\end{equation}
The last bound applies on every set containing $j$, including $\{j\}$. Take $U_{ii} = T_{ii} = 0$, maximum row and column sums $U_r, U_c$ of $U$, $\|(\sum_j T_{ij})_i\|_2 \le T \|H^*\|_2$, $\|P\|_2 \le P_* \|H^*\|_2$. The following coefficient suffices whenever it is less than one,
\begin{equation}\label{eq:b-nu-formula}
\begin{aligned}
C &= 0.578 + 1.145/2 + 0.578 K^2,\qquad A_0 = 0.409 + KC,\\
A_1 &= 0.409 K + 0.578 K^2 + K^2 C + 0.578(K^2 + K)(K + P_*) + \sqrt{2(K^4 + 1)},\\
\nu &= A_0(T + U_r) + A_1\sqrt{U_r U_c}.
\end{aligned}
\end{equation}

\begin{proof}
Write $R_0 = T_j r$, $B = T_i r$, $C_0 = T_j B$ and $m', b, c$ for their equilibrium counterparts. Abbreviate $D = D_{ij}$, $L = U_{ij}$, $h_l = H_l^*$. Test $rD + sDB$ against $Z \in \mathcal{N}_j$, $N_{r,B;s}(Z) \le 1$. This gives the dual formula for $N(\mathcal{P} D)$. Put $u = \sqrt{s}$, $Y = X_j(B; u)$, $Y_0 = X_j(b; u)$, $A_u = \|\sqrt{B}(Y - Y_0)\|_2$, $F_u = \sqrt{u}\|(Y - Y_0)\sqrt{C_0}\|_2$. Use $B = BY + uYC_0$. Replace $rD, DBY, DY_0 C_0$ respectively by
\[
V_{R_0}(m')^{-z}\,\bigl[mD,\ DbY_0,\ DY_0 c\bigr]\,c^{-\bar{z}} V_{C_0}^\dagger .
\]
With coefficients $1, s, su$ these cancel in the pairing. Both outside factors belong to $\mathcal{N}_j$, $bY_0 + uY_0 c = b$, and the equilibrium normal equations give $\Tr_j(mD + sDb) = 0$.

Measure errors in $\|\cdot\|_w$ divided by $a(s)$ before inserting $1, s, su$. Deletion of $l$ costs $h_l$ by \eqref{eq:b-es-bound}, reversal at most $K h_l$ by the cross-factor bound $\sqrt{K}$. Pairing against $Z$ costs one for left factors $V_r, V_{R_0}$ and $1/\sqrt{s}$ for right factors $V_B^\dagger, V_{C_0}^\dagger$.
\begin{enumerate}
\item Move $D$ across $V_r^\dagger$ using the adjoint defect, change the right factor along $r, B, C_0$, then the left along $r, R_0$. This costs $T_{ij} + L(h_i + K h_j) + K^2 L h_j / \sqrt{s}$.
\item Replacing $D V_B$ by $V_{R_0} K_0$, $K_0 = (m')^{-z} D b^z$, costs $M_0 = K(T_{ij} + L h_i) + K^2 L h_j$ in Hilbert--Schmidt norm. Reverse the first deletion, move $D$ across $V_r$, then delete $j$. Also $\|K_0\| \le K^2 a(s) L$. In $DBY$ this error costs $M_0(1 + \sqrt{u}/2)/\sqrt{s}$. Indeed
\[
\|Z Y^\dagger \sqrt{B}\|_2 \le \|Z \sqrt{B}\|_2 + (\sqrt{u}/2)\|Z \sqrt{C_0}\|_2 .
\]
In mixed bases $\sqrt{B}(I - Y)$ equals $\sqrt{u C_0}$ multiplied entrywise by $\sqrt{v}/(1+v)$, $v = B_\mu/(u (C_0)_\nu)$. The Fourier density in $\log v$ is $(2\cosh \pi y)^{-1}$, of mass $1/2$, acting by unitary multiplications. Both right norms coincide. Replacing $V_B^\dagger Y$ via $Y_0$ by $b^{\bar{z}} Y_0 c^{-\bar{z}} V_{C_0}^\dagger$ costs a further $K^2 L[A_u + a(u) P_j + K f(u) h_j]$ by \eqref{eq:b-proj-hyp} at $B, b$.
\item Replace $Y_0 V_{C_0}$ by $V_B b^{-z} Y_0 c^z$ by reversing deletion and moving $Y_0$ across $V_B$. Apply the preceding $D V_B$ estimate. The cost is $[L K(a(u) P_j + K f(u) h_j) + K^2 f(u) M_0]/\sqrt{s}$. The omitted $su D(Y - Y_0) C_0$ costs $L s^{3/4} F_u$ including its coefficient.
\end{enumerate}

Optimize $Z$ at fixed $s$, restore coefficients and use $a(u) \le f(u) \le s^{-1/2}$. For $\alpha = 0, -1/2, 1/2, 3/4$ the beta integrals $\int a^2 s^{2\alpha}\,d\mu$ equal $1/6, 1/3, 1/3, 5\pi/16$, with roots below $0.409, 0.578, 0.578, 1.145$. Since $sa, s^{3/4}a \le 1$ and $\int (A_u^2 + F_u^2)\,du/u = g_j^{A\setminus\{i\}}$, these errors cost $L\sqrt{2(K^4 + 1)} h_j$. Thus with $b_K = 0.578(K^2 + K)$,
\[
\pi_{ij}^A \le A_0(T_{ij} + L h_i) + L\bigl[(A_1 - b_K P_*) h_j + b_K P_j\bigr].
\]
Sum over deletions and use $\|U\|_{2\to 2} \le \sqrt{U_r U_c}$.
\end{proof}

For fixed blocks, failure of \eqref{eq:b-nu-formula} alone leaves the projected criterion of Theorem~\ref{thm:dobrushin-proj} open.

\subsubsection{The three dynamics}

Write $H = \sum_e e P_e$ and $O_\nu = \sum_{e - e' = \nu} P_e O P_{e'}$. Equal Bohr frequencies are always grouped. For each site and each Weyl operator take the following jumps $J_a$, with $x_+ = \max(x, 0)$,
\begin{equation}\label{eq:b-jumps}
\begin{aligned}
\text{Davies:}\quad & e^{-(\beta\nu)_+/2}(W^\dagger)_\nu,\\
\text{CKG:}\quad & (2\pi)^{-1/4}\sqrt{g(u)}
  \sum_\nu e^{-(u-\beta\nu)^2/4}(W^\dagger)_\nu,\quad du,\\
& g_G(u) = e^{-(u+1)^2/2},\qquad g_M(u) = e^{-(u+1/2)_+}.
\end{aligned}
\end{equation}
This defines CKG continuously at $\beta = 0$. With $M_0 = \sum_a J_a^\dagger J_a$ (including integration), the sum-rate generator is
\[
\begin{gathered}
\mathcal{L}_* r = \sum_a J_a r J_a^\dagger - \{M_0, r\}/2 - i[B_{\mathrm{c}}, r],\\
(B_{\mathrm{c}})_{pl} = \frac{i}{2}(M_0)_{pl}\frac{a_l - a_p}{a_l + a_p},\qquad a_p = \sqrt{\sigma_p}
\end{gathered}
\]
in an energy eigenbasis. The correction vanishes for Davies. Unit rates divide the entire generator by $q^2$. All maps act trivially on $R$. Indeed the CKG frequency Gram kernel at $x = \beta\nu, y = \beta\nu'$ is $e^{-(x-y)^2/8} R_g((x+y)/2)$, where completion of squares gives
\[
R_G(d) = e^{-(d+1)^2/4}/\sqrt{2},\qquad
R_M(d) = \Phi(-d - 1/2) + e^{-d}\Phi(d - 1/2)
\]
with $\Phi$ the standard normal distribution function. Thus $R_g(d) = e^{-d} R_g(-d)$. Both CKG kernels and the Davies kernel $K_D(\nu, \nu') = \mathbf{1}_{\nu=\nu'} e^{-(\beta\nu)_+}$ satisfy $K(\nu, \nu') = e^{-\beta(\nu+\nu')/2} K(-\nu, -\nu')$ when indexed by physical gaps. Pair adjoint Weyls. At intermediate level $b$, $\sigma_b e^{-(x+y)/2} = a_p a_l$, giving $\sum_a J_a \sigma J_a^\dagger = \sqrt{\sigma} M_0 \sqrt{\sigma}$. The correction cancels $-(a_p - a_l)^2 (M_0)_{pl}/2$. The same reflection gives KMS symmetry of the Heisenberg gain in $\Tr\sqrt{\sigma} O^\dagger \sqrt{\sigma} P$, and $(-M_0/2 - i B_{\mathrm{c}})\sqrt{\sigma} = \sqrt{\sigma}(-M_0/2 + i B_{\mathrm{c}})$.

For an actual jump $L^\dagger$ put
\[
\begin{gathered}
\mathcal{T}_L(b; s) = (\mathsf{L}_b + s\mathsf{R}_b)^{-1}(b L),\\
R_L(s) = r\bigl(L - \mathcal{T}_L(m; s)\bigr) - s\mathcal{T}_L(m; s) r,\qquad
\ell_L(s) = \|(\mathsf{L}_r + s\mathsf{R}_r)^{-1/2} R_L(s)\|_2 .
\end{gathered}
\]
Then $I_L = \int \ell_L(s)^2\,d\mu$ is a positive semidefinite quadratic form in $L$, and on faithful inputs
\begin{equation}\label{eq:b-ep-quad}
\mathcal{I}(r) = -\Tr(\mathcal{L}_* r)(\log r - \log m)
  = \sum_a I_{J_a^\dagger}.
\end{equation}
The single-jump entropy derivative in the eigenbasis of $b$ is $\sum_{pl} b_p |L_{pl}|^2 \log(b_p/b_l)$. Use the variational formula with source $b L$, penalty $N_{b,b;s}^2$, subtraction $f\Tr b L L^\dagger$. Tangent subtraction and completion of squares give $I_L$. Commutators preserve entropy. Stationarity gives total tangent $-\Tr(\mathcal{L}_* r)\log m$, also for integrated jumps.

For all states use the right derivative $\mathcal{I}(r) = -\partial_{t+} D(e^{t\mathcal{L}_*} r\Vert m)|_{t=0} \in [0, +\infty]$. On $\supp r_R$, analytic Hermitian perturbation gives branches from zero of the form $\mu_j t + O(t^2)$, $\mu_j \ge 0$. A positive slope gives a $t\log t$ term and infinite production. Otherwise these branches contribute $o(t)$. Data processing gives the sign. A faithful-state bound $\mathcal{I} \ge \kappa D_\Lambda$ integrates to $D(e^{t\mathcal{L}_*} r\Vert m) \le e^{-\kappa t} D_\Lambda$ for $t \ge 0$, since the reference marginal is fixed and regularized states stay above $\delta m$. Pass to the limit as in Theorem~\ref{thm:dobrushin-proj} and differentiate from the right to obtain the equivalent complete inequality for all states.

\subsubsection{From finite locality bounds to a rate}

Let $\|\cdot\|_\#$ denote the maximum absolute row or column sum, bounding the Euclidean operator norm. For $E_i$ use $U_i = W_i$ averaged uniformly. For weighted $T_i$ adjoin copies $F_i$ in states $t_i$ to $r, m$, and use $U_i = \mathrm{SWAP}_{iF_i}$ without averaging. Count $i, F_i$ as one location. Write $r^+, m^+$ for extended states, $\Delta = \Delta_{m^+}$, and $\operatorname{tr}_F$ for tracing the copies. Without copies these extensions and traces are identities. Use extended $p, d$. Copy Weyls have zero defect and system defects are unchanged.

\begin{corollary}\label{cor:dobrushin-cmlsi}
Assume the contraction in Theorem~\ref{thm:dobrushin-proj}. On the full system suppose there are $B \ge 2$ and a nonnegative matrix $D \ge I$ (entrywise) with $\|D\|_\# \le B$ and $B^{-1} I \le q t_i \le B I$. Require for every $s > 0$, every label, and all $t, V$ in the defect estimates
\begin{equation}\label{eq:b-loc-table}
\begin{array}{c|cc}
O & p(O) & d(O) \\ \hline
A_i = m(T_i m)^{-1},\ (X_i(m; s) - f I)/a & \le B & \le (Dx)_i \\[2pt]
(\mathcal{T}_{U_i}(m^+; s) - f U_i)/a & \le B & \le (Dx)_i \\[2pt]
O_S,\ \Delta O_S,\quad \|O_S\| \le 1 & \le B^{|S|} & \le B^{|S|} \sum_{l\in S} (Dx)_l .
\end{array}
\end{equation}
Here $O_S$ acts on any nonempty set of locations $S$, $V$ is any Hilbert--Schmidt vector on system and reference, tensored in the copy case with $\bigotimes_i t_i^z$. Put $\tau_v = \Delta^{-iv}$ on observables. For $P_i = U_i, W_i$ assume
\begin{equation}\label{eq:b-flow-deriv}
\begin{gathered}
\partial_v \tau_v P_i|_0 = \sum_{S\ni i} J_{iS}(P_i),\qquad
\supp J_{iS} \subseteq S,\qquad \|J_{iS}\| \le j_{iS},\\
\mathcal{J} = \left\|\left(\sum_{S\ni i,l} |S|^2 B^{4|S|} j_{iS}\right)_{il}\right\|_\# .
\end{gathered}
\end{equation}
Only uniform finiteness of $B, \mathcal{J}$ is required. With $h \ge 16 + B + \mathcal{J}$, $M = \exp(h^{24})$, $R_* = 4M + 2\log B$, put
\[
\begin{gathered}
C_b = \max\left\{
\frac{\sqrt{2\pi}\,\pi c_M^2 M}{2\min_{g=g_G,g_M,\ |u|\le R_*} g(u)},\
\pi c_M^2 M^2 e^{R_* + 1/2}\right\},\\
c_M^{-1} = \int_{\R} e^{-v^2} M \sinc^4(Mv)\,dv .
\end{gathered}
\]
Here $\sinc v = \sin(v)/v$ with value one at zero. Then
\begin{equation}\label{eq:b-cmlsi-rate}
\mathcal{I}_{\mathrm{sum}} \ge
\frac{q^2(1-\nu)^2}{B C_b h^{100}(1 + \log(2q))} D_\Lambda .
\end{equation}
Thus $\mathcal{I}_{\mathrm{sum}} = q^2 \mathcal{I}_{\mathrm{unit}}$ has a uniform rate.
\end{corollary}

For $T_i = E_i$ the two normalized resolvents suffice in \eqref{eq:b-loc-table}, with enlarged constants. As $s \to \infty$ they give $A_i - I, \Delta W_i - W_i$. Interpolation and adjunction bound $p(W_i)$. For Weyl products take $\|\Delta^a W_S\| \le b$ exponential in $|S|$, $a = 1/2, 1, 3/2$. Twirling compares $m^{2a}$ with $E_S m^{2a}$ within $b^2$ both ways (by operator convexity of inversion on $m^{-2a}$), so $\|\Delta^a O_S\| \le b^2$. For $U = \Delta W_S$ the average $\E U V \Theta(U^{-1})$ intertwines $\Delta O_S$ and its $\Theta$ image by Weyl invariance. Its distance to $V$ is at most $\max_U \|U\| d(U^{-1})$. Apply the product rule, using $\Delta^{-1} W_S$ for adjoints and $W_S$ for $O_S$. This costs only exponential factors. For $j_{iX} = 2\beta \|h_X\|$ one has $\mathcal{J} \le 2 k^3 B^{4k} \beta J$.

\begin{proof}[Proof of Corollary~\ref{cor:dobrushin-cmlsi}]
Set $k_M(v) = c_M e^{-v^2} M \sinc^4(Mv)$, $L_i = \int k_M(v)\tau_v U_i\,dv$, $\bar{I} = \sum_i \E I_{L_i}^+$, where $+$ uses the extended states. For $M \ge 1$ the substitution $y = Mv$ on $|y| \le 1$ gives $c_M \le e/(2\sin^4 1) < 3$ and
\[
\int |v| k_M(v) e^{a|v|}\,dv \le 8 e^{a^2/4}/M \qquad (a \ge 0)
\]
by $|\sinc y| \le \min(1, 1/|y|)$. Put $K_{il} = \sum_{S\ni i,l} B^{|S|} j_{iS}$ and $P_v = e^{|v| K D}$. Then $\|P_v\|_\# \le e^{h^2 |v|}$. Covariance $d_V(\tau_v O) = d_{\tau_{-v} V}(O)$ and integration of \eqref{eq:b-flow-deriv} give $\max_{W_i} d(\tau_v W_i) \le (P_v x)_i$ by iteration. Consequently $d(U_i - L_i) \le (Nx)_i$ with $\|N\|_\# \le 8 h^2 e^{h^4/4}/M$. For the filtered versions of \eqref{eq:b-loc-table} one can use $y = D(I + \int k_M P_v\,dv)x$ in place of $Dx$, $\|y\|_2 \le 3h\|x\|_2$, since the resolvent commutes with the flow.

The right square in \eqref{eq:b-ep-quad}, transformed as in \eqref{eq:b-es-bound}, gives $\int w\|(r^+)^z L - \Delta^z(L)(r^+)^z\|_2^2\,dt \le I_L^+$. Take adjoints and reverse $t$. The filtered family is adjoint closed up to phases. Writing $W_i = U_i(U_i^\dagger W_i)$ for uniform Weyls, or $W_i = U_i W_{F_i} U_i$ for a swap, gives $x_i \le 2 B^2 (\E d(U_i)^2)^{1/2}$. Absorbing $2 B^2 \|N\|_\# < 1/2$ yields
\begin{equation}\label{eq:b-xstar}
X_* = \Bigl(\sum_i \|x_i\|_w^2\Bigr)^{1/2} \le h^4 \sqrt{\bar{I}}.
\end{equation}

\medskip\noindent\textbf{Filtered expansion.}
For $\mathcal{F}(O) = r^+ O - \Delta(O) r^+$ we claim the absolutely convergent representation (including integrals)
\begin{equation}\label{eq:b-filtered-exp}
\mathcal{F}(U_i) = \sum_{\lambda:i\to j} a_\lambda P_\lambda \mathcal{F}(L_j) Q_\lambda,\qquad
p(P_\lambda), p(Q_\lambda) \le 1,\qquad a_\lambda \ge 0.
\end{equation}
With initial averaging, the weight matrix has $\#$ norm at most two, $\sum_{i,\lambda} a_\lambda m_\lambda^2 \le 6\|x\|_2^2$ for $m_\lambda = d(P_\lambda) + d(Q_\lambda)$, and $\sum_{i,\lambda} a_\lambda b_j \le 2\sum_j \E b_j$ for any nonnegative functions $b_j$ of the terminal label.

Integrate \eqref{eq:b-flow-deriv} once for $\mathcal{F}(U_i - L_i)$. For $O = \tau_y O_S$ let $V_S$ be the evolved product of independent Weyls on $S$ including copies. Put $K' = \E \mathcal{F}(V_S) V_S^\dagger$. Then
\[
\mathcal{F}(O) = K' O - \Delta(O) K',\qquad
\mathcal{F}(PQ) = \mathcal{F}(P) Q + \Delta(P)\mathcal{F}(Q).
\]
Indeed $r^+ - K'$ intertwines by averaging. Expand the product in $V_S$. Evolved copy factors have zero $\mathcal{F}$. Write each remaining $\mathcal{F}(\tau_y W_l)$ as its initial value plus the integral of its derivative. Recurse on the integral. At zero use $W_l = U_l W_{F_l} U_l$ in the copy case, ending in $\mathcal{F}(U_l)$.

Normalize prefix, suffix, $V_S^\dagger$, and local contraction by $B^{|S|}$ each. This costs $2 B^{4|S|} j_{iS}$ per exit $l \in S$, plus a terminal factor at most $2B^2$ for swap conversion. Use label-independent upper weights, absorbing contractions into factors, so the terminal Weyl is uniform. At depth $d \ge 1$ before the time volume $|v|^d/d!$, the weight norm is at most $h^4 (2h)^d$. For the squared defect mark one normalized factor, contributing at most $\sum_{l\in S} (D P_v x)_l$ before squaring. Sum columns before this mark and rows after it. Squaring and summing over exits cost $|S|^2$ as in \eqref{eq:b-flow-deriv}. The squared sum is thus bounded by
\[
h^8 (1 + d)^2 (2h)^d e^{2h^2 |v|} \|x\|_2^2
\]
including $(4d + 2)^2$ for Cauchy--Schwarz and mark choices. The remainder vanishes by the factorial and $\|\mathcal{F}(\tau_y W_l)\|_1 \le 1 + B$. Since $(1+d)^2 \le 4^d$, the first moment bound gives both coefficients at most $64 h^9 \exp((2h^2 + 8h)^2/4)/M < 1/2$. Iterate $\mathcal{F}(U) = \mathcal{F}(L) + \mathcal{F}(U - L)$ at the endpoint. Marking one of $p$ rounds gives bounds $2^{-p}$ and $p^2 2^{-p}$. Summing from zero proves \eqref{eq:b-filtered-exp}.

\medskip\noindent\textbf{Pairing with the conditional loss.}
At site $i$ write $b = T_i m$, $B_i = T_i r$, $A = A_i$, $X = X_i(m; s)$, $Z = X_i(r; s) - X$, $n_i = N_{r, B_i; s}(Z)$ and $G^2 = \sum_i \int n_i^2\,d\mu = \sum_i g_i$. Omitting copy identities, for any system $O$ we have
\begin{equation}\label{eq:b-pairing-id}
\E \operatorname{tr}_F\bigl[\mathcal{F}(O U A^\dagger) U^\dagger\bigr]
  = r O - m O b^{-1} B_i .
\end{equation}
Indeed $T_i^* A^\dagger = I$, $[U, b^+] = 0$, $\Delta(O U A^\dagger) = m O b^{-1} U$ and $\E \operatorname{tr}_F U r^+ U^\dagger = B_i$. With $\Pi(Y) = Y - A T_i Y$,
\[
r - A B_i = \Pi\bigl(\E \operatorname{tr}_F[\mathcal{F}(U) U^\dagger]\bigr).
\]
The subtracted term inside $\Pi$ is $m T_i^*(m^{-1} r)$, annihilated by $\Pi$. For any trial $Y$ let $a_Y = \|\sqrt{r^+} Y\|_2$, $b_Y = \|Y\sqrt{r^+}\|_2$, $o_Y = \|Y\|$. Moving the two terms to $V_{r^+} \Theta(\Delta O) V_{r^+}^\dagger$ gives
\begin{equation}\label{eq:b-pairing-bound}
|\langle Y, \mathcal{F}(O)\rangle| \le a_Y d(O) + b_Y d(\Delta O).
\end{equation}

Pair $J = r(I - X) - s X B_i = r Z + s Z B_i$ with $Z$, giving $n_i^2$. For $s < s_0 = (2q)^8$ use \eqref{eq:b-pairing-id} with $O = I - X$. The two defects of $O U A^\dagger$ in \eqref{eq:b-pairing-bound} are each at most $h^5 s f(s) y_i$, by \eqref{eq:b-loc-table} and $\Delta(O U A^\dagger) = s X U$. Here $a_{ZU} \le n_i$ and $\E b_{ZU}^2 \le n_i^2 / s$. For $s \ge s_0$ use instead $O = f I - X$ and add $s f (r - A B_i)$. Now the defects are bounded by $h^5 f y_i, h^5 y_i$ respectively since $\Delta(O U A^\dagger) = (s X - s f A) U$. These two direct contributions sum after integration to at most $h^9(1 + \sqrt{\log(2q)}) G X_*$ by Cauchy--Schwarz, using $\int_0^{s_0} (s + \sqrt{s})^2 f^2\,d\mu \le 2\log(1 + s_0)$ and $\int_{s_0}^\infty (f + s^{-1/2})^2\,d\mu \le 4$.

For the added term use $Y = (Z - T_i^*(A^\dagger Z)) U$. Then
\[
a_Y \le h^5(n_i + q s^{-1/2} y_i),\qquad
b_Y \le h^5 q s^{-1/2} n_i,\qquad
o_Y \le h^5 q s^{-1/2}.
\]
Indeed $r \le q^2 E_i r \le B q^2 B_i$ by twirling, also for $m$. Apply the half-mass kernel above to $\sqrt{r} B_i^{-1/2}/\sqrt{s}$ and its equilibrium analogue to get $\|Z\| \le \sqrt{B} q / \sqrt{s}$. For $b_Y$ use Schwarz for $T_i^*$ with invariant $B_i$, and $W r W^\dagger \le q^2 E_i r$ for Weyls. For $a_Y = \|Y^\dagger V_{r^+}\|_2$ use $T_i^* P = \E W^\dagger P q t_i W$ and move $A q t_i W$ past $V_r$ at cost $\|Z\| d(A q t_i W)$ (using $B^{-1} I \le q t_i \le B I$, so $p(A q t_i W) \le B^3$ and $d(A q t_i W) \le 2 B^3 y_i$, absorbed into $h^5$).

Insert \eqref{eq:b-filtered-exp} and set $Y' = P_\lambda^\dagger Y Q_\lambda^\dagger$, $y' = y_i + y_j + m_\lambda$. Moving these factors past $V_{r^+}$ adds at most $o_Y m_\lambda$ to either norm. With $u = \sqrt{s}$, $L = L_j$, $D_L = f(u) L - \mathcal{T}_L(m^+; u)$, one has exactly
\[
R_L(u) = u f(u)\mathcal{F}(L) + \mathcal{F}(D_L).
\]
Indeed $\Delta \mathcal{T}_L = \Delta L - u \mathcal{T}_L$. The filtered bounds give $d(D_L) \le y_j / u$ and $d(\Delta D_L) \le h^3 y_j$. Duality with $a_{Y'} + \sqrt{u}\,b_{Y'}$, \eqref{eq:b-pairing-bound}, and $u f(u) \ge 1/2$ now give
\[
|\langle Y', \mathcal{F}(L)\rangle| \le h^{12}
\bigl[n_i \ell_L(u) + q s^{-1/4}(n_i + y')(\ell_L(u) + y')\bigr].
\]
On this interval $q s^{-1/4}$ has $L^\infty, L^1, L^2(d\mu)$ norms $1/(4q), 1/q, \sqrt{2}/(4q)$. The weighted sums of $\|y'\|_w^2$ and $\int \ell_L(\sqrt{s})^2\,d\mu$ are at most $h^5 X_*^2$ and $4\bar{I}$ by \eqref{eq:b-filtered-exp} and $d\mu = 2\,du/u$. Cauchy--Schwarz bounds this contribution by $h^{20}(G + X_*)(\sqrt{\bar{I}} + X_*)$. Adding the direct terms and using \eqref{eq:b-xstar} gives
\begin{equation}\label{eq:b-ibar-bound}
G^2 \le h^{30}\bigl[(1 + \sqrt{\log(2q)}) G \sqrt{\bar{I}} + \bar{I}\bigr],\qquad
\bar{I} \ge G^2 / \bigl[h^{100}(1 + \log(2q))\bigr].
\end{equation}

\medskip\noindent\textbf{Physical jumps.}
Let $\mu_M$ be the law of the sum of four independent uniform variables on $[-M, M]$ multiplied by $c_M M \sqrt{\pi}$. Its density is bounded by $c_M \sqrt{\pi}/2$. Fourier transformation gives
\[
\psi(x) = \int k_M(v) e^{ivx}\,dv = \int e^{-(u-x)^2/4}\,\mu_M(du).
\]
For Weyls, $L_i^\dagger = \sum_\nu \psi(\beta\nu)(W_i^\dagger)_\nu$. For the swap diagonalize $t_i$ with eigenvalues $t_a = e^{-\eta_a}$ and write $L_i = \sum_{ab} L_{ab} \otimes |b\rangle\langle a|_{F_i}$. Then
\begin{equation}\label{eq:b-swap-blocks}
I_{L_i}^+ = \sum_{ab} t_b I_{L_{ab}},\qquad
L_{ab}^\dagger = \sum_\nu \psi(\beta\nu + \eta_a - \eta_b)
  (|b\rangle\langle a|_i)_\nu .
\end{equation}
Block $ba$ has normal operator $t_b(\mathsf{L}_r + s(t_a/t_b)\mathsf{R}_r)$ and residual factor $t_b$. Substitution $s' = s t_a / t_b$ preserves $d\mu$. Evolving the swap and using evenness gives the second identity.

For CKG the shifted density $\rho$ is supported on $[-R_*, R_*]$. Cauchy--Schwarz in \eqref{eq:b-ep-quad} costs $\sqrt{2\pi}\int \rho^2/g \le C_b$. The matrix units and $W/\sqrt{q}$ are orthonormal bases, so their quadratic sums agree. Since $t_b \le B/q$, $\bar{I} \le B C_b q^{-2} \mathcal{I}_{\mathrm{sum}}$. For Davies apply CAT to \eqref{eq:b-ibar-bound} before replacing $r$ by $\mathcal{U}_v^\dagger r \mathcal{U}_v$, $\mathcal{U}_v = e^{ivH}\otimes I_R$. This fixes $m, D_\Lambda$ and conjugates the jumps. Ces\`aro averaging over $[0, T]$ as $T \to \infty$ eliminates exactly $\nu \ne \nu'$, even at $\beta = 0$. For $|d| \le 2\log B$,
\[
|\psi(x + d)|^2 e^{x_+} \le \pi c_M^2 M^2
  e^{x_+ - (|x| - R_*)_+^2/2} \le C_b .
\]
The same basis change bounds the averaged left side. This proves \eqref{eq:b-cmlsi-rate}.
\end{proof}

\subsection{A certified high-temperature interval}\label{sec:b-cert}

Assume $k \ge 2$, $\beta k J \le 0.01\sqrt{2/k}$, and $T_i = E_i$. Choose $\xi_2 = 0.02$, $\xi_k = 10^{-8}(1 + \lfloor 10^8 / \sqrt{1250 k}\rfloor)$ for $3 \le k \le 5$, and $\xi_k = \xi_5 \sqrt{5/k}$ thereafter. Thus $2\beta k J \le \xi = \xi_k \le 0.02$.

\subsubsection{Common expansions on all marginals}

A positive series $F(y) = \sum_{d\ge 1} F_d y^d$ dominates a rooted family if its degree $d$ terms at $i$ have records $S \ni i$, $|S| \le kd$, operator norm bounds $w_{iSd}$ independent of the marginal and label, and
\begin{equation}\label{eq:b-series-dom}
\sup_i \sum_S w_{iSd} \le F_d/k,\qquad
\sup_l \sum_{i,\,S\ni l} w_{iSd} \le d F_d .
\end{equation}
Records may repeat. A term depends only on $S \cap A$ and acts there. The second sum counts a marked site. Use the small solutions at zero
\begin{equation}\label{eq:b-eqgr}
E = \xi y e^{2E},\qquad
Q = E/(1 - E/k),\qquad
G = Q(y e^{2E}) - Q(y e^E),\qquad
R = G(2 + Q) + 2 Q^2 .
\end{equation}
For $1 \le y \le e^{0.2}$ even the shifted arguments have $E < 0.04$ by substitution of $0.04$ as a supersolution.

Same-root products cost $F_1 F_2 / k$, marking either factor. Attaching a degree $p$ child to a degree $d$ parent costs $d F_d B_p$ for child series $B$ and at most $kd$ attachment sites. Marks in parent and child cost $d^2 F_d B_p, dp F_d B_p$ respectively, fixing the attachment site first for a child mark. For $l$ children divide ordered choices by $l!$, fixing one attachment for a child mark. Thus families cost $e^{dB}$.

For $\Delta = \Delta_m$ let $M^\pm = \Delta^{\pm 1} W_i - W_i$, $D_i = (E_i m) m^{-1} - I$, $Q^\pm = m^{\pm 1}(E_i m)^{\mp 1} - I$. We claim $E$ dominates $M^\pm, D_i$ and $Q$ dominates these and $Q^\pm$. On the full system, nonzero nested commutators give connected words of intersecting interaction sets with union containing $i$ and weight $\prod_X (2\beta\|h_X\|)/d!$ counting occurrences. Anchored at a specified site the sum is bounded by $T/k$, $T = \xi y e^T$. Choose a root edge through the anchor and a labelled spanning tree. Each child meets one of at most $k$ parent sites, and distributing labels cancels the factorial, giving the exponential. Reanchor at a marked site and sum over at most $kd$ original roots to get \eqref{eq:b-series-dom}.

For $D = \Lambda \setminus A$ set $\mathcal{K}_D(O) = \Tr_D(O\sigma)\sigma_A^{-1}$, padded by identities. For $i \in A$, $M^+_A = \mathcal{K}_D(M^+_\Lambda)$, and for $j \in D$ partial trace cyclicity gives
\begin{equation}\label{eq:b-elim-id}
\mathcal{K}_D(O) = \mathcal{K}_D(E_j O)
  + \E_{W_j} \mathcal{K}_D\bigl(W_j^\dagger O(\Delta_\sigma W_j - W_j)\bigr).
\end{equation}
Process positions in a fixed queue. Skip retained sites. At a deletion trace or attach one full word and queue all its positions, even those previously visited. Empty branches encode either skip or trace according to $A$. Trees cost $T(y e^E) = E$. After $N$ visits completing with empty branches injects unfinished records into degree $\ge N/k$ for fixed $A, N$. The summable tail times $\|\mathcal{K}_D\|$ vanishes in finite volume. Take adjoints for negative powers. Now $D_i = \E W_i^\dagger M^+$, $Q^- = D_i^\dagger$, $Q^+ = (I + D_i)^{-1} - I$, proving the claim by products. By similarity of $I + D_i$ to $m^{-1/2}(E_i m) m^{-1/2}$,
\begin{equation}\label{eq:b-order-comp}
e^{-\ell/k} E_i m \le m \le e^{\ell/k} E_i m,\qquad
\ell = 0.022,\qquad
-k\log\bigl(1 - E(1)/k\bigr) \le Q(1) < \ell .
\end{equation}

Applying $\Delta^{\pm 1} - I$ to a $Q$ term costs $G$. Indeed for retained $O$, $\Delta_m O = \mathcal{K}_D(\Delta_\sigma O)$. At least one new component occurs and each meets the old support. Interleavings cancel factorials. With elimination trees these components cost $e^{dE} - 1$, and elimination on old positions costs $e^{dE}$.

For $X_i(m; s)$ take $\mathcal{D} O = m O (E_i m)^{-1}$, $O_0 = I$. For $\mathcal{T}_{W_i}(m; s)$ take $\mathcal{D} = \Delta$, $O_0 = W_i$. Both are $\mathcal{D}(\mathcal{D} + s)^{-1} O_0$. Put $B_\pm = (\mathcal{D}^{\pm 1} - I) O_0$. Then
\begin{equation}\label{eq:b-second-diff}
(\mathcal{D}^{\pm 2} - \mathcal{D}^{\pm 1} - I + \mathcal{D}^{\mp 1}) O_0
  = (\mathcal{D}^{\pm 1} - I) B_\pm + B_+ + B_-
\end{equation}
costs $R$. For the first resolvent the first term costs $G(1 + Q/k) + Q^2/k$ by $\mathcal{D}^{\pm 1} O = (\Delta^{\pm 1} O)(I + Q^\pm)$. The sum costs $G + Q^2/k$ by $\Delta Q^- = D_i$ and $Q^+ + D_i = -Q^+ D_i$. For the second resolvent use $\Delta M^- = -M^+$ to get $2G$. Both signs use the same tree bounds by adjunction, padding the shorter geometric expansion with zeros.

For $s \ge 1$ use the exact identity
\begin{equation}\label{eq:b-resolvent-id}
\frac{\lambda/(\lambda + s) - f(s)}{a(s)}
= (\lambda - 1) - (\lambda^2 - \lambda - 1 + \lambda^{-1})
  \frac{\lambda}{(\lambda + 1)(\lambda + s)} .
\end{equation}
For $s < 1$ invert both arguments and negate. In $\log\lambda$ the last multiplier is a product of two translates of $1/(2\cosh(y/2))$ divided by $\sqrt{s}$. In the convention $g(y) = \int \widehat{g}(u) e^{iuy}\,du$, the absolute Fourier density is bounded by the convolution of two $\operatorname{sech}(\pi u)/2$, equal by integration to $b_0(u) = |u|/(2\sinh(\pi|u|))$. Hence the remainder uses \eqref{eq:b-second-diff} evolved by $\mathcal{D}^{iu}$ in either direction. Write
\[
L(t) = \int b_0(u) e^{t|u|}\,du
  = 2\sum_{j\ge 0} \bigl((2j+1)\pi - t\bigr)^{-2} \qquad (0 \le t < \pi).
\]
Then $L(0) = 1/4$, $L(0.4) < 0.317$, $L(0.8) < 0.419$, and the increments from $0$ to $0.4$, $0.4$ to $0.8$, $0$ to $0.8$ are below $0.067, 0.103, 0.169$. For rational verification use $\pi > 3.14159$ in the first $100$ terms (or their differences, decreasing in $\pi$), adding $1/[3.14159(199 \cdot 3.14159 - t)]$ for the larger tail by integration.

\subsubsection{Real modular time}

The following estimates also apply to the weighted replacements in Appendix~\ref{app:weak}. Write $m' = T_j m$, $h = m, m'$, $\delta$ for their difference, $\alpha_h(u) = \Delta_h^{iu}$, and $C_{i,h} = h^{iu}(T_i h)^{-iu}$. Thus $\mathcal{D}^{iu} O$ is $\alpha_m(O) C_{i,m}$ or $\alpha_m(O)$. Fix $m, V$ in $p, d$. For contractions on a degree $d$ record,
\[
p(\alpha_h O),\ p(C_{i,h}) \le H_d = e^{0.033 d}.
\]
Indeed \eqref{eq:b-order-comp} iterated on the support costs $e^{\ell d}$ for $p_h$, and changing to $m$ costs $e^{\ell/k}$. For the cocycle insert $(T_i h)^{\pm 1/2}$ between the two factors, costing at most $e^{2\ell/k}$ in total. In particular $p(W_i) \le K = 1.012$.

Let $F = e^{0.4|u|}$, $U = \alpha_h W_i$ or $C_{i,h}$. Seek bounds
\begin{equation}\label{eq:b-realtime-ansatz}
d(U) \le F v_i,\qquad
p(\delta U) \le (F - 1) b_{ij},\qquad
d(\delta U) \le (F^2 - 1) c_{ij},
\end{equation}
with $v, c$ nonnegative linear functions of $x$. Set $J_{Sj} = 1_{j\in S}$ and use set subscripts for sums. For a recorded term evolved by $\alpha_h$, optionally multiplied on the right by $C_{i,h}$, the following bounds omit its weight times $H_d^6$,
\begin{equation}\label{eq:b-realtime-table}
\begin{array}{c|l}
p & 1 \\
d & 3 F v_S \\
p\delta & 2 J_{Sj} + 3(F - 1) b_{Sj} \\
d\delta & 6 J_{Sj} F v_S + 15(F^2 - F) v_S b_{Sj} + 3(F^2 - 1) c_{Sj}.
\end{array}
\end{equation}
To see this first absorb the time factors in $v, b, c$. For $U_h = \alpha_h W_S$, a product of evolved Weyls, telescoping and bounding every subproduct by $H_d$ give
\[
d(U_h) \le H_d v_S,\qquad
p(\delta U_h) \le H_d^2 b_{Sj},\qquad
d(\delta U_h) \le H_d^2(c_{Sj} + 2 v_S b_{Sj}).
\]
The average $\E U_h V \Theta(U_h^\dagger)$ intertwines the whole evolved algebra and differs from $V$ by at most $H_d v_S$, using unitarity. Hence $d(\alpha_h O) \le 2 H_d^2 v_S$. Likewise $P = I - \E U_m U_{m'}^\dagger = -\E (\delta U_h) U_{m'}^\dagger$ satisfies $\delta \alpha O = \alpha_m(O) P - P \alpha_{m'}(O)$ for fixed $O$. Now $p(P) \le H_d^3 b_{Sj}$ and $d(P) \le H_d^3(c_{Sj} + 3 v_S b_{Sj})$, giving bounds $2 H_d^4 b_{Sj}$ and $2 H_d^4 c_{Sj} + 10 H_d^5 v_S b_{Sj}$ for this difference. The product rule for the cocycle, $i \in S$, and a coefficient change bounded by $2 J_{Sj}$ times the weight yield \eqref{eq:b-realtime-table}.

For a finite sum of real exponentials $\Phi(\zeta) = \sum_a e^{a\zeta} B_a$,
\begin{equation}\label{eq:b-strip-deriv}
\partial_u \Phi(iu) = i\int_{\R} \tfrac{\pi}{8}
\operatorname{sech}^2(\pi y/2)
\bigl[\Phi(1 + i(u + y)) - \Phi(-1 + i(u + y))\bigr]\,dy .
\end{equation}
The Fourier multiplier of the kernel is $a/(2\sinh a)$ by the beta integral. Subtract $\Phi(i(u + y))$ at both boundaries. For $\Delta_h^\zeta W_i, h^\zeta (T_i h)^{-\zeta}$ the increments are $\alpha_h M^\pm, \alpha_h Q^\pm C_{i,h}$ at time $u + y$. Twice the kernel has exponential moment at $t < \pi$, $t \ge 0$, at most $1 + 2t/(\pi - t)$ by its tail $2 e^{-\pi y}$ for $|u| > y \ge 0$. After time integration at $0.4, 0.8$ the bounds are $3.25(F - 1)$ and $2.125(F^2 - 1)$. With $\omega_{iS}$ the $Q$ weights multiplied by $e^{0.2 d} \ge H_d^6$ and summed over degree, take
\begin{equation}\label{eq:b-vbc-sys}
\begin{aligned}
v_i &= x_i + 9.75\sum_S \omega_{iS} v_S,\\
b_{ij} &= 3.25\sum_S \omega_{iS}(2 J_{Sj} + 3 b_{Sj}),\\
c_{ij} &= 2.125\sum_S \omega_{iS}\bigl[(6 J_{Sj} + 15 b_{Sj}) v_S + 3 c_{Sj}\bigr].
\end{aligned}
\end{equation}
Fix $A, j, r, m, t, V$, hence $x$. Take actual suprema over both flows, labels, and times divided by $F, F, F^2$. They are finite and satisfy the inequalities in \eqref{eq:b-vbc-sys} by enlarging time differences to exponentials. Use positive inverses successively, then reintegrate to restore the subtractions in \eqref{eq:b-realtime-ansatz}. Only coefficients are uniform across marginals. Padded state powers give $x_l = 0$ at deleted sites. For general vectors use actual defects.

\subsubsection{Summation and rational bounds}

Write $\partial = y\partial_y$, $q_a = \partial^a Q(e^\ell)$, $t_a = \partial^a Q(e^{0.2})$, $r_a = \partial^a R(e^{0.2})$, with derivatives taken before evaluation. By \eqref{eq:b-series-dom} the matrices of $\sum_S \omega_{iS} x_S$ and $\sum_S \omega_{iS} |S| x_S$ have $\#$ norms at most $t_1, k t_2$. Thus $v, b, \sum_j c_{\cdot j}$ have respective bounds
\[
V_* = (1 - 9.75 t_1)^{-1},\qquad
B_* = 6.5 t_1 V_*,\qquad
C_* = \frac{2.125(6 + 15 B_*) k t_2 V_*}{1 - 6.375 t_1}.
\]
Here $9.75 t_1 < 0.272$. For $2 \le k \le 4$ set $d_0 = \xi(1 + \ell)$, $l_0 = (2 + 2/k)\xi^2(1 + 0.4)$, and for $k \ge 5$ set both to zero. The first coefficients in \eqref{eq:b-eqgr} give $q_0, q_1 \ge d_0$ and $r_0, r_1/2 \ge l_0$. The following right sides suffice in \eqref{eq:b-proj-hyp},
\begin{equation}\label{eq:b-uructp}
\begin{aligned}
U_r &= 2(q_1 - d_0/k) + 0.5(r_1 - l_0/k) + 0.067 \cdot 3 B_* r_1,\\
U_c &= 2 q_1 + 0.5 r_1 + 0.067 \cdot 3 B_* r_1,\\
T &= 4\sqrt{(q_1 - d_0/k)(k q_2 - d_0)}\\
&\quad + (1 + K)\bigl[0.317 \cdot 6 V_*(k r_2 - 2 l_0)
  + 0.103 \cdot 15 B_* V_* k r_2 + 0.169 \cdot 3 r_1 C_*\bigr],\\
P_* &= 2 q_1 + 0.317 \cdot 3 r_1 V_*(1 + K).
\end{aligned}
\end{equation}
Indeed the leading difference in \eqref{eq:b-resolvent-id} costs $2 J_{Sj} e^{\ell d}$ per unit weight in $p$ and $4 J_{Sj} e^{\ell d}\|H_S^*\|_2$ by \eqref{eq:b-do-bound} in $\|d\|_w$. There are at most $kd - 1$ deletions. The row weight is at most $q_1 - q_0/k$, the total marked at any column at most $k q_2 - q_1$. Weighted Cauchy--Schwarz gives the square root. Without deletion, sum $H_l^*$ on $S$. For the remainder integrate \eqref{eq:b-realtime-table} against $b_0$. The row counts for $J_{Sj}$ and $J_{Sj} v_S$ give $r_1 - r_0/k$ and $k r_2 - r_1$ respectively, the latter also bounding the marked sum. The other terms use the three increments of $L$ and $\|x_l\|_w \le (1 + K) H_l^*$. Also $p(X_i - f I) \le a(s)(q_0 + r_0/4)/k$ with $(q_0 + r_0/4)/k < 0.012$.

For either full normalized resolvent use the zero-time Weyl average in the proof of \eqref{eq:b-realtime-table} (giving $2 H_d^2 x_S$) on the leading term for arbitrary $V$. The defect matrix norm is at most $2 t_1 + 0.317 \cdot 3 r_1 V_* < 1$. In \eqref{eq:b-loc-table} take $D$ equal to $I$ plus both matrices. The reduction after \eqref{eq:b-cmlsi-rate} uses $b = 2^{|S|}$ and costs at most $2 b^4$ in $d$. Thus $B = 64$, $h = 80 + 2 k^2 B^{4k}$ suffice in \eqref{eq:b-cmlsi-rate}, with $c(k) = (1 - 0.849904339)^2/(B C_b h^{100})$.

For the certificate use $z = \xi y$ in \eqref{eq:b-eqgr}. Lagrange inversion for $E = z e^{2E}$ gives for $d \ge 1$
\[
[z^d] Q = \frac{1}{d}\sum_{j=0}^{d-1}
\frac{(j + 1)(2d)^{d - 1 - j}}{k^j (d - 1 - j)!},\qquad
[z^d] e^{bE} = b(2d + b)^{d - 1}/d! .
\]
Thus a term $Q_p z^p$ contributes $Q_p z^p (e^{2pE} - e^{pE})$ to $G$. At $z = 0.1$ substitution gives $E \le 0.15$, $E(z e^{2E}) \le 0.23$, whence $Q, R < 1$. By positivity at $z \le 0.025$ the tail after degree $34$ for $\partial^a$, $0 \le a \le 2$, is at most $35^a (10z)^{35}$ since $d^a (10z)^d$ decreases there for $d \ge 35$. For $u = \ell, 0.2$ replace $e^u$ by $\sum_{j=0}^{20} u^j/j! + 2 u^{21}/21!$. Add the tails, round square roots up to multiples of $10^{-18}$, and use $\sqrt{2(K^4 + 1)} < 2.05$. Equations \eqref{eq:b-uructp} and \eqref{eq:b-nu-formula}, evaluated before rounding the columns for display, give strict upper bounds, listed in Table~\ref{tab:dobrushin-cert}.

\begin{table*}[t]
\centering
\caption{Certified rational upper bounds from \eqref{eq:b-uructp} and \eqref{eq:b-nu-formula} for the high-temperature interval $\beta k J \le 0.01\sqrt{2/k}$.}
\label{tab:dobrushin-cert}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$k$ & $U_r$ & $U_c$ & $T$ & $P_*$ & $\nu$ \\
\midrule
$2$ & $0.028157873$ & $0.049017873$ & $0.258677567$ & $0.062143207$ & $0.849904339$ \\
$3$ & $0.027038146$ & $0.038330204$ & $0.238106852$ & $0.045822246$ & $0.771895559$ \\
$4$ & $0.025131497$ & $0.032445631$ & $0.229668260$ & $0.037618068$ & $0.727010928$ \\
$\ge 5$ & $0.028601651$ & $0.028601651$ & $0.252873632$ & $0.032525722$ & $0.785069875$ \\
\bottomrule
\end{tabular}
\end{table*}

For $k \ge 5$ the only combinations with a positive power of $k$ are $k q_1 q_2, k r_2, k r_1 t_2$. Each has at least two powers of $\xi$ and the remaining coefficients are nonnegative in $1/k$. Thus $k = 5$ dominates. Finally $(1 - 0.849904339)^{-2} < 44.388$, proving \eqref{eq:b-ht-summary}.

\section{Weak Coupling at Arbitrary Finite Temperature and Mean-Field Necessity}\label{app:weak}

\paragraph{Proof strategy.}
For weak $k$-body perturbations of arbitrary bounded single-site fields $h_i$ at any finite inverse temperature $\beta > 0$, centering the fields and replacing uniform deletion with weighted conditional deletion $t_i \propto e^{-\beta h_i}$ yields convergent marginal tree expansions and rotated-strip modular bounds that satisfy the projected contraction criterion of Appendix~\ref{app:dobrushin}.
Adjoining thermal reference copies $F_i$ in states $t_i$ and applying the thermal swap $U_i = \mathrm{SWAP}_{iF_i}$ embeds this weighted conditional expectation into the physical jump operators of all three samplers via Corollary~\ref{cor:dobrushin-cmlsi}, giving CAT with constant approaching one at zero coupling and a uniform CMLSI rate $c(k, B_0) > 0$.
Conversely, a mean-field Curie--Weiss Ising model ($q = k = 2$, $h_i = 0$, $J_V \le 1$) develops a magnetization barrier for every $\beta\lambda > 1$ along which both $\sum_i g_i$ and all three entropy productions decay exponentially while $D_\Lambda = d_0 > 0$ stays constant, proving $\lambda_0(\beta) \le 1/\beta$ and matching the temperature scaling at zero field.

\subsection{Centered fields and thermal copies}\label{sec:c-weak}

\begin{theorem}\label{thm:weak-coupling}
Fix $0 < \beta < \infty$, an integer $k \ge 1$, and
\[
H = \sum_i h_i + \lambda \sum_{1 \le |X| \le k} v_X,\qquad
J_V = \sup_i \sum_{X\ni i} \|v_X\| < \infty,\qquad
B_0 = \tfrac{1}{2}\sup_i \beta\,\osc(h_i) < \infty .
\]
Terms are Hermitian, $\lambda \in \R$, and $\osc$ denotes spectral width (maximum minus minimum). Suppose
\begin{equation}\label{eq:c-hyp}
L = e^{(4+2B_0)k},\quad \epsilon = \beta|\lambda| J_V,\quad
\xi = 6k e^{(12k+8)B_0}\epsilon,\quad \rho = \xi L^{12},\quad
k L^2 \rho \le 10^{-14}.
\end{equation}
For every $n, q, R, r$ as in Appendix~\ref{app:dobrushin},
\begin{equation}\label{eq:c-conc}
D_\Lambda \le (1 - 10^6 k L \rho)^{-2} \sum_i g_i
  \le \tfrac{16}{9}\sum_i g_i,\qquad
\mathcal{I}_{\mathrm{sum}} \ge c(k, B_0) D_\Lambda,\qquad c(k, B_0) > 0
\end{equation}
for all three dynamics. For $J_V > 0$ this allows $|\lambda| \le 10^{-14}/(6 k^2 L^{14} e^{(12k+8)B_0}\beta J_V)$. For $J_V = 0$ there is no restriction. The CAT bound tends to one at zero coupling, where a change at just one site attains equality.
\end{theorem}

\begin{proof}
Subtract spectral midpoints without changing energy differences. Write $K_i = \beta h_i$ after centering, $K_0 = \sum K_i$, $K = \beta H$, $V_X = \beta\lambda v_X$. Use $T_i$ with $t_i = e^{-K_i}/\Tr e^{-K_i}$, $\Delta_0 = \Delta_{\otimes_i t_i}$. Then $\|K_i\| \le B_0$ and $\kappa_0^{-1} I \le q t_i \le \kappa_0 I$, $\kappa_0 = e^{2B_0}$.

\medskip\noindent\textbf{Weighted elimination.}
For real $|v| \le 3$ the derivative of $U(v) = e^{v K_0} e^{-v K}$ is $-\sum_X e^{v K_0} V_X e^{-v K_0} U(v)$. Expand $\Delta_\sigma^v O = \Delta_0^v(U(v) O U(v)^{-1})$ in ordered commutators. For initial support $S$ a degree $d$ word costs at most
\begin{equation}\label{eq:c-word-bound}
\|O\| e^{6B_0 |S|} \prod_{l=1}^d \bigl(6 e^{12B_0 k} \|V_{X_l}\|\bigr) / d! .
\end{equation}
The simplex costs $3^d/d!$, each commutator two, and rotation and final conjugation each $e^{6B_0 k}$ per edge. Each component meets $S$. For single-site inputs of norm $\le \kappa_0$ charge $e^{8B_0}$ per nonempty word. This gives the connected series of Section~\ref{sec:b-cert} with \eqref{eq:c-hyp}.

For $h = T_{\Lambda\setminus A}\sigma$ define $M^\pm(W) = \Delta_h^{\pm 1}\Delta_0^{\mp 1} W - W$ for single-site contractions. For retained roots apply $\mathcal{K}_D$ of \eqref{eq:b-elim-id} to the full positive increment. The elimination formula now reads
\begin{equation}\label{eq:c-weighted-elim}
\mathcal{K}_D(O) = \mathcal{K}_D(T_j^* O)
  + \E_W \mathcal{K}_D\bigl(W^\dagger O(\Delta_\sigma Q - \Delta_0 Q)\bigr),\qquad
Q = W q t_j,\qquad j \in D .
\end{equation}
Cycle $Q$ under the partial trace and use $\E Q W^\dagger = I$, $\Delta_0 Q = q t_j W$. Since $T_j^*$ contracts, the queue argument and adjunction give $E = \xi y e^{2E}$ for both signs. Absent roots give zero.

By twirling $D_i = (T_i h) h^{-1} - I = q t_i \E W^\dagger M^+(\Delta_0 W)$ costs $D(y) = \kappa_0^2 E(y)$. Hence $Q^{\pm, l} = h^{\pm l}(T_i h)^{\mp l} - I$ for $l = 1$ costs $P = D/(1 - D/k)$ as in Section~\ref{sec:b-cert}. If $\|D_i\| \le u \le 1/2$ then $e^{-2u} T_i h \le h \le e^{2u} T_i h$ by similarity as in \eqref{eq:b-order-comp}.

For this order comparison alone one may use
\[
z_0 = 6k e^{1 + k + 12B_0 k}\epsilon,\qquad
R_0 = e^{8B_0} z_0 / \bigl[k(1 - z_0)\bigr].
\]
If $z_0 < 1$ and $\kappa_0^2 R_0 \le 1/2$, take $u = \kappa_0^2 R_0$. For row sums alone keep $e^{8B_0}$ once. With $d^{d-1}$ rooted labelled trees, $d^{d-1}/d! \le e^d$, and attachment cost $(1 + x)^{kd} \le e^{kd}$ for preceding row sum $x \le 1$, the geometric sum is $R_0$, closing induction. Under both conditions, if additionally $z_0 \le 1/2$, then $2u \le 24 e^{1 + k + 12(k+1)B_0}\epsilon$.

To control the second powers use the ordered product
\[
I + Q^{\pm, 2} = (I + \Delta_h^{\pm 1} Q^{\pm, 1})(I + Q^{\pm, 1}).
\]
The transformed increment costs $Z = P(y e^{6B_0 k + 2E})$ by \eqref{eq:c-word-bound} on the initial record and $e^{dE}$ each for new components and elimination. Thus $P + Z + PZ/k$ dominates $Q^{\pm, 2}$. The free powers including copy fields fix $U_i = \mathrm{SWAP}_{iF_i}$. Hence $\Delta^{\pm 2} U_i - U_i$ costs $e^{12B_0} E$ by \eqref{eq:c-word-bound} with only one interacting site in the initial pair.

For each of $E, P, P + Z + PZ/k, e^{12B_0} E$ the first three moments $\partial^a$, $0 \le a \le 2$, at $y = L^6$ are at most $100\rho$. Indeed $E(y) \le 2\xi y$ for $y \le 4L^9$ by substitution, $P(y) \le 4L^2 \xi y$ there, and at $2L^6$ the shifted argument is at most $4L^9$. Use $e^{12B_0} \le L^6$ and $d^2 \le 2^{d+1}$. Thus the order comparison holds with $u \le 100\rho$.

\medskip\noindent\textbf{Rotating the strip.}
Use \eqref{eq:b-realtime-ansatz}--\eqref{eq:b-vbc-sys} with $H_d = L^d$. Insertion of $T_S h$, product half-powers including copies, and change of marginal together cost at most $e^{(2u + 2B_0)|S| + 2u}$. The cocycle costs $e^{4u}$. In \eqref{eq:b-strip-deriv} use the ordered products
\[
\Phi(\zeta) = \Delta_h^\zeta \Delta_0^{-\zeta} W_i,\qquad
\Phi(\zeta) = h^\zeta (T_i h)^{-\zeta}.
\]
At time $v$ the boundary increments are $\alpha_h(v) M^\pm(\Delta_0^{-iv} W_i)$ and $\alpha_h(v) Q^{\pm, 1} C_{i,h}(v)$. To reach time $v_0$, hold input $\Delta_0^{iv_0} W_i$ fixed throughout integration. Take the supremum $x_i'$ over all one-site contractions to include rotations. At fixed $A, j, r, m, t, V$ hold $x'$ fixed in the weighted suprema. The zero-time Weyl average gives $x_i' \le 2L^2 x_i$. Evolved copy Weyls have zero defect and difference. With $P$ weights at $L^6$, \eqref{eq:b-vbc-sys} gives in $x'$
\[
\|v\|_\# \le 2,\qquad \|b\|_\# \le 1300\rho,\qquad
\Bigl\|\sum_j c_{\cdot j}\Bigr\|_\# \le 6000 k \rho
\]
by the formulas for $V_*, B_*, C_*$.

For $\tau = e^y > 0$ factor
\[
\frac{\tau}{\tau + s} - f(s) = (\tau^2 - \tau^{-2}) F_s(y),\qquad
F_s(y) = \frac{s}{1 + s}\,\frac{\tau^2}{(\tau + s)(\tau + 1)(\tau^2 + 1)} .
\]
On $\Im y = \pm 1$ the modulus is at most $a(s)/(2\cosh(\Re y)\cos^2(1/2)\cos 1)$ by $|r e^{i\theta} + b| \ge (r + b)\cos(\theta/2)$ for $r, b \ge 0, |\theta| \le 2$. Shifting to both lines and applying Plancherel and Cauchy--Schwarz gives $\int e^{0.8|v|}|\widehat{F}_s(v)|\,dv \le 4a(s)$, using $\int e^{-0.4|v|}\,dv = 5$ and $\int (2\cosh y)^{-2}\,dy = 1/2$. Functional calculus for $O \mapsto h O (T_i h)^{-1}$ therefore gives
\begin{equation}\label{eq:c-resolvent-rep}
X_i(h; s) - f I = \int \widehat{F}_s(v)
  \alpha_h(v)(Q^{+, 2} - Q^{-, 2}) C_{i,h}(v)\,dv .
\end{equation}
For $\mathcal{T}_{U_i} - f U_i$ use $\Delta$ and $\Delta^2 U_i - \Delta^{-2} U_i$ without the cocycle.

Using both signs in \eqref{eq:b-realtime-table} costs a factor eight including the integral. The preceding moments imply $p(X_i - f I) \le 800\rho a(s)$ and in \eqref{eq:b-proj-hyp}
\[
U_r, U_c \le 2000\rho,\qquad T \le 12000 k\rho(1 + L),\qquad
P_* \le 4800\rho(1 + L).
\]
Indeed for $T$ the three terms before the factor $8(1 + L)$ are bounded by $100 k\rho(12 + 30 \cdot 1300\rho) + 300\rho \cdot 6000 k\rho$ in total. Here \eqref{eq:b-do-bound} gives $\|x_i'\|_w \le (1 + L) H_i^*$. Equation \eqref{eq:b-nu-formula} with $K = 2$ yields $\nu \le 10^6 k L \rho \le 1/4$.

\medskip\noindent\textbf{Thermal swap and dissipation.}
In \eqref{eq:c-resolvent-rep} and its swap version, division by $a(s)$ gives operator bound $800\rho$ and defect matrices of norm $\le 9600 L^2 \rho$ in Weyl variables. Letting $s \to \infty$ controls $A_i - I$. For $\Delta O_S$ use \eqref{eq:c-word-bound}, charging $e^{12B_0}$ per initial location, including its copy. Put $a = L^{1/k} = e^{4+2B_0}$. For a contraction on the final set of locations $S'$, comparison with $T_{S'} m$ on the system costs $e^{2u|S'|}$ in $p$. The product half-powers for the sites and copies cost at most $e^{2B_0|S'|}$. Thus $p \le a^{|S'|}$. Averaging products of system and copy Weyls at time zero as in \eqref{eq:b-realtime-table} gives $d \le 2 a^{2|S'|} x_{S'}$, since the copy defects vanish. A connected component of degree $d$ adds at most $kd$ locations, so charge it $a^{2kd} = L^{2d}$. Let $N_{il}$ sum these weighted connected records rooted at $i$ containing $l$. By \eqref{eq:b-series-dom}, $\|N\|_\# \le \partial E(L^2) \le 100\rho$, using positivity and the moment bound at $L^6$. Unmarked components cost at most $\exp(E(L^2)/k) \le 2$ per initial location. Mark either an initial site or one attached component, leaving the same exponential for the other components. Since $e^{12B_0} a^2 \le L^8$, both local entries of \eqref{eq:b-loc-table} satisfy $p \le (2L^8)^{|S|}$ and $d \le 2(2L^8)^{|S|}\sum_{i\in S}((I + N)x)_i$.

Take $B = L^{100}$, $D = I + N$ plus the two defect matrices just obtained. For \eqref{eq:b-flow-deriv} the on-site fields including the copy cost at most $4B_0$ at their location and the interacting terms cost $2\|V_X\|$ per root. Thus $\mathcal{J} \le k^3 B^{4k}(4B_0 + 2\epsilon)$. Formula \eqref{eq:b-swap-blocks} realizes the swap in the physical baths with shifts at most $2B_0$ and weights $t_b \le e^{2B_0}/q$. Taking in \eqref{eq:b-cmlsi-rate} $h = 16 + B + k^3 B^{4k}(4B_0 + 2)$, $\nu = 1/4$, and $q^2/(1 + \log(2q)) \ge 1$ gives $c(k, B_0) = 9/(16 B C_b h^{100})$. This proves \eqref{eq:c-conc}, including singular inputs by the right-derivative argument of Section~\ref{sec:b-proj}.
\end{proof}

\subsection{Necessity of a temperature-dependent threshold}\label{sec:c-curie-weiss}

\begin{theorem}\label{thm:curie-weiss}
Fix $\beta, \lambda > 0$ with $\beta\lambda > 1$. For $q = k = 2$, $h_i = 0$, $J_V \le 1$, uniform CAT fails and all three samplers lack uniform MLSI, hence CMLSI, under either normalization. For each of CAT and the three sampler CMLSIs separately, let $\lambda_0(\beta)$ be the supremum of $a \ge 0$ such that for every fixed $0 \le \lambda < a$ the corresponding bound holds uniformly over all volumes and all zero-field $q = k = 2$ interactions with $J_V \le 1$. Then $\lambda_0(\beta) \le 1/\beta$, matching the temperature dependence in \eqref{eq:c-hyp} at zero field. No claim at $\beta\lambda = 1$ is needed.
\end{theorem}

\begin{proof}
For odd $n$ take $v_{\{i,j\}} = -Z_i Z_j / n$ with $Z_i$ the Pauli matrix of eigenvalues $\pm 1$, all other terms zero. Then $J_V = (n-1)/n$. Write $b = \beta\lambda$, $M(x) = \sum_i x_i$ on $\{-1, 1\}^n$. With trivial reference, take the equilibrium law and faithful input
\[
\pi(x) = Z_n^{-1} e^{b M(x)^2 / (2n)},\qquad
r(x) = \pi(x)\bigl(1 + \tfrac{1}{2}\sgn M(x)\bigr).
\]
By symmetry $D_\Lambda = d_0 = \tfrac{3}{4}\log(3/2) + \tfrac{1}{4}\log(1/2) > 0$. Set $p_1 = \pi(M = 1)$. Given all spins except $i$, the likelihood ratio is constant unless their sum is zero. In that case the two choices have equal equilibrium weight and mean likelihood ratio one. Thus
\[
g_i = d_0 \pi(M - x_i = 0),\qquad \sum_i g_i = (n + 1) p_1 d_0 ,
\]
counting $(n + 1)/2$ majority spins at each of $M = \pm 1$.

Filtered Pauli matrices retain their monomial support, so the diagonal algebra is invariant and the correction commutes with diagonal inputs. Only $X, Y$ flip a spin. By reversibility, an unordered edge contributes $\pi(x) c(x, y)(f_x - f_y)\log(f_x/f_y)$ for rate $c$ and $f = r/\pi$. Only equal-energy crossings $1 \leftrightarrow -1$ contribute. With unit crossing rate the result is $I_1 = (\log 3)(n + 1) p_1 / 2$. By \eqref{eq:b-jumps} the sum-rate productions are exactly
\[
(\mathcal{I}_G, \mathcal{I}_M, \mathcal{I}_D)
  = 2 I_1 \bigl(e^{-1/4}/\sqrt{2},\ 2\Phi(-1/2),\ 1\bigr).
\]
Unit rates divide these by four.

Finally $p_1 = \binom{n}{(n-1)/2} e^{b/(2n)} / Z_n$. The two fully aligned configurations give $Z_n \ge 2 e^{bn/2}$, hence exponential decay for $b > 2\log 2$. For every $b > 1$ choose a small fixed $m > 0$. With $H(p) = -p\log p - (1 - p)\log(1 - p)$,
\[
H((1 + m)/2) + b m^2 / 2 = \log 2 + (b - 1) m^2 / 2 + O(m^4) > \log 2 .
\]
Stirling's formula at the allowed magnetization nearest $nm$ bounds $\log Z_n$ below by $n$ times the left side minus $O(\log n)$. Thus $(n + 1) p_1$ tends to zero exponentially while $D_\Lambda = d_0$. This proves the claimed obstruction for every strict $b > 1$.
\end{proof}

\section{Quantum Hamming Transport and Gibbs-Tilt Concentration}\label{app:transport}

\paragraph{Proof strategy.}
Assuming complete approximate tensorization (CAT) of relative entropy, we
bound the single-site entropy loss $g_i(\rho_t)$ along the Gibbs-tilted
path $\rho_t\propto\exp(\log\sigma+tF)$ by adjoining an independent copy of
site~$i$ and bounding the swap commutator via a Plancherel representation
in $\log s$ together with complex-time commutator bounds.
Integrating the resulting differential inequality $D(\rho_t\|\sigma)\le Cnt^2L^2$
yields both the quantum Hamming transport inequality and the Golden--Thompson
moment generating function bound in~\eqref{eq:d-transport-conc}.
In Section~\ref{subsec:d-spectral} we compare the tilted state $\omega$ with
its isospectral counterpart $Y=\sqrt{\sigma}A^2\sqrt{\sigma}$ via the Gibbs
variational inequality to obtain the local spectral concentration bound, and
construct a product-state counterexample showing that the spectral bound
fails for general Lipschitz observables.

Let $n=|\Lambda|\ge 1$, $q\ge 2$, $k\ge 1$ be integers and
$\mathcal{H}_\Lambda=(\mathbb{C}^q)^{\otimes n}$.
For $H=\sum_{X\subseteq\Lambda,\ 1\le |X|\le k}h_X$ with Hermitian terms on
$X$, put $J=\max_i\sum_{X\ni i}\|h_X\|<\infty$ in operator norm. Estimates
allow any positive upper bound for $J$.
Let $0\le\beta<\infty$ and $\sigma=e^{-\beta H}/\mathrm{Tr}\,e^{-\beta H}$.
Use natural logarithms except for the bit calculation in
Theorem~\ref{thm:storage}.
For any state $r$ with reference $1\le\dim R<\infty$, set
$r_R=\mathrm{Tr}_\Lambda r$, $m=\sigma\otimes r_R$, and
$E_i A=(I_i/q)\otimes\mathrm{Tr}_i A$. On the support of $r_R$, with
$D(a\|b)=\mathrm{Tr}\,a(\log a-\log b)$ on nested supports,
\[
 g_i(r)=D(r\|m)-D(E_i r\|E_i m)
 =D(r\|E_i r)-D(m\|E_i m)-\mathrm{Tr}(r-m)(\log m-\log E_i m).
\]
This includes singular states by continuity. Complete approximate
tensorization (CAT) means $D(r\|m)\le C\sum_i g_i(r)$ for all $R,r$.
Here $R$ can be trivial.

For Hermitian $O$ set
\[
 L=\|O\|_L=2\max_i\inf_{G=G^\dagger\ \mathrm{on}\ \Lambda\setminus\{i\}}
 \|O-I_i\otimes G\|,\qquad
 W_1(\rho,\sigma)=\sup_{L\le 1}\mathrm{Tr}\,O(\rho-\sigma).
\]

\begin{theorem}\label{thm:transport}
Suppose CAT holds with $C>0$. Write $H=H_0+\sum_X v_X$, $H_0=\sum_i h_i^0$
with single-site fields and $1\le |X|\le k$. Assume
\begin{equation}\label{eq:d-z-cond}
 z=k\beta\max_i\sum_{X\ni i}\|v_X\|
  \exp\!\left(\tfrac{\beta}{2}\sum_{j\in X}\operatorname{osc}(h_j^0)\right)
 \le 1/50,\qquad \operatorname{osc}(h)=\lambda_{\max}(h)-\lambda_{\min}(h).
\end{equation}
For every state $\rho$, Hermitian $O$, $F=O-\mathrm{Tr}(\sigma O)I$, and
$t\in\mathbb{R}$,
\begin{equation}\label{eq:d-transport-conc}
 W_1(\rho,\sigma)\le\sqrt{8CnD(\rho\|\sigma)},\qquad
 \mathrm{Tr}\exp(\log\sigma+tF)\le e^{CnL^2t^2}.
\end{equation}
In particular $C\le 2$ gives $\sqrt{16nD(\rho\|\sigma)}$.
Taking $H_0=0$ covers both $\beta kJ\le 2\cdot 10^{-6}e^{-2}$ and
$\beta kJ\le 0.01\sqrt{2/k}$ of Theorems~\ref{thm:universal}
and~\ref{thm:dobrushin-certified}. With $v_X=\lambda V_X$,
\eqref{eq:d-z-cond} permits arbitrary fixed field oscillations at
sufficiently small coupling as in Theorem~\ref{thm:weak-coupling}.
For $[O,\sigma]=0$ or under the local condition of
Section~\ref{subsec:d-spectral}, $\mathrm{Tr}\,\sigma e^{tF}\le e^{2CnL^2t^2}$.
Chernoff gives for $u,L>0$
\[
 \mathrm{Tr}\,\sigma\,\mathbf{1}_{\{|F|\ge u\}}\le 2e^{-u^2/(8CnL^2)}.
\]
The spectral bound fails for general Lipschitz observables.
\end{theorem}

\subsection{A swap estimate for the entropy loss}\label{subsec:d-swap}

Put $p(t)=\log\mathrm{Tr}\exp(\log\sigma+tF)$ and
$\rho_t=\exp(\log\sigma+tF-p(t))$. Adjoin a copy of site $i$ in
$\tau\propto e^{-\beta h_i^0}$, and write $a=\rho_t\otimes\tau$,
$b=\sigma\otimes\tau$, and $S$ for the swap. For $s>0$ let
$aX_s+sX_sb=a$. With ordinary Hilbert--Schmidt norm,
\begin{equation}\label{eq:d-swap-loss}
 g_i(\rho_t)\le\int_0^\infty
 \left(\|\sqrt{a}[X_s,S]\|_2^2+
 s M^2\|[X_s,S]\sqrt{b}\|_2^2\right)\frac{ds}{s},\qquad
 M=\|b^{-1/2}Sb^{1/2}\|.
\end{equation}
Maximizing $2\Re\mathrm{Tr}\,aX-\|\sqrt{a}X\|_2^2-s\|X\sqrt{b}\|_2^2$
gives $X_s$ with mixed-basis entries $a_j\langle j|l\rangle/(a_j+sb_l)$.
Integrating the maximum minus $1/(1+s)$ against $ds/s$ gives $D(a\|b)$
by scalar integration. Restriction off site $i$ gives the marginal formula.
Since $X_s$ acts trivially on the copy, $SX_sS$ misses $i$.
Complete squares there and use $X_s-SX_sS=[X_s,S]S$ for~\eqref{eq:d-swap-loss}.

Set $S_w=b^{-w}Sb^w$ and $K(w)=\|[S_w,F]\|$. Plancherel in $\log s$ bounds
\eqref{eq:d-swap-loss} by
\begin{equation}\label{eq:d-plancherel}
 t^2\int_{\mathbb{R}}\frac{\pi}{2}
 \left[
 \frac{u^2\sup_{w\in[0,iu]} K(w)^2}{\sinh^2(\pi u)}
 +M^2\frac{(1/4+u^2)\sup_{w\in[0,1/2+iu]} K(w)^2}{\cosh^2(\pi u)}
 \right]du.
\end{equation}
In log coordinates $X_s$ and $\sqrt{s}X_s$ use kernels $(1+e^x)^{-1}$ and
$1/(2\cosh(x/2))$, translated by $\log(a_j/b_l)$ with extra factor
$\sqrt{a_j/b_l}$ for the second. Their Fourier multipliers have moduli
$\pi/|\sinh\pi u|$ and $\pi/\cosh\pi u$ by the beta integral (transform the
derivative for the first since constants commute). This gives commutators
with $a^{w_*}b^{-w_*}$ at $w_*=iu$ or $1/2+iu$. Integrate along the straight
segments from zero,
\[
 \partial_w(a^w S_w a^{w_*-w})=t a^w[F,S_w]a^{w_*-w}.
\]
Multiply on the right by $b^{-iu}$ and, for the first segment only, on the
left by $\sqrt{a}$. This gives the weighted commutators. H\"older bounds each
Hilbert--Schmidt norm by $|tw_*|\sup K(w)$ since the real exponents of $a$
sum to $1/2$. More generally \eqref{eq:d-z-cond} may be replaced by
\eqref{eq:d-plancherel} being at most $t^2L^2$ per site for suitable faithful
copy states.

For real evolution by $\beta H$ including the copy field, the maximum
commutator of $F$ with evolved one-site unitaries, counting site and copy
together, is at most $Le^{4z|u|}$. Indeed, use the first commutator
estimate~\eqref{eq:g-comm-bounds} of Appendix~\ref{app:ckg-eb} in the
interaction picture. Field rotations preserve supports and norms, so its
time-dependent edge weights have the same bounds. Initial commutators are
at most $L$.

For $0\le y\le 1/2$ expand $S_y$ by conjugation with
$U(y)=e^{y\beta H}e^{-y\beta H_0}$ including the copy field, which cancels.
The terms of $U^{-1}U'$ are $\beta e^{y\beta H_0}v_X e^{-y\beta H_0}$,
bounded by the weights in~\eqref{eq:d-z-cond} before multiplication by $k$.
The $j$-th commutator must meet at most $1+(j-1)(k-1)$ current sites. Thus
order $l\ge 1$ has total norm at most $z^l/k$ by the simplex factor $y^l/l!$,
and support per word at most $lk$. Consequently
\[
 M\le(1-z)^{-1},\qquad K(y+iu)\le[1+2z/(1-z)^2]Le^{4z|u|}.
\]
The integral of $\pi u^2/(2\sinh^2\pi u)$ is $1/6$ by geometric expansion.
Inserting $e^{8z|u|}$ increases this by a factor at most $(1-4z/\pi)^{-3}$.
Use $\cosh^{-2}\pi u\le 4e^{-2\pi|u|}$ for the constant term. The coefficient
of $t^2L^2$ is at most
\[
 \frac{(1+2z/(1-z)^2)^2}{(1-z)^2}
 \left[\tfrac{1}{3}(1-4z/\pi)^{-3}+\frac{\pi}{2\pi-8z}\right]<1.
\]
Since $p'=\mathrm{Tr}\,\rho_t F$, $tp'-p=D(\rho_t\|\sigma)\le Cnt^2L^2$ by
CAT. Integrate $(p/t)'$ from zero for $t>0$ and repeat for $-F$. Optimize
$t\mathrm{Tr}\,\rho F\le D(\rho\|\sigma)+p(t)$ from $D(\rho\|\rho_t)\ge 0$
to get $W_1\le 2\sqrt{CnD(\rho\|\sigma)}\le\sqrt{8CnD(\rho\|\sigma)}$,
giving~\eqref{eq:d-transport-conc}. Zero seminorm means $F=0$.

\subsection{Spectral measurement}\label{subsec:d-spectral}

Write $F=\sum_f f P_f$, $h=\log\mathrm{Tr}\,\sigma e^{tF}$,
$A=e^{(tF-h)/2}$, $\omega=A\sigma A$, and $s_f=\mathrm{Tr}\,P_f\sigma$.
Measurement and data processing give exactly
\[
\begin{aligned}
 r_f&=\mathrm{Tr}\,P_f\omega=e^{tf-h}s_f,\\
 D(\omega\|\sigma)&\ge\sum_f r_f\log(r_f/s_f)=th'-h.
\end{aligned}
\]
If $[F,\sigma]=0$ then $h=p$. More generally, preparing
$\sqrt{\sigma}P_f\sqrt{\sigma}/s_f$ given $f$ gives $D(Y\|\sigma)\le th'-h$
for $Y=\sqrt{\sigma}A^2\sqrt{\sigma}$. Since $Y,\omega$ are isospectral,
the Gibbs variational inequality yields
\[
 th'-p\le D(\omega\|\sigma)\le th'-h+
 \mathrm{Tr}(Y-\omega)\log\sigma.
\]
For Hermitian terms $O=\sum_X o_X$ on $1\le |X|\le l$ sites put
$K=\max(k,l)\max_i\sum_{X\ni i}\|o_X\|$. The correction is the
$\omega$-expectation of $(\cosh(t\,\mathrm{ad}_F/2)-1)\log\sigma$.
Order $j$ in the exponential series costs at most $n\beta J(|t|K)^j$ since
the $j$-th commutator meets at most $j\max(k,l)$ sites. For $|t|K\le 1/2$
sum even orders from two, otherwise use $2n\beta J$ by trace distance. Thus
$h\le n(CL^2+8\beta JK^2)t^2$, giving the stated coefficient whenever
$8\beta JK^2\le CL^2$.

\paragraph{Counterexample.}
Let $H=-\sum_j Z_j$ and $O=\sum_j Z_j+X^{\otimes n}$ on qubits at any fixed
$\beta>0$. Product CAT with constant one follows by the conditional entropy
chain rule and strong subadditivity. Here $L\le 4$ and the mean is $mn$,
$m=\tanh\beta>0$. With probability at least $1-4/(m^2n)$ the initial string
has magnetization $a\ge mn/2$, by Chebyshev. On the pair consisting of this
string and its complement, $O=aZ+X$. The negative outcome has conditional
probability
\[
 (1-a/\sqrt{a^2+1})/2\ge
 [2\sqrt{n^2+1}(\sqrt{n^2+1}+n)]^{-1}.
\]
This polynomial probability of a deviation at least $mn$ contradicts the
spectral Gaussian bound for every volume-independent coefficient.

\section{Complete Proof of Theorem~\ref{thm:storage} (Shared-Hamiltonian Passive Storage Separation)}\label{app:storage}

\paragraph{Proof strategy.}
We construct a connected, noncommuting, planar square-lattice qubit
Hamiltonian coupling a five-qubit stabilizer code to sixteen syndrome chains
and series--parallel clock-switched reliability networks whose local
perturbative splittings select the $X$ or $Z$ eigenbasis of each record
qubit according to~\eqref{eq:e-record-basis}.
Under Metropolis Davies dynamics, secular frequency grouping converts data
errors and clock flips into an autonomous Markovian syndrome-recording
process from which the error history is decoded with entanglement fidelity
$F_e>0.99$ and coherent information $I_c>0.8$ up to time $T_n=\Omega(\log n)$,
while Theorem~\ref{thm:universal} supplies the matching $O(\log n)$ upper
bound.
Conversely, because both CKG generators depend continuously on the
Hamiltonian even across level crossings, the same finite couplings lie inside
the product-state separable ball of Appendix~\ref{app:ckg-eb} after a
system-size-independent time $t_0(b,J)$.

\subsection{Dynamics and coding conventions}\label{subsec:e-conventions}

Use cyclic shift $X$, $Z|l\rangle=e^{2\pi i l/q}|l\rangle$, and Weyls
$W=X^aZ^b$, $0\le a,b<q$, with $\mathrm{Tr}\,W^\dagger W'=q\delta_{WW'}$.
Put $\sum^\circ=q^{-2}\sum_{i,W}$, $U=W_i^\dagger$,
$U_\nu=\sum_{E-E'=\nu}\Pi_E U\Pi_{E'}$ for energy projections of $H$, and
$\mathcal{D}_V(r)=VrV^\dagger-\{V^\dagger V,r\}/2$.
Unit-rate Metropolis Davies uses
\[
 \mathcal{L}_*=\sum^\circ\sum_\nu e^{-(\beta\nu)_+}\mathcal{D}_{U_\nu},
 \qquad x_+=\max(x,0).
\]
Keep the energy grouping at $\beta=0$. For Gaussian or Metropolis CKG take,
respectively, $g(u)=e^{-(u+1)^2/2}$ or $e^{-(u+1/2)_+}$, and
\[
\begin{aligned}
 V_u&=\sqrt{g(u)}(2\pi)^{-1/4}\sum_\nu e^{-(u-\beta\nu)^2/4}U_\nu,\\
 M&=\sum^\circ\int V_u^\dagger V_u\,du,\qquad
 B=\tfrac{i}{2}\tanh(\beta\,\mathrm{ad}_H/4)M,\\
 \mathcal{L}_*&=\sum^\circ\int\mathcal{D}_{V_u}\,du-i[B,\cdot].
\end{aligned}
\]
Here $\mathrm{ad}_H A=[H,A]$. Completing squares gives the coefficient of
two frequencies $x=\beta\nu$, $y=\beta\nu'$ in the gain,
$e^{-(x-y)^2/8}f((x+y)/2)$, with standard normal distribution function $N$
and
\[
 f_G(x)=e^{-(x+1)^2/4}/\sqrt{2},\qquad
 f_M(x)=N(-1/2-x)+e^{-x}N(x-1/2).
\]
Put $c=f(0)>0$. In the KMS product
$\langle A,C\rangle_\sigma=\mathrm{Tr}\sqrt{\sigma}A^\dagger\sqrt{\sigma}C$,
moving the square roots across frequency factors and pairing adjoints gives
gain symmetry by $f(-x)=e^x f(x)$. For the remaining Heisenberg terms
$KA+AK^\dagger$, $K=iB-M/2$ satisfies
$\sqrt{\sigma}K=K^\dagger\sqrt{\sigma}$ entrywise. This proves symmetry and
stationarity. Davies uses equal frequencies and energy-diagonal loss.

Put $\Phi_t=e^{t\mathcal{L}_*}$ and $P_t=\Phi_t^*=e^{t\mathcal{L}}$, fixing
$R$. The complete modified logarithmic Sobolev inequality (CMLSI) is
\[
 \mathcal{I}(r)=-\left.\frac{d^+}{dt}D(\Phi_t r\|m)\right|_{0}
 \ge\kappa D(r\|m),
 \quad\Longleftrightarrow\quad D(\Phi_t r\|m)\le e^{-\kappa t}D(r\|m)
 \quad (t\ge 0).
\]
Use the right derivative also at singular inputs, allowing infinite
production. Integrate first at faithful inputs, then approximate by
$(1-\epsilon)r+\epsilon m$. Omitting $q^{-2}$ multiplies production by $q^2$
and divides times by $q^2$.

A passive code uses channels $\mathcal{E},\mathcal{D}$ only at encoding and
readout, without bypass. With $\Omega_d=d^{-1/2}\sum_a|aa\rangle$ and
$\Psi_d=|\Omega_d\rangle\langle\Omega_d|$, put
$J(\Phi)=(\Phi\otimes\mathrm{id})\Psi_{d_{\mathrm{in}}}$ and
$F_e=\mathrm{Tr}\,\Psi_d J(\mathcal{D}\Phi_t\mathcal{E})$ for logical
dimension $d$. Lifetime is the supremum of times attaining a threshold with
time-dependent choice of code. Write $Q,Q_2,P$ for quantum, two-way
classically assisted quantum, and private capacities per use. PPT and EB
mean respectively positive partial transpose and separability of the Choi
state across output and reference.

In Sections~\ref{subsec:e-blocks}--\ref{subsec:e-recovery} we prove
Theorem~\ref{thm:storage}: for each $J>0$, $0\le b<\infty$, and all
sufficiently large $n$, we construct connected noncommuting qubit
Hamiltonians on the square lattice of strength at most $J$, body size at
most six, and fixed range accommodating the roots and wiring such that for
all $0\le\beta\le b$ simultaneously, Metropolis Davies achieves one-qubit
$F_e>0.99$ and $Q>0.8$ qubits per use at a common time $T_n=\Omega(\log n)$
(hence $Q_2>0$, the channel is NPT, neither EB nor antidegradable, and the
high-fidelity lifetime is $\Theta(\log n)$), while both CKG channels are EB
from a time depending only on $b,J$, giving $Q=Q_2=P=0$ and $F_e\le 1/2$
for qubit codes by Appendix~\ref{app:nonresonant}.

\subsection{Logical blocks and a local choice of basis}\label{subsec:e-blocks}

Use the four commuting five-qubit stabilizers
$XZZXI$, $IXZZX$, $XIXZZ$, $ZXIXZ$. Their joint sign projections $P_s$ are
indexed by four bits (minus means one, first bit most significant). The
syndrome changes for $X_i,Z_i,Y_i$ are respectively
\[
 (1,8,12,6,3),\quad (10,5,2,9,4),\quad (11,13,14,15,7).
\]
All nonzero masks occur once, so each change identifies a unique error and
the blocks have equal dimension two. For computational clock strings $c'$
construct
\[
 H=\sum_{s,c'}P_s\otimes |c'\rangle\langle c'|\otimes H_{s,c'}
\]
with simple disjoint auxiliary spectra, hence rank-two blocks $P_a$.
For block-diagonal input the gain from $a$ to $a'$ for a Pauli $U$ is
\begin{equation}\label{eq:e-block-gain}
 \tfrac{1}{4}e^{-(\beta(E_{a'}-E_a))_+}
 P_{a'}UP_a r_a P_aU^\dagger P_{a'}.
\end{equation}
Each frequency pairs sources and targets one-to-one on its domain.
Each restriction is a scalar times a physical Pauli or logical identity,
hence source losses are scalar. This gives classical paths with unitary
logical transport even with references and repeated gaps.

Assign each record $j$ a syndrome $s_j$ and a two-terminal series--parallel
graph with distinct clock bits for all switches. Let $A_j(c')$ denote
terminal connectivity. For each finite instance we make the energy
projections converge to products of syndrome, clock, auxiliary string $z$,
and record sign $f_j=\pm 1$ projections, with record bases
\begin{equation}\label{eq:e-record-basis}
 B_j=X\ \text{if }s=s_j\text{ and }A_j(c')\text{ fails},\qquad
 B_j=Z\ \text{otherwise}.
\end{equation}

Indeed choose $0<J_0\le J$ with $6bJ_0\le 2\cdot 10^{-6}e^{-2}$.
Use one auxiliary chain for each syndrome $u$, with root field
$g_u(I-P_u)X_{\mathrm{root}}$ and a neighbor $v_j$ of each associated
record. Each graph has a permanent transverse field only at its source and
a terminal $w_j$ beside the record. Take
\[
 K=\sum_v h_v Z_v+\sum_{e=vw}g_e b_e X_v X_w+\sum_r g_r b_r X_r.
\]
Edge factors are one or clock projections, and root factors are the switches
just specified. Choose $h_v\in[J_0/8,J_0/4]$ with distinct signed sums.
Keep all other terms together below $J_0/2$ in summed norm and initially
take the perturbation smaller than one quarter of the minimum difference of
signed sums. Within each fixed $s,c'$ the auxiliary eigenvectors continue
analytically from the strings $z$.

Without an active field in its component, parity $\prod Z_v$ forces
$\langle X_v\rangle=0$. Otherwise retain a simple path from an active root.
At zero last-edge coupling the derivative in that coupling is
$z_v\langle X_{\mathrm{prev}}\rangle/h_v$ for $Z_v$-sign $z_v$. Only the
flipped last spin contributes, with denominator $2z_v h_v$. Starting with
root derivative $z_r/h_r$ gives a nonzero mixed derivative. Avoiding finitely
many analytic zero sets ensures all such expectations are nonzero
simultaneously arbitrarily near zero coupling.

Choose nonzero real $\xi_j$ avoiding the finitely many cancellations in
$D_j=X_{v_j}+\xi_j X_{w_j}$. Then $\mu_j=\langle D_j\rangle$ vanishes
precisely in the $X$ case of~\eqref{eq:e-record-basis}, independently of $z$.
Add $D_\delta=\delta V+\delta^{3/2}\sum_j b_j X_j$ on the records and their
neighbors, where $V=\sum_j a_j Z_j D_j$, $\delta>0$, and $a_j,b_j>0$ are
generic, so $H_\delta=K+D_\delta$ on the fixed $(s,c')$ block (where $K$ is
the unperturbed auxiliary block Hamiltonian). Fix an auxiliary eigenvalue
$E_z$ of gap $g_0>0$, let $P$ be the orthogonal projection onto its
$E_z$-record subspace and $Q=I-P$, and take $\|D_\delta\|<g_0/4$. For any
eigenvalue $\lambda$ of $H_\delta$ in the $E_z$-cluster, Weyl's perturbation
bound gives $|\lambda-E_z|\le\|D_\delta\|<g_0/4$, hence
$\operatorname{dist}(\lambda,\operatorname{spec}(QH_\delta Q|_{\operatorname{ran}Q}))\ge g_0-|\lambda-E_z|-\|D_\delta\|>g_0/2$.
Because only $V$ couples $P$ and $Q$, the $\lambda$-dependent Schur
complement on $\operatorname{ran}P$ equals
\[
\begin{aligned}
 &E_z I+\sum_j(\delta a_j\mu_j Z_j+\delta^{3/2}b_j X_j)+R(\lambda),\\
 &R(\lambda)=-\delta^2 PVQ[Q(H_\delta-\lambda I)Q]^{-1}QVP,\qquad
 \|R(\lambda)\|\le 2\delta^2\|V\|^2/g_0,
\end{aligned}
\]
where the inverse is taken on $\operatorname{ran}Q$ and has norm at most
$2/g_0$. The displayed independent spins contribute
$\pm\delta\sqrt{a_j^2\mu_j^2+\delta b_j^2}$, with sign
$f_j\operatorname{sgn}(a_j\mu_j)$ for $\mu_j\ne 0$ and $f_j$ otherwise.
Distinct sign sums separate first at order $\delta$ on the nonzero group,
then at order $\delta^{3/2}$ on the remaining group. Along the off-block
homotopy $\alpha\in[0,1]$ turning on the off-block coupling continuously,
the perturbation is a convex combination of $D_\delta$ and its
block-diagonal compression $PD_\delta P+QD_\delta Q$, hence still has norm
at most $\|D_\delta\|<g_0/4$; thus the inverse bound $2/g_0$, the remainder
bound $2\delta^2\|V\|^2/g_0$, and the eigenvector leakage bound
$2\delta\|V\|/g_0$ hold uniformly along the homotopy, leaving one eigenvalue
in each disjoint error interval. The eigenvector error within the cluster
then tends to zero by dividing the remainder by the minimum separation.

Finally arbitrarily small $\sum_s e_s P_s+\sum_l d_l Z_{c'_l}$ separate the
spectra for different $s,c'$ by avoiding finitely many affine hyperplanes.
Let the auxiliary couplings tend to zero, choosing $\delta$ and offsets
successively smaller for each fixed instance. This proves
\eqref{eq:e-record-basis}, with limiting energies $\sum_v h_v z_v$.

\subsection{Recording the syndrome history}\label{subsec:e-recording}

Use time units of four, so $T_n=4T$, $T\ge 1$.
In the limit of~\eqref{eq:e-block-gain}, each data Pauli rings at rate one
and each clock flips at rate two, independently. These jumps preserve $z$ at
vanishing energy cost. Squared overlaps factor by~\eqref{eq:e-record-basis},
preserving labels in unchanged bases and resampling fair signs on switches.
Auxiliary jumps affect only $z$. Records also flip at rate two.

Start in $P_0$ with any input, fixed $z$, and independent diagonal clocks.
Given their starts prepare $Z$ records at $+1$ and $X$ records maximally
mixed, then discard the preparation information. Conditional on data and
clock paths, averaging record flips and resampling, final $Z$ readings are
independent signs of means
\begin{equation}\label{eq:e-record-mean}
 e^{-4T}\mathbf{1}\{B_j\text{ never equals }X\text{ on }[0,T]\}.
\end{equation}
Conditional on data alone independence persists by disjoint clocks.

Fix $0<w\le 1/4$, $[\tau-w,\tau+w]\subseteq[0,T]$, and $0<\eta<1$.
We need graphs satisfying
\begin{equation}\label{eq:e-graph-req}
 \Pr(A_j(c'(\tau)))\le\eta,\qquad
 \Pr(\exists t\in[0,T],\ |t-\tau|\ge w,\ A_j(c'(t))^c)\le\eta.
\end{equation}
Starts $3/4,1/4,1/2$ give opening probabilities
$p_\pm(t)=1/2\pm e^{-4t}/4$ and $1/2$. Build early and late branches with
$p_+,p_-$ and crossings $t_0=\tau\mp w/2$ respectively. For reliability
$x=b_0+(1-b_0)p_\pm/2$, place a fair edge in series with the clock edge and
a dyadic network of reliability $b_0$ in parallel. Series or parallel with
fair edges implements $x/2,(1+x)/2$, building any positive dyadic from one.

For $r=(\sqrt{5}-1)/2$ approximate $(r-p_\pm(t_0)/2)/(1-p_\pm(t_0)/2)$
within $we^{-4T}/100$ by $b_0$. Since $(1-b_0)/2>0.18$ and
$|p_\pm'|\ge e^{-4T}$, both branches at the center have $x\le r-\Delta$,
$\Delta=we^{-4T}/20$. At each outside time the appropriate branch has
$x\ge r+\Delta$.

Two parallel pairs of independent series copies iterate $f(x)=2x^2-x^4$.
Since $f(x)-x=x(1-x)(x^2+x-1)$ and $f'(r)>1$, expansion near $r$ and strict
drift on the two remaining compact intervals take $O(1+\log(1/\Delta))$
levels to reach $[0,1/8]$ or $[7/8,1]$. Thereafter the error updates by at
most $u\mapsto 4u^2$. After $l$ further levels its bound is $v=2^{-2^l}/4$.
Join the two branches in parallel. The center error is at most $2v$. For
$m_c$ clock bits the probability of ever failing outside is at most
$(2+6m_c T)v$. Check both left endpoints, then count entries at flips by
integrating the rate two against the pre-flip distribution with that bit
toggled. The density ratio is at most three at deterministic times. No bound
in the transition region is needed. Choose the first $l\ge 0$ for which both
bounds are at most $\eta$. Since $m_c$ grows by $4^l$ and the initial dyadic
depth is $O(1+T+\log(1/w))$, the total depth is $O(T)$ for fixed $\eta$ and
polynomial $1/w$ in $T$.

Use rectangles with opposite ports, placing series children side by side and
parallel children vertically. Subdivide with active edges, split junctions
by fixed trees, and refine the grid to house switches. Each level multiplies
side lengths by at most a constant. Give each chain a strip with successive
graph rectangles and adjacent $v_j,j,w_j$. From a fixed row beside the data,
fan out the sixteen roots in order by disjoint paths within quadratic area
in the combined width. Root terms use at most six sites, switches three,
offsets five. Opening all edges connects the static hypergraph via the two
record couplings. Fields and incident transverse terms do not commute.

\subsection{Recovery and lifetime}\label{subsec:e-recovery}

Use $m_t=\lceil 10^6 T^2\rceil$ intervals of length $h=T/m_t$,
$w=10^{-6}/m_t$, and $\eta=0.01$. The probability of two or more data errors
in some interval or any data error within $w$ of an internal sample time is
at most
\[
 m_t(15h)^2/2+30m_t w\le 0.0001425.
\]
At every internal time give each syndrome
$N_t=\lceil 20e^{8T}\log(10^6 m_t)\rceil$ independent records. Conditional
on a good data path, \eqref{eq:e-record-mean}--\eqref{eq:e-graph-req} give
mean at most $\eta e^{-4T}$ for the correct group and at least
$(1-\eta)e^{-4T}$ for every other group. Choose the smallest empirical mean,
breaking ties by index. Hoeffding's inequality at $e^{-4T}/2$ bounds the
conditional probability of any error by
$16m_t\exp[-N_t(1/2-\eta)^2 e^{-8T}/2]<10^{-5}$. Append the known initial
and directly measured final syndromes. Successive differences specify the
Pauli product (zero means identity). Its inverse followed by decoding $P_0$
is trace preserving on the measured block for every record because the masks
telescope. On success this restores the joint state with any reference. Thus
limiting $F_e>0.999$.

Prepare the corresponding mixture of exact blocks. At fixed $n,T$, overlaps,
rates in~\eqref{eq:e-block-gain}, the matrix exponential, and readout
converge uniformly on $[0,b]$. Thus $F_e>0.99$ for finite nonzero
parameters, resolving frequencies before taking limits. The layout and depth
bounds give at most $e^{C_0 T}$ sites for a constant $C_0>0$. For large $n$
take $T=(\log n)/(2C_0)$ and extend one chain to fill the remaining sites
before choosing couplings.

Pinching the recovered Choi state at the Bell projection bounds its entropy
in bits by $s=h_2(0.01)+0.01\log_2 3<0.097$, where
$h_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. Araki--Lieb gives output entropy at
least $1-s$, hence coherent information at least $1-2s>0.8$. By data
processing and the Lloyd--Shor--Devetak direct quantum coding
theorem~\cite{Devetak2005} for finite-dimensional memoryless channels,
$Q(\Phi_{T_n})\ge Q(\mathcal{D}\Phi_{T_n}\mathcal{E})\ge I_c(I_2/2,\mathcal{D}\Phi_{T_n}\mathcal{E})>0.8$
qubits per block use (absorbing the fixed maps $\mathcal{E},\mathcal{D}$
into the physical coding protocol). Antidegradability would force zero
quantum capacity by no-cloning.

By choice of $J_0$, Theorem~\ref{thm:universal} gives $\kappa\ge 0.46702$.
For a half Bell pair $D(r\|m)\le 2n(\log 2+\beta J_0)$ by conditional
entropy and $\|H\|\le nJ_0$. The decoded comparison state has Bell overlap
$1/4$. Thus Pinsker gives the matching lifetime bound
\[
 F_e\le 1/4+\sqrt{n(\log 2+bJ_0)}\,e^{-0.46702t/2}.
\]

For either CKG consider the limiting field Hamiltonian $\sum_v h_v Z_v$ with
zero fields elsewhere. The channel factors. On one site $X,Y$ cancel the
opposite-transition cross terms, $B=0$, the two flip rates are
$f(\pm 2\beta h_v)/2$, and dephasing contributes $c\mathcal{D}_Z/4$. Put
\[
 r_*=\tfrac{1}{2}\min_{G,M,\ |x|\le 2bJ} f(x)>0,\qquad
 u=(1+e^{2bJ})^{-1},\qquad t_0=r_*^{-1}\log(16/u).
\]
Population deviations decay at the sum of the rates and coherences at half
that sum plus $c/2$. Applying this to the four matrix units gives
$\|J_i(t_0)-\sigma_i\otimes I/2\|_2\le 2e^{-r_* t_0}=u/8$. Since
$\sigma_i\ge uI$, the separable ball proved in Appendix~\ref{app:ckg-eb}
(Section~\ref{subsec:g-eb}) gives $J_i(t_0)=(u/4)I+S_i$ with $S_i$
separable. Expanding the product leaves a separable ball of radius $(u/4)^n$
about the full Choi state. At fixed $n$, uniform polynomial approximation of
the frequency kernel and hyperbolic tangent on compact intervals gives
continuity even at crossings. By compactness of $[0,b]$ the same finite
couplings meet both EB tests and the Davies bound. Postprocessing preserves
EB. Tolerances and splittings depend on $n$. Arbitrarily small perturbations
lifting logical doublets can change frequency grouping discontinuously.

\section{Complete Proof of Theorem~\ref{thm:nonresonant} and Strict PPT-Entangled Multiplicity-Four Counterexample}\label{app:nonresonant}

\paragraph{Proof strategy.}
For simple nonresonant spectra ($M=1$), nonzero-frequency Davies jumps have
rank at most one, reducing the Choi state to a population matrix plus
independently decaying off-diagonal coherences; an explicit Gaussian-phase
integral shows that the PPT condition directly produces a separable
decomposition, while no-jump and total-intensity bounds fix the fidelity
lifetime at $\Theta(1/n)$.
To prove $t_{\mathrm{PPT}}=t_{\mathrm{EB}}=\Theta(1)$ and extend to bounded
gap multiplicity $M$, we establish a uniform population lower
bound~\eqref{eq:f-pop-lower} via hypercontractivity and a secular
logarithmic Sobolev inequality~\eqref{eq:f-lsi}, followed by exponential
path-tilting from $\beta=0$ to $\beta>0$.
Finally, we construct a nine-level limit at multiplicity $M=4$ and realize
it perturbatively in a 13-qubit cycle-graph basis to obtain a finite-range
Hamiltonian whose Davies channel is strictly PPT yet not entanglement
breaking.

\subsection{Nonresonant PPT--EB equivalence and fidelity lifetime}\label{subsec:f-ppt-eb}

For PPT channels either composition with transpose is completely positive by
the Choi test and full transposition. Hence any number of transmissions with
two-way local operations and classical communication preserves PPT from a
PPT start. Transpose conjugates local Kraus matrices on the transposed side.
For decoded $\omega$, partial transpose gives the Horodecki--Rains bound
\[
 F_e=\mathrm{Tr}(\mathrm{SWAP}\,\omega^\Gamma)/d\le 1/d,
\]
so $Q_2=Q=0$. A separable Choi decomposition $\sum p_l a_l\otimes b_l$ gives
effects $d_{\mathrm{in}}p_l b_l^{\mathsf{T}}$ and preparations $a_l$.
Refining to rank-one Kraus operators lets the environment measure the label
and reproduce the receiver, proving $P=0$ for EB.

We now prove Theorem~\ref{thm:nonresonant}: assuming simple levels (with
energies $\varepsilon_a$), $D=q^n$, and
$M=\max_{\nu\ne 0}\#\{(a,b):\varepsilon_a-\varepsilon_b=\nu\}$, for $M=1$,
fixed $q,k,J>0$ as above, and any fixed finite $\beta\ge 0$, Metropolis
Davies is PPT exactly when EB at every $t>0$, with
$t_{\mathrm{PPT}}=t_{\mathrm{EB}}=\Theta(1)$, and for fixed $2\le d\le D$
and $1/d<f<1$ the lifetime at fidelity $f$ is $\Theta(1/n)$.

Write $P_{ij}(t)$ for the population transition from $j$ to $i$,
$\pi_i\propto e^{-\beta\varepsilon_i}$, and
\[
 w_{ij}=e^{-(\beta(\varepsilon_i-\varepsilon_j))_+}\sum^\circ |U_{ij}|^2
 \ (i\ne j),\qquad r_j=\sum_{i\ne j}w_{ij}.
\]
Balance gives $P_{ij}\pi_j=P_{ji}\pi_i$. Collect real and imaginary parts of
all $U_{ii}/q$ in $v_i$. For $M=1$ nonzero-frequency jumps have rank at most
one, zero-frequency jumps are diagonal, and adjoint pairing cancels phases.
Off-diagonal units thus acquire factors
\[
 c_{ij}=\exp[-t(r_i+r_j+\|v_i-v_j\|^2)/2].
\]
Set $c_{ii}=e^{-tr_i}\le P_{ii}$. The two-dimensional blocks of
$D J(\Phi_t)^\Gamma$ have diagonals $P_{ij},P_{ji}$ and off-diagonal
$c_{ij}$, so PPT means $c_{ij}\le\sqrt{P_{ij}P_{ji}}$.
For Gaussian densities $p_i$ of mean $2\sqrt{t}\,v_i$ and covariance $I$,
$b_i=e^{-tr_i/2}\sqrt{p_i}$ satisfy $\int b_i b_j=c_{ij}$.
Average outer products of $x\otimes y$ with
$x_i=\sqrt{b_i}\pi_i^{1/4}e^{i\theta_i}$,
$y_i=\sqrt{b_i}\pi_i^{-1/4}e^{-i\theta_i}$ over independent uniform phases
and integrate in Lebesgue measure. Only $c_{ij}|ii\rangle\langle jj|$ and
$c_{ij}\sqrt{\pi_i/\pi_j}|ij\rangle\langle ij|$ survive, counting
coincidences once. PPT and balance leave a nonnegative diagonal remainder.

Weyl orthogonality including identity gives per site
$\sum_W |U_{jj}|^2=q\mathrm{Tr}\,\rho_{j,\mathrm{site}}^2\le q$ for
eigenstate marginal $\rho_{j,\mathrm{site}}$. Also
$\sum_i(\varepsilon_i-\varepsilon_j)^2|U_{ij}|^2\le\|[H,U]\|^2\le 4J^2$.
Discarding $|\varepsilon_i-\varepsilon_j|>4J$ leaves
$r_j\ge nr_0$, $r_0=(3/4-1/q)e^{-4\beta J}>0$.
Paths with a nonzero-frequency jump give separable outputs. The remaining
completely positive evolution retains all losses, so its trace $p$ satisfies
$p'\le -nr_0 p$. Thus
\[
 F_e\le d^{-1}+(1-d^{-1})e^{-nr_0 t}.
\]
Conversely total jump intensity is at most $nI$ since
$\sum_\nu U_\nu^\dagger U_\nu=I$. The no-jump operator is positive and at
least $e^{-nt/2}I$. Any isometric code with inverse on its range therefore
achieves $F_e\ge e^{-nt}$ from this branch alone. Taking $d=D$ also gives
$t_{\mathrm{PPT}}\ge\log q$.

\subsection{Population lower bound}\label{subsec:f-pop}

For all simple spectra put $s=\log(4q)$, $t_1=s\log 4$, and $a=1/(2kJ)$. Then
\begin{equation}\label{eq:f-pop-lower}
 P_{ij}(t)\ge e^{-Cn}\quad (t\ge t_1),\qquad
 C=3\log q+\log 2+(\beta/a)(8t_1+3\log q+\log 2).
\end{equation}
With normalized trace $\tau=\mathrm{Tr}/D$ and
$\operatorname{Ent}(Y)=\tau(Y\log Y)-\tau(Y)\log\tau(Y)$, the rate-one
secular generator $L$ (all frequency weights one) satisfies
\begin{equation}\label{eq:f-lsi}
 \operatorname{Ent}(|X|^2)\le 4s\,\tau(X^\dagger(-L)X).
\end{equation}
First use $L_0=\sum_i(E_i-\mathrm{id})$. On $q^2$ uniform letters,
$\mathbb{E}b=0$, $B=\|b\|_2$, $\eta=1/(4q)$, expansion gives
\[
 \mathbb{E}|a'+\eta b|^4\le |a'|^4+6\eta^2|a'|^2B^2+
 4q\eta^3|a'|B^3+q^2\eta^4B^4\le(|a'|^2+B^2)^2
\]
since $\|b\|_\infty\le qB$. This contraction tensorizes by Minkowski's
mixed-norm inequality. Use the absolute Weyl word coefficients of $X$ as
classical Fourier coefficients on $(\mathbb{Z}_q^2)^n$. The normalized second
moments coincide, and the quantum fourth moment is bounded by the classical
one since the alternating index sum must vanish and phases have modulus one.
Both noises multiply by $\eta$ per nonidentity letter. Thus $e^{sL_0}$
contracts normalized Schatten $2$ to $4$. Three-lines interpolation of
$e^{zsL_0}$ uses unitarity on the imaginary axis in $L^2$, giving
$1/p=1/2-\Re z/4$. Differentiation at zero with $\tau(|X|^2)=1$ gives
\eqref{eq:f-lsi} for $L_0$ since $p'(0)=1$. Average its unitary conjugates
by $e^{iuH}$ over long times. Unequal frequencies cancel and entropy is
invariant, proving~\eqref{eq:f-lsi}.

Restrict to populations at zero bias with backward generator $Q^0$, uniform
expectation, and Dirichlet form $\mathcal{A}(f,g)=-\mathbb{E}fQ^0g$.
For $g=e^{vQ^0}f>0$ and $p=1-e^{v/s}/2$,
\[
 \partial_v\log\|g\|_p=
 \frac{p'\operatorname{Ent}(g^p)/p^2-\mathcal{A}(g^{p-1},g)}{\mathbb{E}g^p}\ge 0.
\]
Indeed Cauchy--Schwarz applied to the integral of $x^{p/2-1}$ gives
$-(x^{p-1}-y^{p-1})(x-y)\ge 4(1-p)(x^{p/2}-y^{p/2})^2/p^2$ for positive
$x,y$, $p<1$, $p\ne 0$. Apply~\eqref{eq:f-lsi} to $g^{p/2}$ and pass through
zero by the geometric mean. Taking a point indicator plus
$\epsilon\downarrow 0$, the exponent runs from $1/2$ to $-1$ by $t_1$. The
harmonic mean is at least $D^{-2}$, hence each entry at least $D^{-3}$.

The $l$-fold commutator of $H$ with $U$ has norm at most $(2kJ)^l l!$ by
counting touched sites. Thus $\|e^{\pm aH/2}Ue^{\mp aH/2}\|\le 2$, giving
$\sum_i e^{a|\varepsilon_i-\varepsilon_j|}|U_{ij}|^2\le 8$. Under zero bias,
$Y=a\sum_{\mathrm{jumps}}|\Delta\varepsilon|$ up to $t_1$ satisfies
$\mathbb{E}e^Y\le e^{8nt_1}$ by the maximum row sum of the exponentially
weighted backward generator. Cutting at $Y=n(8t_1+3\log q+\log 2)$ loses at
most $D^{-3}/2$. Metropolis path densities are at least $e^{-\beta Y/a}$
times the original ones because exit rates decrease. This
proves~\eqref{eq:f-pop-lower}, extended by right multiplication by a column
stochastic matrix. For $M=1$ the PPT test now holds by
$\max(t_1,C/r_0)$, completing the proof of Theorem~\ref{thm:nonresonant}.

\subsection{Repeated gaps}\label{subsec:f-repeated}

For simple levels and $\delta=\log(D/M)/(4ns)-4\beta J>0$,
$t_{\mathrm{EB}}\le\max(t_1,(C+4\log q)/\delta)$. In particular
$M\le D^{1-\xi}$, $0<\xi\le 1$, suffices with a fixed positive margin below
$\beta J=\xi\log q/(16\log(4q))$.
A matrix $X$ in a nonzero gap sector has rank at most $M$. Entropy of
normalized squared singular values bounds the left of~\eqref{eq:f-lsi} below
by $\log(D/M)\tau(|X|^2)$. For each Weyl both sums of $U_\nu^\dagger U_\nu$
and $U_\nu U_\nu^\dagger$ weighted by $1-e^{-(\beta\nu)_+}\le\beta|\nu|$
have norm at most $2\beta J$ by Cauchy--Schwarz and energy pinching of the
commutator square. Interpolating trace and operator norms bounds the gain
difference in Hilbert--Schmidt norm by $2\beta J$, and loss costs the same.
Sector invariance and differentiation give contraction $e^{-n\delta t}$.
Each off-diagonal entry $z|ac\rangle\langle bd|$ of $DJ$ has
$a\ne b$, $c\ne d$, and $|z|\le e^{-n\delta t}$. Together with its conjugate
it becomes separable by spending $|z|$ at each rectangle corner. Average
outer products over fourth roots $e^{i\theta}$ and multiply by $|z|$, using
vectors
\[
 (|a\rangle+e^{i\theta}|b\rangle)\otimes
 (|c\rangle+e^{-i\theta-i\arg z}|d\rangle).
\]
At most $D^4$ pairs fit the diagonal bound~\eqref{eq:f-pop-lower} at the
stated time.

\subsection{Strict PPT-entangled multiplicity-four counterexample}\label{subsec:f-counterexample}

At $\beta=1$ consider a nine-level limit at time one. For $T=10^8$,
$L=10\log T$, $w=e^{-L}$, $R=T/4$, $u_i=2^i/T^2$, $0\le i<4$, assign
$S,A_i,B_i$ energies $0$, $T+L+u_i$, $T+u_i$. Let $C$ be the Gram matrix of
planar unit vectors at angles $i\pi/4$. Give $A_i\to B_j$ rate $R|C_{ij}|$
with Gram matrix $RC$ for the four $A_i\to B_i$ amplitudes. Complete exit
rates to $a=T+L+6$, $b=T+6$ by jumps to $S$. Reverse by balance. Use zero
diagonal amplitudes. Only coherences $A_iA_j,B_iB_j$, $i\ne j$, couple, with
generator $\left(\begin{smallmatrix}-a&wRC_{ij}\\RC_{ij}&-b\end{smallmatrix}\right)$.

Scale rows and columns of $DJ^\Gamma$ by $e^{d_x/2}$ for output $x$, with
$d_S=0$, $d_A=T+L$, $d_B=T$. Each diagonal receives at least $1/8$ through
$S$ at half time by balance,
$e^{d_x-\varepsilon_x}P_{Sx}(1/2)P_{Sy}(1/2)\ge 1/8$, since rates to $S$
exceed $T/3$ and its exit rate is below $10Te^{-T}$. Each row has at most
one direct coherence of scaled modulus $\le e^{-3}$. For $m\ge 1$
alternating jumps only cycle neighbors contribute, with factor $r^m$,
$r=1/\sqrt{2}$ after removing waiting factors, $R^m$, and $w$ per reverse
jump. In row $|X_i,Y_j\rangle$ the diagonal path $Y_j\to X_i$ at identical
times changing index only on the last jump supplies at least $re^{-8/T^2}$
in the same units. Only a single reverse jump can leave a deficit, at most
$8R/T^2$ since its scaled integral uses $h=Re^{-6}(1-w)/L\le R$. Thus strict
diagonal dominance gives PPT.

Project instead the original matrix onto output $B$, reference $A$, and
scale by $e^T$, obtaining $Z$. Separability requires, for ordered cycle
neighbors and opposites,
\[
 \sum_{i\sim j}|Z_{ii,jj}|\le\sum_i Z_{ii,ii}+
 \sum_{i\ \mathrm{opposite}\ j}Z_{ij,ij}.
\]
For products use $2(v_0+v_2)(v_1+v_3)\le(v_0+v_2)^2+(v_1+v_3)^2$ with
$v_i=|x_i y_i|$ and bound opposite cross terms by arithmetic means.
Convexity finishes. One jump gives $8rh$ on the left (higher odd terms
reinforce it) and $4h$ on the right. Paths hitting $S$ cost at most one per
entry by balance after first hitting. Three or more layer jumps cost at most
$3Rz/(1-z)$, $z=12R^2 w$, by successive rate sums $3R,4Rw$. Since $h>300$
and $3Rz/(1-z)<0.001$, separability fails.

To realize this limit use the 13-qubit cycle graph basis
$Z^v\prod_{ij\ \mathrm{edge}}\mathrm{CZ}_{ij}|+\rangle^{\otimes 13}$.
The identity and 39 Hermitian single Paulis have distinct masks
$0,e_i,e_{i-1}+e_{i+1},e_{i-1}+e_i+e_{i+1}$ modulo two.
Choose nine labels with disjoint mask translates, possible since
$8(1+\binom{40}{2})<8192$. For each unordered pair prescribe real amplitudes
$v_{ij}\in\mathbb{R}^{39}$ with the indicated squared norms and Gram matrix.
Rotate the basis by $e^{\epsilon K}$, where $K$ sums
$\sum_W(v_{ij})_W W|i\rangle\langle j|$ minus its adjoint once per pair.
Orthogonality gives amplitudes $\epsilon v_{ij}+O(\epsilon^2)$ and diagonal
terms $O(\epsilon^2)$. Before rotation apply a Fourier matrix to a
complementary basis containing a Pauli image of $S$, ensuring positive rates
to $S$. Choose complementary energies generically in
$[5\log(1/\epsilon),5\log(1/\epsilon)+1]$ without new gap collisions.
Distinct nonzero $u_i-u_j$ give maximal multiplicity four at $L$.
At unit-rate time $4/\epsilon^2$ escape from the nine levels is
$O_T(\epsilon^3)$, so the indicated blocks converge. Rows involving the
complement have diagonal mass at least $c_T\epsilon^5$ for some $c_T>0$ by
the same midpoint formula (positive chance to reach and stay at $S$), and
only direct coherences exponentially small in $1/\epsilon^2$. They decouple
after partial transpose. Hence for sufficiently small $\epsilon>0$ a finite
13-body Hamiltonian gives strict PPT without EB.

\section{Exact CKG Entanglement Breaking, Uniform Classical Storage, and Local Decoupling}\label{app:ckg-eb}

\paragraph{Proof strategy.}
For exact CKG dynamics we expand the Choi state around the zero-field
depolarizing evolution $\mathcal{L}_0=c\sum_i(E_i-\mathrm{id})$ into
connected Dyson clusters; whenever the perturbation $\mathcal{L}_*-\mathcal{L}_0$
decomposes into locally weighted diamond-norm terms $K_S$ satisfying
$h\le 1/2$, a bipartite separable-ball lemma and cluster-expansion weights
$Z(T)$ express $J(\Phi_{t_*})$ as a convex mixture of separable states
(Theorem~\ref{thm:ckg-eb}).
We verify this local decomposition for chains, bounded-width strips, and
bounded commutator-component graphs using Duhamel hull expansions and the
integral representation of the coherent term $B$.
On general hypergraphs (Theorem~\ref{thm:ckg-classical}), recursive
commutator and double-commutator estimates for the Heisenberg evolution
yield exponential decay of single-site commutators $x(P_t A)\le e^{-\lambda t}x(A)$,
proving $O(1+\log b)$ local decoupling~\eqref{eq:g-decoupling} and the
matching $\Theta(\log n)$ classical bit lifetime via an explicit majority
readout code.

\subsection{Exact CKG entanglement breaking}\label{subsec:g-eb}

\begin{theorem}\label{thm:ckg-eb}
For either exact CKG filter put $t_*=\log(4(q+1))/c$, $a=3/4$, $d_0=q^3/a$,
and $A=2ed_0$. Then $\Phi_t$ is EB for every $t\ge t_*$ if
\begin{equation}\label{eq:g-eb-threshold}
 0\le\beta< [512t_* K A^{b+1}]^{-1}
\end{equation}
in either of the following cases (infinite threshold for $K=0$):
\begin{itemize}
 \item On a line with interaction diameter at most an integer $l\ge 1$,
 take $b=2l$ and $K=4lJ(2l+1)$. With at most $w\ge 1$ sites per column
 and column span at most $l$, take $b=w(2l+1)$ and $K=4w^2lJ(2l+1)$.
 \item Join terms when their commutator is nonzero. For components $C$
 of this graph let $V_C=\bigcup_{X\in C}X$. Take $b=k$ and
 $K=2(k+1)\sup_i\sum_{C:i\in V_C}\sum_{X\in C}\|h_X\|$.
 Uniformity requires bounded $K$, allowing large components.
\end{itemize}
\end{theorem}

\begin{proof}
\textbf{Separable mixture.}
For $Y=Y^\dagger$, $\|Y\|_2\le 1$, $I+Y$ is bipartite separable. For a
block-positive witness $W$, average
$\mathrm{Tr}\,W_x^2\le(\mathrm{Tr}\,W_x)^2$,
$W_x=\langle x|W|x\rangle\ge 0$, with the Haar moment
$(I+\mathrm{SWAP})/[d(d+1)]$. Add the inequality with factors interchanged.
Partial trace squares cancel, giving $\|W\|_2\le\mathrm{Tr}\,W$, sufficient
by cone duality.
At zero field $\mathcal{L}_0=c\sum_i(E_i-\mathrm{id})$. Its one-site Choi
state $D_i$ at $t_*$ is $aI/q^2$ plus a separable term by partial transpose
of the Haar moment (identity-channel weight $1/[4(q+1)]$). Put
$D_S=\bigotimes_{i\in S}D_i$.

Suppose $\mathcal{L}_*-\mathcal{L}_0=\sum_S K_S$ with Hermiticity
preserving, trace-annihilating maps supported on nonempty $S$, and
$h=t_*\sup_i\sum_{S\ni i}A^{|S|}\|K_S\|_\diamond\le 1/2$.
Group Dyson insertions by connected components of their support intersection
graph. Interleavings fill products of time simplices since disjoint maps
commute and free evolution factors. Thus
\[
 J(\Phi_{t_*})=\sum_x\bigotimes_{S\in x}U_S\otimes D_{\Lambda\setminus V(x)}
\]
over disjoint families $x$ including the empty one, $V(x)=\bigcup x$.
Here $U_S$ sums connected nonempty words on union $S$, Hermitian and
traceless. A length $m$ word has Choi norm at most
$t_*^m\prod_j\|K_{S_j}\|_\diamond/m!$ by trace norm contraction.
Consequently $\sup_i\sum_{S\ni i}(2d_0)^{|S|}\|U_S\|\le h$. Sum over
spanning trees rooted at a term containing $i$. Starting at zero, height
bounds obey
\[
 F_{\mathrm{new}}(i)=\sum_{S\ni i}t_*(2d_0)^{|S|}\|K_S\|_\diamond
 \exp\!\Bigl(\sum_{j\in S}F(j)\Bigr)\le h
\]
whenever $F\le 1$. The exponential sums over child attachment sites and
divides by child factorials. Assigning labels to root and subtrees of sizes
$m_j$ contributes $m!/\prod m_j!$.

For $U_S\ne 0$ set $w_S=2d_0^{|S|}\|U_S\|$. Then $R_S=D_S+U_S/w_S$ is
separable since $\|U_S/w_S\|_2\le(a/q^2)^{|S|}/2$ fits the ball in the
identity term. Set
$Z(T)=\sum_{x:V(x)\subseteq T}\prod_{S\in x}(-w_S)$.
Starting with $Z(\varnothing)=1$, the ratio $Z(T)/Z(T\setminus i)$ lies in
$[1/2,1]$ by induction. Sets containing $i$ subtract at most
$\sum_{S\ni i}2^{|S|-1}w_S\le h$ by deleting the other sites one at a time.
Expanding $U_S=w_S(R_S-D_S)$ thus gives a convex mixture of the same
products with $R_S$ replacing $U_S$, weighted by
$Z(\Lambda\setminus V(x))\prod_{S\in x}w_S$. Trace fixes the sum to one.

\medskip\noindent\textbf{Local estimates.}
Expand $\tau_v(U)=e^{ivH}Ue^{-ivH}$ at root $i$ into terms $D_\ell(v)$ of
order $m$ on at most $1+bm$ sites including $i$. Order zero is $U$. Require
bounds $d_\ell|v|^m/m!$ and, for $m\ge 1$, $d_\ell|v|^{m-1}/(m-1)!$ on terms
and derivatives, with weights summing to at most $K^m$ per Weyl label for
fixed root or over all roots covering a fixed site.

On a strip expand the derivative into evolved $i[h_X,U]$. Start with the
column hull of $X$. Duhamel about evolution internal to the current interval
$I$ inserts a crossing commutator at each step, then enlarges the hull.
Indeed differentiate $\tau_{v-s}\tau_s^I(O)$ with
$H_I=\sum_{X\subseteq I}h_X$. Internal evolution is isometric. The first
cost is at most $2J$, each crossing at most $4wlJ$ by the boundary columns,
with at most $w(2ml+1)$ possible roots covering a site. Ordered integrals
give both factorials. On a line the hull size is at most $1+2ml$.

For commutator components use Taylor words weighted by $\prod 2\|h_X\|$.
The innermost occurrence of every component must touch the root since
distinct components commute as derivations. Writing $J_c=K/[2(k+1)]$, the
root sum is at most $(2J_c)^m$. Mark the innermost occurrence of a component
covering the specified site. Summing its term and root costs $2kJ_c$, hence
the total is at most $mk(2J_c)^m\le K^m$.

Put $m_0(s)=2\int_{|s|}^\infty dr/\sinh(2\pi r)$. Then
\[
 B=\tfrac{1}{2}\int m_0(s)\partial_s\tau_{\beta s}(M)\,ds,\qquad
 \int m_0(s)e^{2|s|}\,ds\le\tan(1/2)<1.
\]
Expanding the reciprocal sinh gives the transform
$8\sum_{j\ge 0}[(2\pi(2j+1))^2+x^2]^{-1}=\tanh(x/4)/x$ by the product for
cosh. Evaluate at $\pm 2i$ for the bound.
In $\tau_{\beta s}(V_u)$ each term uses the Fourier integral
\[
 \sqrt{g(u)}(2\pi)^{-1/4}\int e^{-r^2-iur}D_\ell(\beta(r+s))\,dr/\sqrt{\pi}.
\]
As a column into $L^2(du)$ its norm and derivative norm are bounded by
$2e^{|s|}d_\ell\beta^m$ by Plancherel, $g\le 1$, and
$\sqrt{2/\pi}\int e^{-2r^2+2|r|}\,dr<4$. Take $d=1$ at order zero. Each pair
of total order $p$ therefore costs at most $16d_\ell d_f\beta^p$ in diamond
norm, eight from gain and loss by column multiplication and partial trace,
eight from differentiating the product in $B$. Group conjugate pairs by
union support, giving the required maps $K_S$ after removing order zero.
Either label may cover the specified site. Thus for $z=K\beta A^b\le 1/2$,
\[
 h\le 32t_* A\sum_{p\ge 1}(p+1)z^p\le 256t_* A z.
\]
Condition~\eqref{eq:g-eb-threshold} ensures absolute convergence and
$h\le 1/2$, proving that $\Phi_{t_*}$ (and hence $\Phi_t$ for all
$t\ge t_*$ by semigroup composition) is EB.
\end{proof}

\subsection{Uniform classical storage and local decoupling}\label{subsec:g-classical}

\begin{theorem}\label{thm:ckg-classical}
For either exact CKG on arbitrary hypergraphs with fixed $k$ put
\[
 m=k\beta J,\quad
 R_0=4096k\int_{\mathbb{R}}(1+|v|)^2e^{-v^2+|v|}\,dv,\quad
 C=100R_0^2,\quad \lambda=c/2.
\]
If $m\le\min(1/256,c/(6C))$, a uniform classical bit has lifetime
$\Theta(\log n)$ at any fixed error $0<\epsilon<1/2$.
For $|S|=b\ge 1$ with $\mathrm{Tr}_S\mathcal{E}$ constant on states,
any input $\omega$, and $\mathcal{R}_y(X)=y\mathrm{Tr}\,X$,
\begin{equation}\label{eq:g-decoupling}
 \tfrac{1}{2}\|\Phi_t\mathcal{E}-\mathcal{R}_{\Phi_t\mathcal{E}(\omega)}\|_\diamond
 \le 2b e^{-\lambda t},\qquad F_e\le d^{-2}+2b e^{-\lambda t}.
\end{equation}
This gives $O(1+\log b)$ decoupling at fixed accuracy on arbitrary cold
backgrounds. For $b=0$ the encoder is constant.
\end{theorem}

\begin{proof}
\textbf{Commutator estimates.}
Put $x=x(A)=\max_j\sup_{U_j}\|[U_j,A]\|$ over single-site unitaries,
allowing any reference. For fixed probe site $j$ and root $i$, let
$a_i,d_i,b_i$ be the suprema of $\|[A,V]\|$, $\|[U_j,V]\|$, and
$\|[A,[U_j,V]]\|$ for $V=\tau_{\beta v}(U_i)$, $|v|\le z$, over both
unitaries. Replacing $U_i$ by a contraction on $S$ gives bounds
$2a_S,2d_S,2b_S+8a_Sd_S$, subscripts denoting sums. Indeed twirl over
products $V$ of evolved site unitaries on $S$. The remainder
$K=\mathbb{E}[U_j,V]V^\dagger$ satisfies $\|K\|\le d_S$ and
$\|[A,K]\|\le b_S+2a_Sd_S$ by Leibniz. Since $U_j-K$ commutes with the
evolved algebra, expansion gives the claim.

Set $w_X=\beta\|h_X\|$ and $M_{il}=\sum_{X\ni i,l}w_X$. Integrating the
evolved commutators with $i\beta h_X$ gives
\[
\begin{aligned}
 a&\le x\mathbf{1}+4\int_0^z Ma,\qquad d\le 2e_j+4\int_0^z Md,\\
 b_i&\le 2x\mathbf{1}_{i=j}+\int_0^z\Bigl[4(Mb)_i+16\sum_{X\ni i}w_X a_X d_X\Bigr].
\end{aligned}
\]
Row and column sums are at most $m$, and
$\sum_X |X|w_X a_X d_X\le km\|a\|_\infty\|d\|_1$. Hence
\begin{equation}\label{eq:g-comm-bounds}
 \|a\|_\infty\le xe^{4mz},\qquad \|d\|_1\le 2e^{4mz},\qquad
 \|b\|_1\le (2+32kmz)xe^{8mz}.
\end{equation}

Write $[r]$ for a family $Y_i$ if the four norms of
$Y_i,[A,Y_i],[U_j,Y_i],[A,[U_j,Y_i]]$ are bounded respectively by
$r,rx,r,rx$, taking maxima over roots for the first two and sums over roots
for the last two, with probe suprema inside the sums. The bounds are imposed
for all $A$ with the same $r$. For adjoints apply them at
$A^\dagger,U_j^\dagger$ and use $x(A^\dagger)=x(A)$. Products cost
$[4r_1r_2]$ by Leibniz's rule. For $l=0,1,2$, the family
$\partial_v^l\tau_{\beta v}(U_i)$ satisfies $[512k m^l e^{12m|v|}]$. Indeed
the differentiated words have supports of size at most $2k$ and weights
$2w_X$ or $4w_X w_Y$ with $i\in X$, $X\cap Y\ne\varnothing$. Sums with fixed
root or fixed site in the support are at most $2m,8m^2$ respectively by
order, splitting the covered site between $X,Y$ and summing the incident
edge first. Insert the preceding three bounds~\eqref{eq:g-comm-bounds} in
the support estimates, using $1+4mz\le e^{4mz}$.

For a fixed Weyl label, Section~\ref{subsec:g-eb} gives, with
$V(s)=\tau_{\beta s}V_u$ and $r=R_0/(1+|u|)$,
\[
 V(s):[re^{12m|s|}],\qquad V'(s):[mr e^{12m|s|}],\qquad
 V(0)-V_u|_{\beta=0}:[mr].
\]
Integrate the derivative for the difference. For $|u|>1$ integrate by parts
once against $e^{-iuv}$. Differentiating the Gaussian costs $2|v|$ and at
most two evolution derivatives enter.

Let $\mathcal{L}_i$ be the Heisenberg summand at site $i$ and
$R_i=\mathcal{L}_i-c(E_i-\mathrm{id})$. Since $\int r^2\,du=2R_0^2$, the
product derivative in the formula for $B$ gives $[8R_0^2m]$ for its site
terms. Using $2\mathcal{D}_V^*(A)=V^\dagger[A,V]+[V^\dagger,A]V$ gives
\[
 \max_i\|R_i A\|,\quad
 \sum_i\|[\mathrm{ad}_{U_j},R_i]A\|\le Cmx.
\]
Telescope each quadratic difference with one zero-field subtraction. The
probe hits only jump factors, pairing bounds three and two or one and four.
Use Jacobi for the coherent term. The same estimates give
\[
 \|\mathcal{L}A_j\|\le C\|A_j\|,\qquad
 \|\Gamma(A)\|\le Cnx^2,\qquad
 \Gamma(A)=\sum^\circ\int[V_u,A]^\dagger[V_u,A]\,du
\]
for $A_j$ supported on site $j$ and reference. For the first use
$\|[A_j,Y_i]\|\le 2\|A_j\|\sup_{U_j}\|[U_j,Y_i]\|$ by twirling.

For $A_t=P_t A$,
\[
 \partial_t[U_j,A_t]=\Bigl(\sum_{i\ne j}\mathcal{L}_i-c\Bigr)[U_j,A_t]
 +[U_j,R_j A_t]+\sum_{i\ne j}[\mathrm{ad}_{U_j},R_i]A_t.
\]
The omitted-site evolution is unital completely positive. Duhamel and
Gr\"onwall give $x(P_t A)\le e^{-(c-3Cm)t}x(A)\le e^{-\lambda t}x(A)$.
Twirling $P_t A$ successively on $S$ costs at most $b x(P_t A)$. The twirl
pairs to zero with the encoded joint input minus
$\mathcal{E}(\omega)\otimes r_R$ by hypothesis. Duality for $\|A\|\le 1$
gives~\eqref{eq:g-decoupling}. Taking $b=n$ and using Helstrom bounds binary
lifetime by $\lambda^{-1}\log[2n/(1-2\epsilon)]$.

\medskip\noindent\textbf{A classical code.}
Choose diagonal $Z_j$ with equally many $\pm 1$ and one additional zero for
odd $q$. Center to obtain $A_j$. Deleting terms touching $j$ changes the
Hamiltonian norm by at most $J$ and log partition function by at most
$\beta J$. Thus $D(\sigma_j\|I/q)\le 2\beta J$ by partial trace. Pinsker
and the nested commutator bound of Appendix~\ref{app:nonresonant}
(Section~\ref{subsec:f-pop}) give
\[
 \langle A_j,A_j\rangle_\sigma\ge
 (q-1)/q-2\sqrt{\beta J}-4\beta J-2m/(1-m)\ge v_*=1/4.
\]
Indeed $\|\sqrt{\sigma}Z_j\sigma^{-1/2}-Z_j\|\le m/(1-m)$ accounts for
moving one square root. Jensen on the KMS spectral measure and the one-site
generator bound give $\langle A_j,P_t A_j\rangle_\sigma\ge v_* e^{-Lt}$,
$L=4C/v_*$.

For joint spectral projections $E_s$ of the $A_j$ with values $a_j(s)$, put
$M_s=\sum_j a_j(s)A_j$. Then
\[
 \sum_s\mathrm{Tr}\sqrt{\sigma}E_s\sqrt{\sigma}\,P_t M_s
 =\sum_j\langle A_j,P_t A_j\rangle_\sigma\ge nv_* e^{-Lt}.
\]
As $\sum_s\mathrm{Tr}\,\sigma E_s=1$, some $P_t M_s$ has maximum eigenvalue
at least this large and minimum at most zero by stationarity. Encode using
these two extreme eigenstates. For either input $\psi$ the initial variance of
$P_t M_s$ vanishes. Differentiating $P_{t-u}((P_u M_s)^2)$ gives
\[
 \operatorname{Var}_{\Phi_t\psi}(M_s)=
 \int_0^t\mathrm{Tr}\,\psi P_{t-u}\Gamma(P_u M_s)\,du
 \le 8Cn/\lambda
\]
since $x(M_s)\le 4$. Measure $M_s$ at readout and threshold halfway between
the means. Chebyshev bounds each error by $32Ce^{2Lt}/(\lambda nv_*^2)$,
tending to zero at $t=(\log n)/(4L)$.
\end{proof}
\section{Complete Proof of Proposition~\ref{prop:obstructions} and Modular-Norm / Adjacent-Block Obstructions}\label{app:functional}

\noindent\emph{Proof strategy.}
Subsections~\ref{subsec:h-infinite} and~\ref{subsec:h-tfim} establish all claims of Proposition~\ref{prop:obstructions}: at infinite temperature we test the conditional Gross inequality and amalgamated hypercontractivity on one-qubit separable classical--quantum families with noncommuting reference conditional states, optimize the sandwiched R\'enyi-$2$ rate on $n$-qubit projections, and prove the conditional asymptotic equipartition limit; for the ferromagnetic transverse-field Ising model we pass through a qubit-reference perturbation, finite-graph random-current susceptibility bounds, Gr\"onwall commutator estimates for Gaussian CKG dynamics, and spanning-tree commutator counting at strong transverse field.
Subsection~\ref{subsec:h-modular} then establishes Theorem~\ref{thm:modular-growth} by constructing a rooted spanning-tree Hamiltonian whose single-site modular dominance constant grows exponentially in volume, together with an adjacent-cube independent-dimer system that obstructs uniform block Dobrushin contraction under Theorem~\ref{thm:dobrushin-proj}.

\paragraph{Claims established for Proposition~\ref{prop:obstructions}.}
Independent qubit replacement satisfies CMLSI at rate one.
The conditional Gross inequality and contractive amalgamated
hypercontractivity with positive initial slope fail even on one qubit.
The optimal one-qubit sandwiched R\'enyi-2 rate with the actual marginal
is $3/(2\log 4)$. Even optimizing the marginal gives no positive rate
uniform in volume.

For the ferromagnet of Subsection~\ref{subsec:h-tfim},
$C_{\mathrm{AT}}>2.0917936$ on the $16\times 16$ square at
$(\beta,g)=(0.30,0.10)$ where $\beta_c(g)\ge(\log 2)/2$.
For constants uniform over free cubes and $0\le\beta<\beta_c(g)<\infty$,
\begin{equation}\label{eq:h-1}
 C_{\mathrm{AT}}\ge[2D(\beta_c(g)-\beta)]^{-1},\qquad
 \alpha_{\mathrm{CMLSI}}^{\mathrm{Gauss}}\le K(\beta_c(g))\,2D(\beta_c(g)-\beta).
\end{equation}
For $g>2D$, $\beta_c(g)=\infty$, yet~\eqref{eq:h-11} gives exponential modular
growth on dyadic cubes for $\beta>2C_D/\sqrt{g}$.
See~\eqref{eq:h-9}--\eqref{eq:h-10} for $K,C_D$.

\paragraph{Notation.}
Let $n=|\Lambda|\ge 1$, $\mathcal{H}_\Lambda=(\mathbb{C}^q)^{\otimes n}$,
$q\ge 2$, $k\ge 1$ integral, $H=\sum_{X\subseteq\Lambda,\ 1\le|X|\le k}h_X$
with Hermitian terms on $X$ and $J=\max_i\sum_{X\ni i}\|h_X\|<\infty$ in
operator norm. Put $\sigma=e^{-\beta H}/\operatorname{Tr}e^{-\beta H}$,
$0\le\beta<\infty$. For every state $r$ on $\Lambda R$, $1\le\dim R<\infty$,
put $b=r_R$, $m=\sigma\otimes b$, restricting to $\operatorname{supp}b$.
System maps act trivially on $R$. Use natural logs,
$S(r)=-\operatorname{Tr}r\log r$, $D(r\|m)=-S(r)-\operatorname{Tr}r\log m$,
$0\log 0=0$, with infinite divergence outside support inclusion.
For $E_i r=(I_i/q)\otimes\operatorname{Tr}_i r$, self-adjointness gives
\[
 g_i=D(r\|m)-D(E_i r\|E_i m)
 =D(r\|E_i r)-D(m\|E_i m)-\operatorname{Tr}(r-m)(\log m-\log E_i m).
\]
Complete approximate tensorization (CAT) requires $D(r\|m)\le C_{\mathrm{AT}}\sum_i g_i$
for all $R,r$. For a quantum Markov semigroup $\Phi_t=e^{t\mathcal{L}_*}$
fixing $\sigma$, the complete modified logarithmic Sobolev inequality (CMLSI) is
\[
 \mathcal{I}(r)=-\left.\frac{d^+}{dt}D(\Phi_t r\|m)\right|_0\ge\kappa D(r\|m),
\]
for all $R,r$, allowing $+\infty$ at singular inputs. Equivalently
$D(\Phi_t r\|m)\le e^{-\kappa t}D(r\|m)$ for $t\ge 0$, by integration
on invariant sets $r\ge c m$, $c>0$, then continuity, and conversely by
right differentiation.

Throughout Subsections~\ref{subsec:h-infinite}--\ref{subsec:h-tfim},
$C_{\mathrm{AT}}$ is an admissible CAT constant and
$\alpha_\Lambda^{\mathrm{Gauss}}$ denotes the optimal $\kappa$ in the
Pauli sum convention. In~\eqref{eq:h-1}, $\alpha_{\mathrm{CMLSI}}^{\mathrm{Gauss}}$
is its infimum over free cubes. In Appendix~\ref{app:ckg-poles} the symbols
$c_0=f(0)$ and $B_0$ in the contour bound are local to that appendix.
Equation~\eqref{eq:i-8} places the reference first, reversing the Choi-factor
ordering used in Appendices~\ref{app:storage} and~\ref{app:ckg-eb} by a swap.

\subsection{Infinite temperature}\label{subsec:h-infinite}

Take $\beta=0$, $H=0$, $q=2$, $d=2^n$, $\sigma=I/d$ and
$T_t=\exp(t\sum_i(E_i-\mathrm{id}))$. This fixes the unit replacement rate.
Since $g_i=\log 2-S(i\mid(\Lambda\setminus i)R)$, strong subadditivity and
the chain rule give $\sum_i g_i\ge n\log 2-S(\Lambda\mid R)=D(r\|m)$,
where $S(A\mid B)=S(AB)-S(B)$. At faithful inputs the production is
$\sum_i[g_i+D(E_i r\|r)]$, giving the claimed decay.

\paragraph{Conditional Gross inequality.}
Let $\tau=\tau_\Lambda\otimes\tau_R$ be
normalized trace, $F\ge 0$ nonzero, $Z_p=\tau(F^p)$, $s=F^2/\operatorname{Tr}F^2$.
Consider the inequality for all positive tests
\begin{equation}\label{eq:h-2}
 \tfrac{1}{2} Z_2 D(s\|\sigma\otimes s_R)
 \le C\,\mathcal{E}(F),\qquad
 \mathcal{E}(F)=\sum_i\tau\big((F-E_i F)^2\big).
\end{equation}
Take $n=1$, $\dim R=2$, $0<c<1$, $0<\epsilon<1/2$ and write
$u=\epsilon(1-\epsilon)$, $b_\pm=\operatorname{diag}(1-\epsilon,\epsilon)
\pm c\sqrt{u}\,X$ with $X$ the bit flip. Set
$s=\operatorname{diag}(b_+,b_-)/2$, $F=2\sqrt{s}$. Both $b_\pm$ have eigenvalues
$\lambda=(1-\sqrt{1-4(1-c^2)u})/2$ and $1-\lambda$. Writing
$h(x)=-x\log x-(1-x)\log(1-x)$ gives
\begin{align*}
 Z_2&=1,\quad D(s\|\sigma\otimes s_R)=h(\epsilon)-h(\lambda)
 =c^2\epsilon\log(1/\epsilon)+O(\epsilon),\\
 \mathcal{E}(F)&=\tfrac{1}{4}\|\sqrt{b_+}-\sqrt{b_-}\|_2^2
 =\frac{2c^2 u}{(\sqrt{1-\lambda}+\sqrt{\lambda})^2}.
\end{align*}
Here we interpolated the square root on two eigenvalues and used the ordinary
Hilbert--Schmidt norm. No finite $C$ works for unrestricted positive $F$.

\paragraph{Amalgamated norms.}
For $2\le p<\infty$, $v=1/2-1/p$, define on positive tests
\[
 A_{2,p}(F)=\inf_{\eta>0,\ \tau_R\eta=1}
 \|\eta^{-v/2}F\eta^{-v/2}\|_{p,\tau},\qquad
 \|Y\|_{p,\tau}=\tau(|Y|^p)^{1/p},
\]
with $\eta$ acting on $R$. Write $h_p=(\tau_\Lambda\otimes\mathrm{id})(F^p)/Z_p$.
In an eigenbasis $F e_j=f_j e_j$, the sandwich has diagonal entries at
least $f_j\exp(-v\langle e_j,\log\eta\,e_j\rangle)$ by Jensen. Contractivity
of diagonal projection, Jensen with weights proportional to $f_j^p$ and
$\tau_R(h_p\log\eta)\le\tau_R(h_p\log h_p)$ give
\[
 \log A_{2,p}(F)\ge p^{-1}\log Z_p-v\tau_R(h_p\log h_p).
\]
At $p=2$ equality holds. The test with fixed $\eta$ has log derivative
$\tfrac{1}{4}[\tau(F^2\log(F^2/Z_2))/Z_2-\tau_R(h_2\log\eta)]$ by trace
differentiation. Taking $\eta=(h_2+\delta I)/(1+\delta)$ then $\delta\downarrow 0$
matches the lower derivative $D(s\|\sigma\otimes s_R)/4$, even for singular
$h_2$. Along $T_t F$ for $F>0$ the bounds likewise give log derivative
$p'(0+)D(s\|\sigma\otimes s_R)/4-\mathcal{E}(F)/Z_2$ at $t=0$.
Thus $A_{2,p(t)}(T_t F)\le A_{2,2}(F)$ near zero, $p(0)=2$, $p'(0+)>0$,
would imply~\eqref{eq:h-2} with $C=2/p'(0+)$, a contradiction.

\paragraph{Collision divergence.}
Define $\widetilde{D}_2(r\|m)=\log Q(r,m)$ by
$Q(r,m)=\operatorname{Tr}(m^{-1/4}r m^{-1/4})^2$, with support inverses
and the same support convention as for $D$. For one qubit,
$T_t r=m+e^{-t}(r-m)$, so $Q_t=1+e^{-2t}(Q_0-1)$ with $Q_t=Q(T_t r,m)$.
Pauli averaging gives $r\le 4m$. Pair with $m^{-1/2}r m^{-1/2}$ to get
$Q_0\le 4$. For $Q_t>1$ the relative decay rate of $\log Q_t$ is
$2(1-Q_t^{-1})/\log Q_t$, decreasing in $Q_t$. A maximally entangled
pair attains $Q_0=4$, proving optimality over all $R,r$ with $b=r_R$.

For $n\ge 2$ take $\dim R=n$, Pauli $Z_j$ on site $j$, and define
\[
 U=n^{-1/2}\sum_{j=1}^n Z_j\otimes|j\rangle,\quad P=U U^\dagger,\quad
 r=(1-\delta)P/d+\delta I/(dn),\qquad 0<\delta<1.
\]
Here $U^\dagger U=I$, $\operatorname{Tr}_\Lambda P=d I_R/n$, and $P-I/n$
has only off-diagonal reference blocks $Z_i Z_j/n$. Thus $m=I/(dn)$ and
\begin{equation}\label{eq:h-3}
 T_t r=m+e^{-2t}(r-m),\qquad Q_t=1+(n-1)(1-\delta)^2 e^{-4t}.
\end{equation}
For $a=T_t r$, $Y=I\otimes\omega$ with $\omega$ any faithful state,
discard off-diagonal squares in the eigenbasis of $a$. Jensen and
Cauchy--Schwarz give
\[
 \operatorname{Tr} a Y^{-1/2} a Y^{-1/2}
 \ge\sum_j a_j^2/Y_{jj}
 \ge(\operatorname{Tr} a^2)^2/\operatorname{Tr}(Y a^2)=n\operatorname{Tr} a^2
\]
since $\operatorname{Tr}_\Lambda a^2$ is scalar. Thus $\omega=I/n$ is optimal
for $\sigma\otimes\omega$, and at each fixed $t>0$, $\log Q_t/\log Q_0\to 1$.
Moreover, $F=\sqrt{dn\,r}$ has $Z_2=1$ and every power of $T_t F$ has
scalar system partial trace. The amalgamated lower bound is exact at
$\eta=I$, whence for fixed $2<p<\infty$ and finite $t\ge 0$,
\[
 A_{2,p}(T_t F)\ge n^{-1/p}e^{-2t}\sqrt{n(1-\delta)+\delta}\longrightarrow\infty.
\]
Indeed $P$ has normalized trace $1/n$ and $T_t F$ is a convex combination
of $F$ and its scalar mean with weight $e^{-2t}$ on $F$.

\paragraph{Conditional asymptotic equipartition.}
For each fixed finite pair $r,m$
as above let $r_N=r^{\otimes N}$, $m_N=m^{\otimes N}$. For $0<\epsilon<1$,
\begin{equation}\label{eq:h-4}
 \lim_{N\to\infty}\frac{1}{N}
 \inf_{\nu:\ \|\nu-r_N\|_1\le 2\epsilon}
 \widetilde{D}_2(\nu\|m_N)=D_0=D(r\|m).
\end{equation}
The limit for states $\nu$ persists upon replacing $b^{\otimes N}$ in $m_N$
by $\nu_{R^N}$ or optimizing that factor over states $\omega$.

Take $\eta=N^{-1/4}$, $a=S(r)$, $c=a+D_0$. Project $-N^{-1}\log r_N$ and
$-N^{-1}\log m_N$ onto $a\pm\eta,c\pm\eta$, respectively, by $P,Q'$.
Both accept $r_N$ with probability $1-o(1)$ by Chebyshev on product
measurements. Successive projections on a purification cost at most the
sum of rejection amplitudes. Thus $\nu=Q' P r_N P Q'/w$ has normalizer
$w\to 1$ and approaches $r_N$ in trace norm. Since
$\nu\le e^{-N(a-\eta)}Q'/w\le K m_N$, $K=e^{N(D_0+2\eta)}/w$, for
$s=m_N$ or $s=\sigma^{\otimes N}\otimes\nu_{R^N}$,
\[
 Q(\nu,s)\le K\operatorname{Tr}\nu s^{-1/2} m_N s^{-1/2}\le K ,
\]
the trace being one or the $b^{\otimes N}$ mass of $\operatorname{supp}\nu_{R^N}$.

Conversely $T=Q' P Q'$ accepts $r_N$ with probability $1-o(1)$ and
$\operatorname{Tr} m_N T\le e^{-N(c-\eta)}\operatorname{rank}P\le e^{-N(D_0-2\eta)}$.
In the analogous typical projection $B$ for $b^{\otimes N}$ about $S(b)$
remove eigenvalues of $B\omega B$ above $e^{-N(S(b)-2\eta)}$, leaving $J'$.
The removed rank is at most $e^{N(S(b)-2\eta)}$, hence lost mass at most
$e^{-N\eta}$. Since $J'\le B\le e^{N(S(b)+\eta)}b^{\otimes N}$,
$J'\omega J'\le e^{3N\eta}b^{\otimes N}$. For $T'=J' T J'$, every admissible
$\nu$ and $s=\sigma^{\otimes N}\otimes\omega$, if
$\operatorname{supp}\nu\nsubseteq\operatorname{supp} s$, then
$\widetilde{D}_2(\nu\|s)=+\infty$ and the lower bound holds trivially;
otherwise let $\Pi=\operatorname{supp} s$, use $\Pi\nu\Pi=\nu$ to write
$\operatorname{Tr}\nu T'=\operatorname{Tr}[(s^{-1/4}\nu s^{-1/4})(s^{1/4} T' s^{1/4})]$
on $\operatorname{ran}\Pi$, and apply trace distance and Hilbert--Schmidt
Cauchy--Schwarz (with $0\le T'\le I$) to obtain uniformly
\[
 (1-\epsilon-o(1))^2\le(\operatorname{Tr}\nu T')^2
 \le Q(\nu,s)\operatorname{Tr}\sqrt{s}\, T'\sqrt{s}\, T'
 \le Q(\nu,s)\operatorname{Tr} s T'\le Q(\nu,s)e^{-N(D_0-5\eta)}.
\]
This proves~\eqref{eq:h-4}.

\subsection{Ferromagnetic Ising spins in a transverse field}\label{subsec:h-tfim}

For integers $D\ge 2$, $L\ge 1$, $[L]=\{1,\ldots,L\}$, take $g\ge 0$ on the
free cube $\Lambda=[L]^D$ and set
\[
 H=-\sum_{i\sim j}Z_i Z_j-g\sum_i X_i,\qquad
 M_z=\sum_i Z_i,\quad \Delta=2D,\quad
 \chi_\Lambda=n^{-1}\operatorname{Tr}\sigma M_z^2 .
\]
Bonds occur once. Spin flip gives $\operatorname{Tr}\sigma M_z=0$. Define
$\beta_c(g)$ as the infimum (possibly infinite) of inverse temperatures
with positive limiting central magnetization on concentric cubes with
plus boundary, adding $-Z_i$ per exiting bond at $i$.

\paragraph{A qubit reference.}
For $\operatorname{Tr}A=0$,
$\|\sigma^{-1/2}A\sigma^{-1/2}\|<1$, take $0<\epsilon<1$ and
\[
 r_\epsilon=\begin{pmatrix}
 (1-\epsilon)\sigma & \sqrt{\epsilon(1-\epsilon)}\,A\\
 \sqrt{\epsilon(1-\epsilon)}\,A^\dagger & \epsilon\sigma
 \end{pmatrix},\qquad b_\epsilon=\operatorname{diag}(1-\epsilon,\epsilon).
\]
This is faithful by the Schur complement. For any finite output channel
$\Phi$ put $\mu=\Phi(\sigma)$ and $C=\Phi(A)$, restricting to the support
of $\mu$. Then
\begin{equation}\label{eq:h-5}
 \lim_{\epsilon\downarrow 0}
 \frac{D(\Phi r_\epsilon\|\mu\otimes b_\epsilon)}
 {\epsilon\log(1/\epsilon)}=\operatorname{Tr}C^\dagger\mu^{-1}C .
\end{equation}
Indeed the large eigenvalues contribute $S(\mu)+O(\epsilon)$ to the entropy
by analyticity and evenness in $\sqrt{\epsilon}$. The others are $O(\epsilon)$
by the lower trial subspace. At $\epsilon x$ the lower Schur complement
divided by $\epsilon$ converges locally uniformly to
$\mu-C^\dagger\mu^{-1}C-xI$. Thus the rescaled small eigenvalues converge
with multiplicity by the argument principle. Their entropy coefficient at
order $\epsilon\log(1/\epsilon)$ is $\operatorname{Tr}(\mu-C^\dagger\mu^{-1}C)$.
Subtract from $S(\mu)+h(\epsilon)$.

Take $A$ a sufficiently small multiple of $\sigma B$ for
$\operatorname{Tr}\sigma B=0$ and cancel the squared scale. In the norm
$\|B\|_\sigma^2=\operatorname{Tr}B^\dagger\sigma B$ the projection onto
operators constant on $i$ is
$\Pi_i B=\sigma_{\bar{i}}^{-1}\operatorname{Tr}_i(\sigma B)$, extended by
identity, since $\operatorname{Tr}_i[\sigma(B-\Pi_i B)]=0$.
Applying~\eqref{eq:h-5} to the identity and partial traces yields
$\|B\|_\sigma^2\le C_{\mathrm{AT}}\sum_i\|(1-\Pi_i)B\|_\sigma^2$.
For $B=M_z$ the trial approximation $M_z-Z_i$ costs one at each site. Thus
\begin{equation}\label{eq:h-6}
 C_{\mathrm{AT}}\ge\chi_\Lambda .
\end{equation}
For CMLSI first apply~\eqref{eq:h-5} at fixed time to obtain
$\operatorname{Tr}(\Phi_t A)^\dagger\sigma^{-1}\Phi_t A
\le e^{-\kappa t}\operatorname{Tr}A^\dagger\sigma^{-1}A$.
Differentiating this quadratic inequality at zero gives, for jumps $J_a$
and Heisenberg generator $\mathcal{L}=\mathcal{L}_*^\dagger$,
\begin{equation}\label{eq:h-7}
 \kappa\|B\|_\sigma^2\le -2\Re\operatorname{Tr}\sigma B\mathcal{L}(B^\dagger)
 =\sum_a\operatorname{Tr}\sigma[J_a,B^\dagger]^\dagger[J_a,B^\dagger].
\end{equation}
Expand $\mathcal{L}(BB^\dagger)-\mathcal{L}(B)B^\dagger-B\mathcal{L}(B^\dagger)$
and use stationarity. Continuous jump indices are integrated.

\paragraph{Finite graphs.}
In the symmetric product formula with $l\ge 3$ slices,
temporal weights $\cosh(\beta g/l)$, $\sinh(\beta g/l)$ for equal and opposite
$Z$ spins give a periodic Ising graph with couplings ($\beta g>0$)
\[
 K_h=\beta/l,\quad K_v=-\tfrac{1}{2}\log\tanh(\beta g/l),\quad
 \tanh K_v=e^{-2\beta g/l}.
\]
Freeze time circles at $g=0$ and take right limits at $\beta=0$.
Telescoping the $O(l^{-2})$ step error over at most $l$ steps justifies
spin insertions and time averages at fixed volume. Join exiting bonds to
one ghost $G$ with coupling $K_h$. By spin flip, correlation with $G$
equals plus magnetization. This decreases under enlargement since single-site
updates coupled by common uniforms preserve order in the neighbors, so
any exterior is dominated by all-plus. The comparison survives $l\to\infty$.

For zero-field finite graphs with nonnegative couplings the correlations
$C_{ab}=\langle s_a s_b\rangle$ satisfy
\begin{equation}\label{eq:h-8}
 0\le\partial_{K_{xy}} C_{ab}\le C_{ax}C_{by}+C_{ay}C_{bx},\qquad
 C_{aG}^{\mathrm{ext}}\le\sum_x K_{xG} C_{ax}^{\mathrm{free}}.
\end{equation}
Expand edge exponentials in currents of weight $\prod_e K_e^{k_e}/k_e!$,
$k_e\ge 0$ integral. Spin summation gives $C_{ab}=Z_{ab}/Z_\varnothing$,
where $Z_A$ sums currents with odd-degree set $A$ modulo two. Two currents
of fixed total multiplicities correspond to equiprobable two-colorings of
labelled parallel edges. Switching a fixed path toggles both source sets
at its ends. In $Z_{abxy}Z_\varnothing$ the part with $x$ connected to $y$
equals $Z_{ab}Z_{xy}$ by switching, since the latter second current joins
$x,y$. The remainder, the derivative numerator, pairs $a$ with $x$ or $y$
by parity. Switch that path and drop connectivity to obtain the upper bound.
For the ghost inequality superpose a full current with sources $a,G$ and
a sourceless free current. Count possible last edges $xG$ of simple paths
from $a$ with multiplicity. Removing one copy extracts $K_{xG}$ and leaves
$a,x$ connected on free edges. Switching there gives a sourceless full
current and free sources $a,x$. Drop connectivity and divide. Finally
$C_{ab}\le\sum_{\text{simple paths }P:a\to b}\prod_{e\in P}\tanh K_e$ since removing
one such path in the $1+s_x s_y\tanh K_{xy}$ expansion leaves an even graph.

\paragraph{Below criticality.}
Freezing time circles by increasing $K_v$ gives
the classical upper bound. At most $\Delta(\Delta-1)^{j-1}$ paths have
length $j$, so plus influence vanishes for $(\Delta-1)\tanh\beta<1$.
Conversely each bond correlation dominates the isolated two-spin value
by deleting other spatial bonds. For bond strength $u$ the spin-flip
sectors give energies $\pm u,\pm\sqrt{u^2+4g^2}$. Differentiating the log
partition function at $u=1$ and retaining nearest neighbors gives, for
$a=\sqrt{1+4g^2}$,
\[
 \chi_\Lambda\ge 1+\Delta(1-1/L)
 \frac{\sinh\beta+a^{-1}\sinh(\beta a)}{\cosh\beta+\cosh(\beta a)}.
\]
For $D=2$, $\beta=3/10$, $g=1/10$, $L=16$ this expression lies in
$(2.0917936,2.0917938)$. Use powers $0$ to $11$ of $x$ in $\cosh\sqrt{x}$
and $\sinh(\sqrt{x})/\sqrt{x}$ at $x=\beta^2,\beta^2 a^2$, bounding tails
by twice the first omitted term since $x<1$. Here
$\beta_c\ge\operatorname{arctanh}(1/3)=(\log 2)/2$.

\paragraph{Critical scaling.}
Put $\chi_*=\sup_\Lambda\chi_\Lambda$ over free cubes,
$u_a=l^{-1}\sum_b C_{ab}$ on their time graphs and $u=\max_a u_a$.
By~\eqref{eq:h-8} and decreasing $K_v$,
\[
 u_a'\le l^{-2}\sum_x C_{ax}\sum_{y\sim_h x}\sum_b C_{yb}\le\Delta u_a u .
\]
Integrate $(1/u)'\ge -\Delta$ for the locally absolutely continuous maximum
before taking $l\to\infty$. The limiting maximum $u_\Lambda$ is bounded by
$\chi_*$. Indeed a specified row embeds by translation at every sufficiently
interior point of a larger cube. Correlations increase under adding edges,
the interior fraction tends to one, and the limiting mean row there satisfies
\[
 n^{-1}\int_0^1\operatorname{Tr}\sigma^{1-s}M_z\sigma^s M_z\,ds
 \le n^{-1}\operatorname{Tr}\sigma M_z^2
\]
by weighted arithmetic--geometric means in the energy basis. Thus for
$\chi_*(\beta)<\infty$, $0\le h<1/(\Delta\chi_*(\beta))$,
\[
 \sup_\Lambda u_\Lambda(\beta+h)\le\chi_*(\beta)/(1-h\Delta\chi_*(\beta)).
\]
Monotone convergence gives a summable infinite-volume time-averaged free
row. By~\eqref{eq:h-8} central plus magnetization is bounded by $(\beta+h)\Delta$
times its boundary tail, hence vanishes. Therefore
$\chi_*\ge 1/[\Delta(\beta_c-\beta)]$, trivially also for $\chi_*=\infty$.

For Gaussian CKG (Appendix~\ref{app:ckg-poles}) let $\tau_v(O)=e^{ivH}Oe^{-ivH}$ and
$F(v)=\max_i\sup_{\|O_i\|\le 1}\|[\tau_v(O_i),M_z]\|$ for single-site $O_i$.
In the derivative only the terms $H_i$ meeting $i$ enter before evolution.
Jacobi's identity gives a norm-preserving commutator with $\tau_v(H_i)$
and a remainder of norm at most $2\|[\tau_v(H_i),M_z]\|\le 2(g+2\Delta)F(v)$
by the product rule on bonds. Hence $F(v)\le 2e^{2(g+2\Delta)|v|}$ by
Gr\"onwall's inequality. Use~\eqref{eq:h-7} with $B=M_z$ and the Fourier
time integral~\eqref{eq:i-2} of Appendix~\ref{app:ckg-poles}.
The squared outer filter integrates to one for each of three active Weyls.
Writing $x=(g+2\Delta)\beta$ gives the sum-rate bound
\begin{equation}\label{eq:h-9}
 \alpha_\Lambda^{\mathrm{Gauss}}\chi_\Lambda\le K(\beta)
 =3\left(2\int_{\mathbb{R}} e^{-s^2+2x|s|}\frac{ds}{\sqrt{\pi}}\right)^2
 =12 e^{2x^2}(1+\operatorname{erf}x)^2 .
\end{equation}
Divide $K$ by four for unit rate. Taking the infimum of optimal complete
rates over cubes and using monotonicity of $K$ proves~\eqref{eq:h-1} together with~\eqref{eq:h-6}, including the case $\chi_*=\infty$.

\paragraph{Strong field.}
For $g>\Delta$, $\beta>0$, vertical segments have total weight
at most $1+2\sum_{j\ge 1}e^{-2j\beta g/l}=\coth(\beta g/l)$.
Each horizontal step, including the last to $G$, with its preceding segment
costs at most $\Delta\tanh(\beta/l)\coth(\beta g/l)\to\Delta/g$. Thus
the geometric tail vanishes at every finite $\beta$.

A cube of side $2^h$, $h\ge 0$ integral, admits a nearest-neighbor spanning
tree whose descendant sizes $s_j$ (including $j$), for any root $o$, satisfy
\begin{equation}\label{eq:h-10}
 \prod_j s_j\le C_D^n,\qquad C_D=b_0^{(1-2/b_0)^{-2}},\qquad b_0=2^D .
\end{equation}
Join the central corners of the $b_0$ half-size trees recursively by a tree
on their unit cube. The diameter satisfies $d_h\le 2d_{h-1}+b_0-1$, $d_0=0$.
Root the subcube containing $o$ at $o$ and all others at their central
corners. Only the path from $o$ to its corner and the other corners can
gain descendants, at most $d_{h-1}+b_0\le b_0 2^{h-1}$ vertices. Thus
$S_h=\max_o\sum_j\log s_j\le b_0 S_{h-1}+b_0 2^{h-1} h\log b_0$.
Divide by $b_0^h$ and sum $\sum_{h\ge 1}h(2/b_0)^{h-1}=(1-2/b_0)^{-2}$.
On any rooted tree with $m'$ vertices, interleaving child subtrees by
multinomial coefficients gives $m'!/\prod_j s_j$ parent-first orders.

For binary strings $a,b$ let $W_{ab}=(-1)^{|a|}X^a Z^b$. These form an orthonormal
basis in normalized Hilbert--Schmidt norm. Pauli anticommutation gives
\[
 [H,W_{ab}]=2g\sum_{i:b_i=1}W_{a\oplus e_i,b}
 +2\sum_{i\sim j:a_i\ne a_j} W_{a,b\oplus e_i\oplus e_j}.
\]
All coefficients are nonnegative. Start at $Z_o$ with the root field and
insert every tree edge between parent and child fields. Each edge meets
unequal $a$ bits and sets the child's $b$ bit to one until its field acts.
All orders end at the same label by addition modulo two. Operation subtree
sizes are $2s_j-1$ for fields and $2s_j$ for incoming edges. Counting orders
in Taylor degree $2n-1$ of $e^{tH}Z_o e^{-tH}$ gives by~\eqref{eq:h-10}, at $t=\beta/2>0$,
\begin{equation}\label{eq:h-11}
 \|\sigma^{-1/2}Z_o\sigma^{1/2}\|
 \ge\frac{(2t)^{2n-1}g^n}{4^n C_D^{2n}}
 =\frac{1}{\beta}\left(\frac{g\beta^2}{4 C_D^2}\right)^n.
\end{equation}
Every such coefficient is bounded by the operator norm, itself at most
$e^{\beta(g+D)n}$ by the triangle inequality.
For $D=2$, $C_D=256$, $g=8$, $\beta=256$ the lower bound is $2^{n-8}$.
This completes the proof of Proposition~\ref{prop:obstructions}.

\subsection{Single-site modular bounds and adjacent blocks}\label{subsec:h-modular}

\begin{theorem}\label{thm:modular-growth}
On nearest-neighbor qubit squares with $J\le 4$, the least $C$ in
$E_o m\le C m$ can grow exponentially at $\beta=1024$. At any $\beta>0$,
even independent dimers can prevent uniform Dobrushin contraction
(Theorem~\ref{thm:dobrushin-proj}) for adjacent blocks with all deletion
endpoints.
\end{theorem}

\begin{proof}
Orient the square tree of~\eqref{eq:h-10} from $o$, take trivial reference,
and put $P_j^a=|a\rangle\langle a|_j$ for $a=0,1$. Let
\[
 H=-K,\qquad K=\sum_{p\to j} P_p^1 X_j,\qquad
 \Omega=|0^n\rangle,\quad v=X_o\Omega .
\]
Each site meets at most four terms. We have $K\Omega=0$, and all matrix
entries of $K$ are nonnegative. Among paths from $v$ to $|1^n\rangle$,
flipping each nonroot once gives $(n-1)!/\prod_{j\ne o}s_j$ legal orders.
Retaining these in the half-time exponential yields
\[
 A=\langle v|e^{\beta K}|v\rangle
 \ge |\langle 1^n|e^{\beta K/2}|v\rangle|^2
 \ge[(\beta/2)^{n-1}/256^n]^2,\qquad
 \frac{\langle\Omega|E_o m|\Omega\rangle}{\langle\Omega|m|\Omega\rangle}
 =\frac{1+A}{2}.
\]
At $\beta=1024$ this gives $A\ge 2^{2n-18}$. Always $m\le q^2 E_i m$
by the identity term in the Weyl average.

Now take adjacent cubes $B,C$ of side $L$ in dimension $D\ge 2$ coupled only
by $p=L^{D-1}$ disjoint face bonds $-J_0 Z_x Z_y$, $J_0>0$. Relative to
uniform product law $u$ the Gibbs density is
\[
 L_p=\prod_{a=1}^p(1+t x_a y_a),\qquad x_a,y_a=\pm 1,\quad t=\tanh(\beta J_0).
\]
Both block marginals are uniform. The extrema of $m/(E_B m)$ are
$(1\pm t)^p$, where $E_B=\prod_{i\in B}E_i$. The diagonal block resolvent
solving $mX+sX E_B m=m$ is $X=L_p/(L_p+s)$. Deleting $C$ gives
$f(s)=1/(1+s)$. Already $\sup_{s>0}\|X-f(s)I\|(1+s)^2/s$ is at least
$2[1-(1-t)^p]/[1+(1-t)^p]\to 2$ by taking $s=1$ and opposite spins.

For every faithful $r$ and simultaneous endpoints
$A_i\ni i$ ($i=B,C$), the block Dobrushin contraction of
Theorem~\ref{thm:dobrushin-proj} requires
$\sum_i\pi_i^2\le\nu^2\sum_i(H_i^*)^2$ with common $0\le\nu<1$. Here
$(H_i^*)^2=\max_{A\ni i}(D_A-D_{A\setminus i})$, $D_A=D(r_A\|m_A)$.
For deletion of the other block $\pi_i^2$ integrates, against $ds/s$, the
squared norm of the resolvent difference projected orthogonally onto the
retained algebra in $\|Y\|_s^2=\|\sqrt{r}\,Y\|_2^2+s\|Y\sqrt{E_i r}\|_2^2$.
With no deletion $\pi_i=0$.

Take $r=u$ and both endpoints singletons. Each row has only one deletion,
$(H_i^*)^2=cp$, $c=-\tfrac{1}{2}\log(1-t^2)>0$, and the projection is ordinary
conditional averaging. The distribution of $L_p$ given either block is
constant, so both projected norms equal $\pi$ with
\[
 \pi^2=\int_0^\infty(1+s)
 \left[\mathbb{E}_u\frac{L_p}{L_p+s}-f(s)\right]^2\frac{ds}{s}\le cp .
\]
Indeed Jensen and partial fractions give the bound since the integral
before averaging, with $L_p=x>0$ fixed, equals $x-1-\log x$ and
$\mathbb{E}_u L_p=1$. For $0<\eta<c/3$, the law of large numbers gives
$\Pr_u(\log L_p>-(c-\eta)p)=o(1)$. Uniformly on
$e^{-(c-2\eta)p}\le s\le e^{-\eta p}$ the averaged fraction is at most
$o(1)+e^{-\eta p}$ and $f(s)=1-o(1)$. Hence $\liminf\pi^2/p\ge c-3\eta$,
so $\pi^2/(cp)\to 1$. No common $\nu<1$ exists. Requiring only
maximizing endpoints is weaker. Grouping intact dimers gives zero influence.
\end{proof}

\section{Complete Proof of Theorem~\ref{thm:ckg-poles} (Exact CKG Locality, Complex Singularities, and Choi Obstructions)}\label{app:ckg-poles}

\noindent\emph{Proof strategy.}
Subsection~\ref{subsec:i-rates} sets up the analytic continuation and diamond-norm bounds for Gaussian and Metropolis CKG generators and exploits the rooted spanning tree of~\eqref{eq:h-10} to produce $e^{\Omega(n^2)}$ jump growth on arbitrary polydiscs.
Subsections~\ref{subsec:i-clock} and~\ref{subsec:i-pole} analyze a two-dimensional square-clock Hamiltonian via exterior-power raising operators, contour integration of the Lamb-shift kernel, and generic level-splitting perturbations to establish the failure of exponentially localized support decompositions and the existence of nonremovable Lamb-shift poles at $|z|=O(L^{-1})$.
Subsections~\ref{subsec:i-choi}--\ref{subsec:i-2d} translate small connected Choi weights into exponential concentration and pattern bounds, which are then contradicted by single-jump transitions in three dimensions ($k\le 3$) and no-jump transitions in two dimensions ($k\le 13$).

\paragraph{Setup and claims of Theorem~\ref{thm:ckg-poles}.}
Fix $J_0>0$, $0<\beta<\infty$ and either Gaussian or Metropolis CKG.
All examples use finite-range qubits of bounded degree with $J\le J_0$.
\begin{enumerate}
\item In two dimensions with $k\le 5$ and diameter at most two, every support
decomposition of $\mathcal{L}_*-\mathcal{L}_0$ on the family in
Subsection~\ref{subsec:i-clock} has unbounded
$\sup_i\sum_{T\ni i}e^{\mu|T|}\|\mathcal{K}_T\|_\diamond$ for each $\mu>0$.
For arbitrarily large $L$, scaling $H\mapsto zH$ in
Subsection~\ref{subsec:i-pole} yields Lamb-shift poles at
$|z|\le 4\pi/(\beta\gamma L)$, $\gamma=J_0/16$, nonremovable for the channel
and its Choi matrix at every $t>0$.
\item Entire jumps attain $e^{\Omega(n^2)}$ on polydiscs of any fixed
radius about zero in two dimensions with $k=2$.
\item In~\eqref{eq:i-8}, $\sup_i\sum_{S\ni i}w_S>1/2$ occurs at
$t_*=\log(12)/(4c_0)$ in three dimensions with $k\le 3$ and two with
$k\le 13$. At each finite $t\ge t_*$ these sums are unbounded over volumes
and $0<\beta<\beta_0$ for every $\beta_0>0$.
\end{enumerate}

\subsection{Rates and analytic continuation}\label{subsec:i-rates}

Use sum rates. Unit rates divide generators by $q^2$ and multiply times
by $q^2$. Sum over sites and Weyls $W=X^a Z^b$, $0\le a,b<q$, with cyclic
shift $X$, $Z|j\rangle=e^{2\pi ij/q}|j\rangle$ and
$\operatorname{Tr}W^\dagger W'=q\delta_{WW'}$.
For energy projections $P_E$ write $W_\nu=\sum_{E-E'=\nu}P_E W P_{E'}$.
With $F(u)=(2\pi)^{-1/4}e^{-u^2/4}$ choose the Gaussian or Metropolis rate
$g(u)=e^{-(u+1)^2/2}$ or $g(u)=e^{-\max(u+1/2,0)}$, respectively. Set
\begin{equation}\label{eq:i-1}
\begin{aligned}
 V_{W,u}&=\sqrt{g(u)}\sum_\nu F(u-\beta\nu)W_\nu,\qquad
 \Psi_*(r)=\sum_W\int_{\mathbb{R}} V_{W,u}r V_{W,u}^\dagger\,du,\\
 M&=\Psi_*^\dagger(I),\quad B=\tfrac{i}{2}\tanh(\beta\,\mathrm{ad}_H/4)M,
 \quad G=-M/2-iB,\quad \mathrm{ad}_H(Y)=[H,Y],\\
 \mathcal{L}_*(r)&=\Psi_*(r)+Gr+rG^\dagger .
\end{aligned}
\end{equation}
Completing the square and splitting the second integral at $-1/2$ gives
\[
 C(x,y)=\int g(u)F(u-x)F(u-y)\,du=e^{-(x-y)^2/8}f((x+y)/2),
\]
where $f(v)$ equals $2^{-1/2}e^{-(v+1)^2/4}$ or
$\mathcal{N}(-1/2-v)+e^{-v}\mathcal{N}(v-1/2)$, respectively, with $\mathcal{N}$
the entire continuation of the standard normal distribution function.
Since $f(-v)=e^v f(v)$, pairing adjoint Weyls gives
$\Psi_*(\sigma)_{ab}=\sqrt{\sigma_a\sigma_b}\,M_{ab}$ in an energy basis.
As $G_{ab}=-M_{ab}/(1+e^{\beta(E_a-E_b)/2})$, this proves stationarity.
At $\beta=0$ the generator is $\mathcal{L}_0=c_0 q^2\sum_i(E_i-\mathrm{id})$,
$c_0=f(0)$, by Weyl averaging.

For independent couplings $H(z)=\sum_X z_X h_X$, Fourier inversion gives
the continuation
\begin{equation}\label{eq:i-2}
 V_{W,u}(z)=\frac{\sqrt{g(u)}}{(2\pi)^{1/4}}
 \int_{\mathbb{R}} e^{-ius}e^{i\beta sH(z)}W e^{-i\beta sH(z)}
                  e^{-s^2}\frac{ds}{\sqrt{\pi}}.
\end{equation}
Let $A_z\xi=(V_{W,u}(z)\xi)_u$ be a column in system space tensored with
$L^2(du)$. Put $b_z=\beta\|(H(z)-H(z)^\dagger)/(2i)\|$.
Differentiating squared vector norms bounds each propagator by $e^{b_z|s|}$.
Vector-valued Plancherel and $0\le g\le 1$ give
\[
 \|A_z\|^2\le\int e^{4b_z|s|}\,d\mu(s)\le 2e^{2b_z^2},
 \qquad d\mu(s)=\sqrt{2/\pi}\,e^{-2s^2}ds .
\]
Gaussian domination on compact sets gives entire columns and reflected
rows $A_{\bar{z}}^\dagger$, hence entire products $A_{\bar{z}}^\dagger A_z$
and gains $\operatorname{Tr}_u(A_z r A_{\bar{z}}^\dagger)$.
This works for the Metropolis rate, whose integral diverges.
For real couplings $\|A_z\|\le 1$ and $\|M\|\le 4n$ for qubits.

Also $\|B\|\le\beta\|H\|\|M\|/4$. Indeed by the cosine product
$\tanh(x/4)/x=8\sum_{j\ge 0}[(2\pi(2j+1))^2+x^2]^{-1}$.
Each summand is a positive multiple of the Fourier transform of
$e^{-2\pi(2j+1)|s|}$. Thus the multiplier on $\beta[H,M]$ integrates
unitary conjugations against a measure of mass $1/4$. Since the diamond
norm (completely bounded trace norm) of $\Psi_*$ equals $\|M\|$ by stacking
columns and testing a top eigenstate,
\begin{equation}\label{eq:i-3}
 \|G\|,\ \|\mathcal{L}_*\|_\diamond\le K_n=1+8n+2\beta n^2 J_0 .
\end{equation}

\paragraph{Growth of an entire jump.}
Take the square tree of~\eqref{eq:h-10} and Subsection~\ref{subsec:h-modular}
(Theorem~\ref{thm:modular-growth}) with $m'=n-1$ edges, $H_0=aK$, $a=J_0/4$.
The order count gives $\|H_0^{m'}v\|\ge a^{m'}m'!/256^n$ while $\|H_0\|\le a m'$.
For $n\ge 2$ write $A=256^2$. Dividing the moment of order $2m'$ by
$(a m')^{2m'}$ and using $m'!\ge(m'/e)^{m'}$ shows that the spectral
mass of $v$ on $|E|\ge a m'/(2eA)$ is at least
$(1-4^{-m'})(eA)^{-2m'}$. Take every edge multiplier equal to $ir$,
where $r$ is half the given radius. Then
\[
 V_{X_o,0}\Omega=\sqrt{g(0)}F(0)e^{(\beta r H_0)^2/4}v .
\]
Its norm is at least $\sqrt{g(0)(1-4^{-m'})}F(0)(eA)^{-m'}
\exp[(\beta r a m')^2/(16e^2 A^2)]$. The same growth holds for the column
norm since $|F(u-i\beta r E)|^2=F(u)^2 e^{(\beta r E)^2/2}$.

\subsection{A square clock and the support of the generator}\label{subsec:i-clock}

Let $L$ be odd, $N=L^2$, and order the clock sites $\mathcal{C}=[L]^2$
coordinatewise. Add $a=(0,1)$ and $s=(0,0)$. With $p=L-r+c$ put at $(r,c)$
the term
\[
 \frac{\gamma}{L}\sqrt{p(2L-p)}\, X_{rc}
 \prod_{j\prec(r,c)}P_j^1\prod_{j\succ(r,c)}P_j^0
\]
using only immediate predecessors and successors. Multiply the $(1,1)$
term also by $P_a^1$. Denote their sum by $H_0$, its $a=1$ restriction by
$H_c$, and put $H(\lambda)=H_0+\lambda P_s^1 X_a$, $|\lambda|\le\gamma$.
Each clock site meets at most five terms of norm at most $\gamma$, and
each auxiliary site meets at most two. All diameters are at most two.

For $a=1$ the downsets of occupied sites evolve by corner moves.
Row lengths $l_1\ge\cdots\ge l_L$ correspond bijectively to positions
$x_j=j+l_{L+1-j}$ in $[2L]$. Adding $(r,c)$ moves a particle from $p$ to
$p+1$ without crossing. Thus the restriction on the $L$th exterior power is
$\gamma(E+E^\dagger)/L$ with $E$ summing the moves
$|p\rangle\mapsto\sqrt{p(2L-p)}|p+1\rangle$ over particles.
$Z'=[E,E^\dagger]$ sums weights $2p-2L-1$ and $[Z',E]=2E$.
The empty downset $|0_c\rangle$ occupies the first $L$ positions, has weight
$-N$ and is killed by $E^\dagger$. Successive normalized raises have
coefficients $c_j$ with $c_j^2-c_{j-1}^2=N-2j$, $c_{-1}=0$, hence
$c_j=\sqrt{(j+1)(N-j)}$. The unique top state is the full downset
$|1_c\rangle$ with positive phase. These are exactly the coefficients of
the sum of bit flips on symmetric $N$-qubit states by counting flips between
Hamming weights. Thus
\begin{equation}\label{eq:i-4}
 \langle 1_c|e^{itH_c}|0_c\rangle=(i\sin(\gamma t/L))^N .
\end{equation}
At $E_+=\gamma L$ the initial spectral weight is $2^{-N}$ by overlap
with the all-plus product in this representation.

Write $b=|0_a,0_c\rangle$, $o=|0_s\rangle b$, $f'=|0_s,1_a,1_c\rangle$.
Then $H_0 b=0$. Consider
$D(\lambda)=\langle f'|\mathcal{L}_*(|o\rangle\langle o|)|o\rangle$.
At $\lambda=0$ each filtered Weyl flips a fixed subset of the conserved
bits $a,s$, so gains preserve block diagonality, losses are block diagonal
and $D(0)=0$. Within $s=0$ only the two Weyls flipping $s$ depend on
$\lambda$, as all other filters there use $H_0$. Their gains land in
$s=1$ and right multiplication contributes zero. Hence
$D(\lambda)=\langle f'|G|o\rangle$.

For $H_0 v=E v$, $x=\beta E$, one such Weyl contributes to the $00$ block
of $M$ the element $\langle v|f_E(H_0+\lambda X_a)|b\rangle$ with
$f_E(y)=C(\beta(y-E),\beta y)$ by summing over intermediate energies in
$s=1$. Differentiating powers at zero gives the divided difference
$[C(0,x)-C(-x,0)]\langle v|X_a|b\rangle/E$ with continuous value at zero.
Using $C(-x,0)=e^{x/2}C(x,0)$ and the multiplier for $G$ gives
\begin{equation}\label{eq:i-5}
 D'(0)=2\beta\langle 1_c|R(\beta H_c)|0_c\rangle,\qquad
 R(x)=C(x,0)\tanh(x/4)/x .
\end{equation}
Ordered integration bounds the $j$th real $\lambda$ derivative of
$e^{it(H_0+\lambda X_a)}$ by $|t|^j$. Only this propagator varies in~\eqref{eq:i-2}
from $s=0$ to $s=1$. Plancherel thus bounds column derivatives by
$\beta^j(\int s^{2j}d\mu)^{1/2}\le\beta^j$, $j=0,1,2$. Each product in
$M_{00}$ has second derivative norm $\le 4\beta^2$. On the column at $b$
the multiplier for $G$ is left multiplication by $-(1+e^{\beta H_0/2})^{-1}$.
Thus the two Weyls give
\begin{equation}\label{eq:i-6}
 |D(\lambda)-\lambda D'(0)|\le 4\beta^2\lambda^2 .
\end{equation}

Let $\widehat{R}(t)=(2\pi)^{-1}\int e^{-itx}R(x)\,dx$. Both filters satisfy
$|C(x,0)|\le e^{-(\Re x)^2/8+(\Im x)^2/4}$ by the defining integral.
The pole at $-2\pi i$ has nonzero numerator. Indeed
$C(2\pi i,0)=e^{\pi^2/2}f(i\pi)$, where $f(i\pi)$ is
$-i e^{(\pi^2-1)/4}/\sqrt{2}$ for the Gaussian and
\[
 -2i\Im\mathcal{N}(-1/2+i\pi)
 =-\frac{2i e^{-1/8}}{\sqrt{2\pi}}\int_0^\pi e^{y^2/2}\cos(y/2)\,dy
\]
for Metropolis. Shifting the contour to $\Im x=-3\pi$ for $t>0$, using
the residue $4$ of $\tanh(x/4)$ and clockwise orientation, gives
\[
 |\Im\widehat{R}(t)-A e^{-2\pi t}|\le B_0 e^{-3\pi t},\quad
 A=2\Im C(-2\pi i,0)/\pi>0,\quad
 B_0=(2\pi)^{-1}\int_{\mathbb{R}}|R(x-3\pi i)|\,dx .
\]
By~\eqref{eq:i-4}, Fourier inversion, and odd $N$, the matrix element in~\eqref{eq:i-5} is
$2i^{N+1}\int_0^\infty\Im\widehat{R}(t)\sin^N(\beta\gamma t/L)\,dt$.
Set $T=\pi L/(2\beta\gamma)$, $t_0=\pi^{-1}\log(1+2B_0/A)$.
On $[t_0,2T]$ the integrand is nonnegative. On $[T,T+1]$ the sine power
is at least $e^{-(\beta\gamma)^2}$ for large $L$, since
$\log\cos y\ge -y^2$ for $|y|\le 1/2$. The absolute integrals before $t_0$
and after $2T$ are bounded respectively by
$\|\widehat{R}\|_1(\beta\gamma t_0/L)^N$ and $(A+B_0)e^{-4\pi T}/(2\pi)$.
Thus for all sufficiently large odd $L$,
\[
 |D'(0)|\ge c_1 e^{-2\pi T},\qquad
 c_1=\beta A e^{-2\pi-(\beta\gamma)^2}.
\]
Choose $\lambda_L=c_1 e^{-2\pi T}/(8\beta^2)\le\gamma$. By~\eqref{eq:i-6},
\begin{equation}\label{eq:i-7}
 |D(\lambda_L)|\ge p_L=c_1^2 e^{-4\pi T}/(16\beta^2).
\end{equation}
Every term missing any clock site has zero such element because that input
bit stays zero. The same holds for $\mathcal{L}_0$. Therefore every
$\mathcal{L}_*-\mathcal{L}_0=\sum_T\mathcal{K}_T\otimes\mathrm{id}_{T^c}$
satisfies $\sum_{T\supseteq\mathcal{C}}\|\mathcal{K}_T\|_\diamond\ge p_L$.
Multiplication by $e^{\mu L^2}$ proves the asserted failure.

\subsection{A nonremovable pole}\label{subsec:i-pole}

Along $zH(\lambda)$ take $z_0=2\pi i/(\beta E_+)$ and an $a=1$ eigenvector
$v$ of $H_0$ at $E_+$ with $\langle v|X_a|b\rangle\ne 0$, available by~\eqref{eq:i-4}.
The $s=0$ energies remain fixed as $\lambda$ varies. The divided
difference above, now with $\beta z_0$ in the entire gain kernel, gives
\[
 \left.\partial_\lambda\langle 0_s,v|M(z_0)|o\rangle\right|_0
 =4 C(2\pi i,0)\langle v|X_a|b\rangle/E_+\ne 0 .
\]
Fix a small real $\lambda$ giving a nonzero block between these energy spaces.

Arbitrarily small real symmetric site and nearest-neighbor perturbations
split all levels and all off-diagonal ordered gaps. Both discriminants
are symmetric in the levels, hence polynomial in the parameters. Their
leading forms in the perturbation variables are the discriminants of the
perturbation alone by homogeneity. For a witness follow a path from $s$
via $a$ through alternating rows. Start with $Z$ and maintain a last-site
observable $A$ with distinct eigenstate expectations $a_j$. Append
$\omega Z+\delta A\otimes(X+Z)$,
choosing $\omega\ne 0$ outside the finite set giving coincident levels or
gaps with different new sign differences at zero perturbation. For sign
$\sigma=\pm 1$ the level slope is $\sigma a_j$. Repeated gaps split with
slopes $\pm(a_j-a_k)$ for unchanged sign or $2\sigma a_j$ for unchanged
old index. First-order perturbation gives new last-site $X+Z$ expectation
$\sigma$ with slope $\sigma a_j/\omega$, continuing the induction.

Also exclude odd multiples $\ge 3$ of gaps near $E_+$ among the other gaps.
Only finitely many multiples fit the spectral width. For each, the product
of squared gap differences with that multiplier is a nonzero polynomial
by rationally independent $Z$ fields with gap coefficients $0,\pm 2$.
Avoid these zero sets within the strength margin. Along perturbations
tending to zero choose converging real eigenbases. Some limiting pair
retains a nonzero entry of the above block, so continuity gives a perturbed
gap $\Delta'>E_+/2$ with $M_{jk}(z_p)\ne 0$, $z_p=2\pi i/(\beta\Delta')$.

Only this pair and its reverse resonate. Real qubit Weyls ($X^a Z^b$)
and symmetry of $C$ make $M(z)$ complex symmetric, so the residue of $B$ is
$b'(|j\rangle\langle k|-|k\rangle\langle j|)$,
$b'=2iM_{jk}(z_p)/(\beta\Delta')\ne 0$. The generator residue is $-i$
times its commutator map, with eigenvalue $\xi=2b'$. Along
$z-z_p=\rho\xi/|\xi|$, spectral continuity for $(z-z_p)\mathcal{L}_*(z)$
gives a generator eigenvalue of real part $(|\xi|+o(1))/\rho$ as
$\rho\downarrow 0$. Spectral mapping forces divergence of the channel
spectral radius for each $t>0$. Choi rearrangement is a linear isomorphism.
Uniqueness on discs punctured at isolated poles excludes any uniform
holomorphic coupling polydisc by restriction to the diagonal.

\subsection{Probability bounds from connected Choi coefficients}\label{subsec:i-choi}

For finite $t\ge t_*$ put $\epsilon=e^{-4c_0 t}$, $a=1-3\epsilon$,
$d=(1+\epsilon)/2$. Retain only terms contained in $T\subseteq\Lambda$
and baths there. Write $J_T=(\mathrm{id}\otimes\Phi_t^{(T)})(|\Omega_T\rangle
\langle\Omega_T|)$, $|\Omega_T\rangle=2^{-|T|/2}\sum_x|x,x\rangle$, and
$D_T=\bigotimes_{i\in T}D_i$ for its $\beta=0$ value. Define
\begin{equation}\label{eq:i-8}
 J_T=\sum_{\mathcal{P}}\left(\bigotimes_{S\in\mathcal{P}} U_S\right)
       \otimes D_{T\setminus\bigcup\mathcal{P}},\qquad
 w_S=2(8/a)^{|S|}\|U_S\|.
\end{equation}
Sum over families of disjoint nonempty subsets of $T$, with empty products
one. Only $\{T\}$ uses $U_T$, so recursion determines it. Tracing outputs
gives $\operatorname{Tr}_{\mathrm{out}}U_T=0$ inductively. On disconnected sets
$U_T=0$ since~\eqref{eq:i-1}--\eqref{eq:i-2} give product channels and the
expansions multiply. Both families below lack one-site terms, hence $U_{\{i\}}=0$.

Suppose first $t=t_*$ and $\sup_i\sum_{S\ni i}w_S\le 1/2$. For a basis
input $x$ let $\sigma_x=\Phi_t(|x\rangle\langle x|)$. Each uncovered site
returns its input bit with probability $d=13/24$. A covered block contributes
a traceless matrix $2^{|S|}\langle x_S|U_S|x_S\rangle$ of trace norm at most
$r_S=4^{|S|}\|U_S\|=(a/2)^{|S|}w_S/2$ by the output dimension.

Let $M'=\sum_{j\in I}(P_j^1-P_j^0)$ on $N=|I|$ sites initially all zero
in $o$, all one in $f'$. Use $Y=M',-M'$ respectively. For $\theta>0$
the free moment $b_\theta=\cosh\theta-\epsilon\sinh\theta\ge e^{-\theta}$
has log at most $-\epsilon\theta+\theta^2/2$ by tilted variance at most
one. A block meeting $j_S=|S\cap I|$ sites contributes at most
$r_S j_S\theta e^{2\theta j_S}$ relative to $b_\theta^{j_S}$, by subtracting
identity in the exponential. Dropping disjointness and using $1+z\le e^z$
gives
\[
 N^{-1}\log\operatorname{Tr}e^{\theta Y}\sigma_x
 \le -\epsilon\theta+\theta^2/2+\theta\sup_i\sum_{S\ni i}r_S e^{2\theta |S|}.
\]
For $\theta=1/100$ the sum is at most $(3/8)^2 e^{4\theta}/4$.
Since $\epsilon=1/12$, Markov's inequality gives, with $b=1/50$,
\begin{equation}\label{eq:i-9}
 \Pr_{\sigma_o}(M'\ge -bN),\quad \Pr_{\sigma_{f'}}(M'\le bN)
 \le e^{-N/5000}.
\end{equation}
For any pattern on $p\ge 1$ sites, blocks missing them have trace zero.
Dividing each touching block by its replaced free probability gives
\begin{equation}\label{eq:i-10}
 \Pr_{\sigma_x}(\text{pattern})\le
 \left[d\exp\left(\sup_i\sum_{S\ni i}r_S(1-d)^{-|S|}\right)\right]^p
 \le [d\exp((9/11)^2/4)]^p<0.65^p .
\end{equation}

At fixed finite $t\ge t_*$ a uniform bound $C$ on sums over $0<\beta<\beta_0$
implies $\sup_i\sum_{S\ni i}\xi^{|S|}w_S\to 0$ uniformly as $\beta\downarrow 0$
for $0<\xi<1$. The tail above size $h$ costs $C\xi^h$. Bounded degree
bounds the number of smaller connected sets per site. Their coefficients
vanish at zero and are uniformly continuous by~\eqref{eq:i-8} on compact sets of
bounded finite Hamiltonians. For $\theta=\epsilon/8$, both
$(a/2)e^{2\theta},a/(1-\epsilon)<1$. Thus fixing sufficiently small
$\beta>0$ gives~\eqref{eq:i-10} and~\eqref{eq:i-9} with $b=\epsilon/2$ and
exponent $-N\epsilon^2/32$. The arguments below apply in both cases.

\subsection{A three-dimensional transition caused by one jump}\label{subsec:i-3d}

Let $l\ge 2$ be integral, $m'=l^2$. Place two reflected copies of a path
visiting an $l\times l$ square in alternating row order at heights $\pm 1$.
From each path vertex extend a column of $l$ new sites away from height zero.
A common switch $s$ at height zero precedes both first vertices, so
$n=1+2m'(l+1)$. In the upper copy put $y\gamma P_{\mathrm{prev}}^1 X_j$ at path
vertex $j$, $-1\le y\le 1$. At column position $a'=1,\ldots,l$ put
\[
 (\gamma/l)\sqrt{a'(l+1-a')}\, P_{\mathrm{prev}}^1 X_{j,a'} P_{\mathrm{next}}^0 ,
\]
starting with predecessor $j$ and omitting the final successor. Negate
all terms in the reflected copy. Each site meets at most three terms of
diameter at most two. Let $o,f'$ be the all-zero and all-one strings and
measure all $N=n$ sites. With switch fixed at one write $H_y$ for the upper
copy and $A_y(v)=\langle 1\cdots 1|e^{ivH_y}|0\cdots 0\rangle$.
As $H|o\rangle=0$ and $H_y$ is real, $\langle f'|\tau_v(X_s)|o\rangle=|A_y(v)|^2$.

Set $T=\pi l/(2\gamma)$. Order $m'$ in $y$ requires one flip per path
site in path order. Once activated, each column evolves on $1^j 0^{l-j}$
by the symmetric $l$-spin matrix as in~\eqref{eq:i-4}. Hence $[y^{m'}]A_y(T)$ is
\[
 (i\gamma)^{m'}i^{lm'}\int_{0<t_1<\cdots<t_{m'}<T}
      \prod_j\cos^l(\gamma t_j/l)\,\prod_j dt_j .
\]
The cosines are nonnegative. Restricting to $t_{m'}<1/\gamma$ gives modulus
$\ge e^{-m'/l}/m'!$. Ordered integration bounds degree $p$ by $(m'\gamma T)^p/p!$.
Truncate at $d'=\lceil 4e m'\gamma T\rceil$ with error $\le 4^{-d'}/3$.
For the truncation $P$ on $[-1,1]$, $\|P'\|_\infty\le 2(d')^3\|P\|_\infty$ by expanding
$P(\cos u)$ in cosines with coefficients $\le 2\|P\|_\infty$ in modulus and using
$|\sin(ju)|\le j|\sin u|$. Iterate $m'$ times and subtract the tail. Some
real $y\in[-1,1]$ thus gives
\[
 A=|A_y(T)|\ge e^{-m'/l}[2(d')^3]^{-m'}/2=e^{-O(l^2\log l)}
\]
for large $l$. Since $\|H_y\|\le\gamma m'(l+1)$ the modulus stays above
$A/2$ within $A/[2\gamma m'(l+1)]$ of $T$. Restrict~\eqref{eq:i-2} at $u=0$ to
this interval in $\beta s$, using positivity of the integrand. Then
\[
 |\langle f'|V_{X_s,0}|o\rangle|\ge
 b_l=\frac{F(0)\sqrt{g(0)}\, A^3 e^{-((T+1)/\beta)^2}}
 {4\sqrt{\pi}\,\beta\gamma m'(l+1)}.
\]
On $|u|\le 1/4$, \eqref{eq:i-2} gives $\|\partial_u V_{X_s,u}\|\le
F(0)(1+1/\sqrt{\pi})<1$. Integrating over $|u|\le b_l/2$ for large $l$ gives
\begin{equation}\label{eq:i-11}
 \langle f'|Y|f'\rangle\ge b_l^3/4=e^{-o(n)},\qquad
 Y=\Psi_*(|o\rangle\langle o|).
\end{equation}

Within each column of new sites adjacent $01$ pairs are frozen. Each
spin forbids the other's flip, separating the two sides. Let $p_j$ count
sites before the first pair, or $l$ if absent. Prefixes have form
$1^a 0^{p_j-a}$. By~\eqref{eq:i-10},
\[
 \Pr_{\sigma_o}\Bigl(\sum_j p_j\ge bn/8\Bigr)
 \le(l+1)^{4m'}0.65^{bn/8}=e^{-\Omega(n)} .
\]
Project by $P$ onto strings with smaller sum and $M'<-bn$. Put
$E=\mathbf{1}_{\{M'\ge 0\}}$. For each such string fix all frozen pairs
avoiding the chosen bath site. This subspace reduces $H$ and the Weyl.
At most one column is released, so component sizes are at most
$1+2m'+bn/8+l$. Evolution outside the bath component cancels in~\eqref{eq:i-2}.
Even flipping that component increases $M'$ by less than $bn$ for large
$l$, hence $E V_{W,u} P=0$.

It follows that $|\operatorname{Tr} E\mathcal{L}_*(\sigma_o)|\le e^{-\Omega(n)}$.
Indeed the gain costs at most $4n\operatorname{Tr}(I-P)\sigma_o$ and for
every effect $D$ and state $\rho$ the other terms cost at most
$2\|G\|\sqrt{\operatorname{Tr}D\rho}$ in absolute expectation by Cauchy--Schwarz.
Yet for $D=\Phi_t^\dagger(E)$, \eqref{eq:i-9} gives exponentially small
$D_{oo},(I-D)_{f'f'}$. Since $(I-\sqrt{D})^2\le I-D$,
\[
 \sqrt{\operatorname{Tr}DY}\ge\|\sqrt{Y}\sqrt{D}\,|f'\rangle\|
 \ge\sqrt{Y_{f'f'}}-\sqrt{4n(I-D)_{f'f'}} .
\]
By~\eqref{eq:i-11} we have $\operatorname{Tr} D\mathcal{L}_*(|o\rangle\langle o|)
\ge e^{-o(n)}$, contradicting $\Phi_t\mathcal{L}_*=\mathcal{L}_*\Phi_t$.

\subsection{A two-dimensional transition in the no-jump evolution}\label{subsec:i-2d}

Place each clock bit of Subsection~\ref{subsec:i-clock} at the center of a
$3\times 3$ cell with eight marker qubits. Multiply its flip term by the
projection onto zero markers in its cell. Space $a,s$ accordingly. Then
$k\le 13$, diameter $\le 16$, $n=9N+2$. Extend $o,f'$ by zero markers and
measure only clocks. Equation~\eqref{eq:i-7} still gives
$|\langle f'|G|o\rangle|\ge p_L$. Only switch flips depend on $\lambda$
within $s=0$ and preserve this marker sector. Marker Weyls also have a
fixed flip pattern on conserved bits at $\lambda=0$.

Call cells with zero markers active. Under $\sigma_o$ the probability of
an active component of size at least $h=\lceil bN/80\rceil$ is at most
$N 16^{h-1}0.65^{8h}=e^{-\Omega(N)}$ by~\eqref{eq:i-10}. Indeed a connected
subset of size $h$ admits a spanning-tree walk of length $2(h-1)$ and
$16(0.65)^8<1$. Project by $P$ onto strings without such a component and
with $M'<-bN$. For $E=\mathbf{1}_{\{M'\ge 0\}}$, \eqref{eq:i-9} then gives
$\operatorname{Tr}(I-P)\sigma_o,\operatorname{Tr}(I-E)\sigma_{f'}\le e^{-\Omega(N)}$.

For each such string exempt the cells of up to two bath sites, fixing all
other markers and all remaining inactive clock bits. This subspace reduces
$H$ and the chosen Weyls since fixed clocks act only as diagonal controls.
The restricted Hamiltonian splits across active and exempt components,
with $a,s$ attached to the first corner. By~\eqref{eq:i-1}--\eqref{eq:i-2}
each bath site's $V,M,B,G$ contributions act only in its component. Two
exempt cells touch at most eight original components and the auxiliary pair
one more. Thus at most $2+11h$ clocks can change, with $2(2+11h)<bN$ for
large $N$. Hence $E$ kills each left product of at most two generator
applications on the string. By linearity, including off-diagonal inputs,
\[
 \operatorname{Tr} E\mathcal{L}_*^j(P\sigma_o P)=0,\qquad j=0,1,2.
\]
Set $\tau=p_L^3/K_n^4$. The trace norm compression error is at most
$2\sqrt{\operatorname{Tr}(I-P)\sigma_o}$ by splitting off each discarded
side and applying Cauchy--Schwarz. Consequently
\[
 \operatorname{Tr}E\Phi_\tau(\sigma_o)
 \le e^{-\Omega(N)}+(\tau K_n)^3 e^{\tau K_n}=o(\tau^2 p_L^2)
\]
by~\eqref{eq:i-7} and $\tau K_n^3/p_L^2=p_L/K_n\to 0$.
Conversely, the expansion in completely positive gains gives
$\Phi_\tau(|o\rangle\langle o|)\ge |v\rangle\langle v|$ for
$v=e^{\tau G}|o\rangle$. We have $\|v\|\le 1$ since $G+G^\dagger=-M$ and
$|\langle f'|v\rangle|\ge\tau p_L-(\tau K_n)^2 e^{\tau K_n}\ge\tau p_L/2$.
For $D=\Phi_t^\dagger(E)$ this implies
\[
 \sqrt{\operatorname{Tr}D\Phi_\tau(|o\rangle\langle o|)}
 \ge|\langle f'|\sqrt{D}|v\rangle|
 \ge\tau p_L/2-\sqrt{(I-D)_{f'f'}}\ge\tau p_L/3 .
\]
Commutation of the two channels contradicts the preceding upper bound.
This proves Theorem~\ref{thm:ckg-poles}.

The weight criterion imposes probability bounds that entanglement breaking
alone need not imply (compare Appendices~\ref{app:storage} and~\ref{app:ckg-eb}).
A volume-independent entanglement-breaking time for general finite-range
exact CKG at high temperature in two or three dimensions remains open.

\end{document}